\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage{array,booktabs,tabularx}
\usepackage{cite}
\usepackage{xcolor}
\definecolor{accent}{HTML}{005951}
\definecolor{calloutbg}{HTML}{F7F4EB}
\definecolor{calloutwarn}{HTML}{FDF3F2}
\definecolor{warnborder}{HTML}{8C2D19}
\definecolor{goldborder}{HTML}{8A5A00}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent]{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\-\do\/}

\newcommand{\code}[1]{{\normalfont\ttfamily\footnotesize #1}}
\newcommand{\tablecode}{\renewcommand{\code}[1]{{\normalfont\ttfamily ##1}}}
\newcommand{\us}{\_\allowbreak}
\newsavebox{\epistbox}
\newcommand{\epistborder}{goldborder}
\newcommand{\epistbg}{calloutbg}
\newenvironment{epistemicbox}[2]{%
  \renewcommand{\epistborder}{#1}%
  \renewcommand{\epistbg}{#2}%
  \par\medskip\noindent
  \begin{lrbox}{\epistbox}\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}\small
}{%
  \end{minipage}\end{lrbox}%
  \fcolorbox{\epistborder}{\epistbg}{\usebox{\epistbox}}%
  \par\medskip
}
\title{\textbf{Beyond the Relation-Matrix Bottleneck: A Unified Framework for Discrete Logarithm Precomputation}}

\author{Artur Korb\thanks{Project curator; ORCID: \href{https://orcid.org/0009-0003-3721-1194}{0009-0003-3721-1194}. AI-assisted mathematics (Preprint~XVIII, working draft v1.8, not peer reviewed; no priority claim is made). Standalone \texttt{Std}-only Lean~4.37.0 verification files (57 declarations across two modules replayed by five independent proof-term checkers) and reproducible live odd/char-2 EC, subgroup-direct, orbit-quotient, Core-Oracle, genus-2 Jacobian, inert-RM barrier, and exact rational checks are archived at \url{https://github.com/arturkorb3/faktorisierung-1/tree/master/18-direct-factor-base-oracle-factories}.}}

\date{3 January 2027}

\begin{document}
\maketitle

\begin{abstract}
Classical discrete logarithm (DLP) algorithms with precomputation face a severe relation-matrix bottleneck in unseedable regimes: direct unseeded offline linear algebra amplifies factor-base size $N$ to $N^{\omega'}$--$N^3$ bit time ($\omega' = 2.37286$) and $O(N^2 b)$ matrix working space while certifying only statistical table decoding probability unless an additional seed cascade is layered on top. We present a unified framework that eliminates offline relation collection, factory-layer linear algebra, factory-layer quadratic matrix workspace, and Hoeffding verification (leaving any internal operations of the imported black-box oracle separate) by populating factor-base coordinates directly from a black-box cyclic DLP oracle, strictly separating parametric reductions (\textbf{Part I}, whose sole external proof inputs are established pre-2022 literature \cite{AKS04,AW21,Bin80,Can87,DV06,Die11b,Die13,CGK18,Gau09,How86,HvdH21,Jac89,KS91,Mil04,Pom87,Rab80,Roj99,SS71,Sch85,Sch81,Sem04,SM98,Ked01,vzGG13,Yun15,BL13} and companion working drafts \cite{Kor27c,Kor27e}, without asserting oracle existence) from conditional December-2026 instantiations (\textbf{Part II}, \cite{Zha26a,Zha26b,Kil26}). Across arbitrary (cyclic or non-cyclic) elliptic curves $E / \mathbb{F}_{q^n}$ in every characteristic $p \ge 2$, extension fields $\mathbb{F}_{p^n}^\times$, and cyclic all-$q$ hyperelliptic Jacobians, three rank-2 elliptic-curve primitives (Lemmas 1--3) --- \textbf{1-query Sylow-swap direct-sum extraction}, an \textbf{all-characteristic pole-free cubic Miller shift} $S \in E(\mathbb{F}_{Q^3}) \setminus E(\mathbb{F}_Q)$, and \textbf{constant-query Weil-pairing projection} ($\le 1$ $\mathcal{O}_{\mathrm{EC}}$ + $\le 2$ $\mathcal{O}_{\mathrm{FF}}$ logical queries/point, independent of $\omega(N_E)$) --- produce deterministically exact reusable tables ($P_{\mathrm{dec}} = 1$ conditioned on a decomposition hit, zero output error, deterministic every-tape halting) in expected Las Vegas time $O(T_{\mathrm{fac}} + N (T_{\mathcal{O}}^{\mathrm{eff}} + \operatorname{poly}(b)))$ and working space $O(N b + S_{\mathrm{fac}} + S_{\mathcal{O}} + S_{\mathrm{loc}})$ (Theorem 1). We establish a complete-cost $\beta = 1/2$ upper-bound complementarity profile and pointwise hybrid envelope against unseeded linear-algebraic baselines (Theorem 2), alongside four structural optimizations: factorization-free subgroup-direct projection onto coprime prime subgroups $E[r]$ (removing cofactor factoring and reducing oracle scale to $r$ and payloads to $\lceil \log_2 r \rceil$ bits, Theorem 3), Frobenius/CM/Kummer orbit quotienting (up to $3 n \times$ fewer stored representatives and queries asymptotically on Regime-A $j = 0$ CM subfield curves satisfying Diem's 2013 geometric conditions), keyless $O(1)$-RAT-probe Jacobson storage, and nested Core-Oracle expansion with $P$-worker parallel table-population span bounds (Propositions 4--5). Conditionally under the unrefereed December-2026 $L_{Q}[1/2]$ bounds \cite{Zha26a,Zha26b,Kil26}, fixed-degree precomputation upper bounds drop to $O_{n}(Q^{1/n} L_{Q}[1/2, c])$ with \textbf{$O_{n}(\operatorname{poly}(\log Q))$} online time per arbitrary DLP/DDH query ($O_{n}(b^2 \log b)$ on $\mathbb{F}_{p^n}^\times$) --- crossing below $Q^{1/2}$ already at $n = 3$ rather than $n = 5$ (where Diem's unchanged sufficient Regime-B geometric threshold stands at $q_0(3) \approx 2^{26.34}$ instead of $q_0(5) \approx 2^{64.87}$, a $> 2^{37} \times$ smaller threshold for the lowest sub-$Q^{1/2}$ degree, distinct from a concrete runtime crossover), achieving polynomial amortized batch time for explicit batch sizes $M = \lceil U_{\mathrm{pre}} / U_{\mathrm{onl}} \rceil$ to exponentially separate Yun's model-scoped Generic Group Model (GGM) bound on prime-order subgroups $r \ge Q^\kappa$ ($\kappa > 1/n$) from $n = 2$ on elliptic curves $E / \mathbb{F}_{q^n}$ and from $n = 3$ on $\mathbb{F}_{p^n}^\times$ (where $p^2 - 1 = (p - 1)(p + 1)$ caps prime divisors at $r \le p + 1$ for $n = 2$), and reducing unseedable growing-degree Stage-A upper bounds from $2.37286 c_0$ to $1.000 c_0$ ($\delta \in (0, 1/3]$) and from exponent $2 \delta$ to $1 - \delta$ ($\delta \in (1/3, 1/2)$) (Corollaries 1--3, 5). For non-special cyclic prime-order genus-2 Jacobians ($q \ge 1600$, certified non-vacuous at $q = 1601$), we record the analogous conditional GGM separation ($O(b^2 \log b)$ online) under any cyclic $L_{Q}[1/2]$ oracle (Corollary 4) and prove an unconditional algebraic barrier showing why Rosati-symmetric inert Real Multiplication \cite{Sus26} cannot instantiate it (Proposition 6). Fifty-seven \code{Std}-only Lean 4.37.0 lemmas (five independent checkers, pinned SHA-256) and \code{direct\us oracle\us check.py} verify the finite algebraic, density, parameter-split, barrier, and threshold components.
\end{abstract}

\section{Introduction, epistemic architecture, model, and main results}

Across our preceding discrete logarithm factory studies --- prime-field batch factories (Preprint XIII \cite{Kor27a}), variational screening floors and integral-HNF factories (Preprint XIV \cite{Kor27b}), growing-degree extension-field and large-$q$ Jacobian factories (Preprint XV \cite{Kor27c}), CM-torus and pairing-curve batch factories (Preprint XVI \cite{Kor27d}), and unconditional elliptic-curve and all-$q$ hyperelliptic Jacobian factories with factorization-free PIR Howell reduction (Preprint XVII \cite{Kor27e}) --- as well as the broader discrete logarithm factory literature (following Bernstein--Lange's separation between free non-uniform advice and explicitly charged precomputation \cite{BL13} and Al Aswad--Thom\'e--Pierrot's factory framework \cite{ATP24}), \textbf{unseeded} offline precomputation (Stage A) over a factor base $\mathcal{F} = \{F_1, \dots, F_N\}$ of size $N$ follows the classical index-calculus relation-matrix pipeline:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item Enumerate a canonical factor base $\mathcal{F} = \{F_1, \dots, F_N\}$ of size $N$.
\item Sample $M_{\mathrm{pre}} = \Theta(N \log Q)$ smooth relations $\sum_{i=1}^N v_{s, i} F_i = [r_s] B$ (or multi-generator relations in rank-$\rho$ groups).
\item Solve the resulting $M_{\mathrm{pre}} \times N$ linear system modulo the group order (or modulo every prime power $\ell^e || d_\rho$) via queue-free Howell normal form \cite{How86}, multi-modular Storjohann--Mulders fast matrix multiplication \cite{AW21,Bin80,Sch81,SM98} ($\omega' = 2.37286$), or sparse Kaltofen--Saunders \cite{KS91} ($N^2$ on squarefree-exponent groups).
\item Run statistical Hoeffding verification ($T_{\mathrm{ver}} = \Theta(b)$ trials) to certify a table decoding probability $P_{\mathrm{dec}}(\mathcal{T}) \ge 1 / 2$ with bad-table tail $\le Q^{-8}$.
\end{enumerate}

Our companion drafts already circumvented parts of this pipeline in specific regimes: Preprint XIII \cite[\S\, 2]{Kor27a} populates small prime-field \textbf{seeds} via direct black-box queries with deterministic per-entry verification, Preprint XV \cite{Kor27c} produces deterministically exact final tables via two-step seed cascades, and Preprint XVII \cite{Kor27e} attains linear leading Stage-A scales in \textbf{seedable} regimes ($6 m \le n$ in Diem Regime A, $d_0 \ge 9 k_1^*$ on all-$q$ Jacobians). Nevertheless, in every \textbf{unseedable} regime --- most visibly all fixed extension degrees $n \ge 2$ ($N = \Theta(Q^{1/n})$), Diem Regime-A boundary splits $\lfloor n/6 \rfloor < m \le \lfloor n/2 \rfloor$, extension fields with $d_0 \in \{1, 2\}$, and all-$q$ Jacobians with $d_0 < 9 k_1^*$ --- the proved Stage-A upper bounds of unseeded relation-matrix factories face four structural bottlenecks:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Polynomial linear-algebra upper-bound amplification:} Proved unseeded precomputation upper bounds grow from linear $N$ to $N^{\omega'} \approx Q^{2.37286 / n}$ (dense Storjohann--Mulders), $N^2 = Q^{2 / n}$ (sparse Kaltofen--Saunders on squarefree-exponent curves), or $N^3 = Q^{3 / n}$ (Howell normal form in Preprint XV \cite[Cor. 3]{Kor27c}). Consequently, those prior unseeded upper bounds remained $\ge Q^{1/2}$ for $n \in \{2, 3, 4\}$ on $E / \mathbb{F}_{q^n}$ and for $n \in \{2, \dots, 6\}$ on $\mathbb{F}_{p^n}^\times$, and did not separate Yun's generic multi-target lower bound $\Omega(\sqrt{r / M})$ \cite{Yun15} at $n = 2$.
\item \textbf{Quadratic offline working space:} Dense linear algebra (and $d_0 \in \{1, 2\}$ in Preprint XV, where two-step seed bootstrapping is unavailable) uses $O(N^2 b)$ bits of offline working space, dwarfing the $O(N b)$-bit persistent table.
\item \textbf{Non-zero statistical bad-table tail:} Direct unseeded linear algebra only certifies $P_{\mathrm{dec}}(\mathcal{T}) \ge 1/2$ (with $\le Q^{-8}$ failure tail), requiring statistical Hoeffding checks unless an additional seed cascade is layered on top.
\item \textbf{Global synchronization in factor-base elimination:} Sparse or dense linear algebra modulo $d_2$ couples all $N$ columns globally, creating algorithmic data dependencies across columns.
\end{itemize}

\textbf{Direct factor-base oracle reduction:} Suppose we are given a \textbf{cyclic} discrete logarithm oracle $\mathcal{O}$ with effective per-query bit-time bound $T_{\mathcal{O}}^{\mathrm{eff}}(Q)$ (\S\, 1.3) and working-space bound $S_{\mathcal{O}}(Q)$. Instead of collecting offline relations or constructing any $M_{\mathrm{pre}} \times N$ factor-base matrix, we invoke $\mathcal{O}$ \textbf{directly} on every element $F_i \in \mathcal{F}$ (and on non-cyclic elliptic curves, reduce every rank-2 coordinate extraction to at most $1$ logical $\mathcal{O}_{\mathrm{EC}}$ and $2$ logical $\mathcal{O}_{\mathrm{FF}}$ queries via Lemmas 1--3), verify the resulting coordinates deterministically in $G$, and write them straight into the $O(N b)$-bit static table. At the \textbf{factory reduction layer} (encapsulating any internal lattice, theta, or linear-algebraic routines of $\mathcal{O}$ inside $(T_{\mathcal{O}}^{\mathrm{eff}}, S_{\mathcal{O}})$):
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item Offline relation collection and factor-base linear algebra vanish completely ($0$ relation matrices, $0$ Howell pivots, $0$ Hoeffding checks);
\item The Stage-A time upper bound drops from $N^{\omega'}$ / $N^2$ / $N^3$ to $O(T_{\mathrm{fac}} + N (T_{\mathcal{O}}^{\mathrm{eff}}(Q) + \operatorname{poly}(b)))$ --- which for $T_{\mathcal{O}}^{\mathrm{eff}}(Q) = Q^{o(1)}$ equals $Q^{1/n + o(1)}$, strictly smaller as an upper-bound exponent than $Q^{\omega / n}$ for every $\omega > 1$;
\item Offline working space becomes $O(N b + S_{\mathrm{fac}} + S_{\mathcal{O}} + S_{\mathrm{loc}})$ bits --- linear in $N$ plus the auxiliary factoring, oracle, and local arithmetic workspace (hence strictly $O(N b)$ whenever $S_{\mathrm{fac}} + S_{\mathcal{O}} + S_{\mathrm{loc}} = O(N b)$);
\item Every stored table entry is deterministically verified in $G$, guaranteeing \textbf{deterministic table exactness ($P_{\mathrm{dec}}(\mathcal{T}) = 1$ conditioned on a smooth decomposition hit)} on every halting run (while overall runtime remains expected Las Vegas with deterministic every-tape halting whenever Stage B or a wrapped oracle uses randomness); and
\item The $N$ factor-base queries carry zero algorithmic data dependencies across entries.
\end{itemize}

\subsection{Why non-cyclic elliptic curves are non-trivial --- and why Part I is strictly separated from Part II}

In a cyclic group such as $\mathbb{F}_{p^n}^\times$ or a cyclic Jacobian $\operatorname{Jac}(C)(\mathbb{F}_q)$, calling a cyclic DLP oracle on $F_i$ with respect to a certified generator $B$ is immediate. On a general elliptic curve $E / \mathbb{F}_{q^n}$, however, $E(\mathbb{F}_{q^n}) \cong \mathbb{Z} / d_1 \mathbb{Z} \oplus \mathbb{Z} / d_2 \mathbb{Z}$ ($d_1 | d_2$) can be \textbf{non-cyclic} ($d_1 > 1$), and two subtle algebraic obstacles arise if one insists on zero factory-layer linear algebra, arbitrary characteristic $p \ge 2$, and deterministic zero error:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{From an arbitrary generating pair to a certified direct-sum basis without factory-layer linear algebra:} Miller's algorithm \cite[Alg. 2]{Mil04} outputs a generating pair $\langle  P_1, P_2  \rangle = E(\mathbb{F}_Q)$ whose two subgroups $\langle  P_1  \rangle$ and $\langle  P_2  \rangle$ may intersect nontrivially (in Preprint XVII \cite{Kor27e}, this was resolved by $2 \times 2$ kernel Smith Normal Form extracted from an $M_{\mathrm{pre}} \times (N + 2)$ homogeneous Howell matrix). \textbf{Lemma 1} eliminates all factory-layer linear algebra by constructing a certified direct-sum basis $(B_1, B_2)$ from $(P_1, P_2)$ using \textbf{at most one single logical query} to $\mathcal{O}_{\mathrm{EC}}$.
\item \textbf{Recovering two coordinates from a cyclic oracle in all characteristics without Miller pole/zero exceptions:} A cyclic ECDLP oracle $\mathcal{O}_{\mathrm{EC}}$ only answers queries of the form $H \in \langle  B  \rangle$, so it cannot directly decompose $F = [c_1] B_1 + [c_2] B_2$ when $d_1 > 1$. \textbf{Lemma 3} splits $c_2 = c_2^{(0)} + (d_2 / d_1) c'_2$, recovers $c_2^{(0)}$ via \textbf{one} cyclic call to $\mathcal{O}_{\mathrm{EC}}$ on $[d_1] F = [c_2^{(0)}]([d_1] B_2)$, and extracts \textbf{both} $c_1$ and $c'_2$ inside the full torsion module $E[d_1] \cong (\mathbb{Z} / d_1 \mathbb{Z})^2$ via two canonical Weil pairings $e_{d_1}(F', [d_2 / d_1] B_2) = \zeta^{c_1}$ and $e_{d_1}(B_1, F') = \zeta^{c'_2}$ in $\mu_{d_1}(\mathbb{F}_Q^\times)$ followed by \textbf{two} cyclic calls to $\mathcal{O}_{\mathrm{FF}}$ --- working uniformly in \textbf{every} characteristic $p \ge 2$ (because $\#E[p](\overline{\mathbb{F}}_Q) \le p$ forces $\gcd(d_1, p) = 1$ unconditionally) and with \textbf{constant} per-point oracle count independent of $\omega(N_E)$. To make Miller's Weil-pairing evaluation 100\% deterministic and branch-exception-free across all pairs $(P, Q) \in E[d_1]^2$ (even $P = Q$), \textbf{Lemma 2} establishes an elementary, all-characteristic \textbf{cubic-extension shift} $S \in E(\mathbb{F}_{Q^3}) \setminus E(\mathbb{F}_Q)$ proving that all four evaluation points $S, -S, Q + S, P - S$ avoid every intermediate Miller chord, tangent, and vertical line unconditionally.
\end{enumerate}

\begin{epistemicbox}{goldborder}{calloutbg}
\textbf{Epistemic Architecture \& Separation of Assumptions.}

\textbf{Preprint XVIII is strictly partitioned into two epistemically separated layers:}

\begin{itemize}[leftmargin=1.3em,itemsep=2pt,topsep=3pt]
\item \textbf{Part I (Sections 1--4: Lemmas 1--3, Theorems 1--3, Propositions 4--5)} establishes \textbf{parametric black-box oracle reductions} parametrized by effective per-query bounds $(T_{\mathrm{EC}}^{\mathrm{eff}}, S_{\mathrm{EC}}, T_{\mathrm{FF}}^{\mathrm{eff}}, S_{\mathrm{FF}}, T_{\mathrm{Jac}}^{\mathrm{eff}}, S_{\mathrm{Jac}})$. Its \textbf{external proof foundations} consist exclusively of established pre-2022 literature \cite{AKS04,AW21,Bin80,Can87,DV06,Die11b,Die13,CGK18,Gau09,How86,HvdH21,Jac89,KS91,Mil04,Pom87,Rab80,Roj99,SS71,Sch85,Sch81,Sem04,SM98,Ked01,vzGG13,Yun15,BL13} (peer-reviewed articles, the standard monograph \cite{vzGG13}, and Semaev's ePrint \cite{Sem04}), together with explicitly cited lemmas from our own unrefereed companion working drafts Preprints XV \cite{Kor27c} and XVII \cite{Kor27e} (January 2027, whose external proof foundations are likewise established pre-2022 literature). Part I has \textbf{zero logical proof dependency} on any post-2022 external preprint (though \S\S\, 1.2--1.3 cite \cite{ATP24,Zha26a,Zha26b,Kil26,Sus26} when delineating terminology, epistemic boundaries, and oracle contracts) --- and importantly, while every reduction in Part I holds unconditionally \textbf{given} an oracle meeting the interface of \S\, 1.3, Part I does \textbf{not} assert the unconditional existence of a subexponential cyclic DLP oracle.
\item \textbf{Part II (Section 5: Corollaries 1--5 \& Proposition 6)} explicitly imports the unrefereed December-2026 subexponential $L_{Q}[1/2]$ algorithms of Zhang \cite{Zha26a,Zha26b} and Kiltz \cite{Kil26} to instantiate Theorems 1--3 on elliptic curves and extension fields (Corollaries 1--3), records the conditional genus-2 separation under any abstract cyclic $L_{Q}[1/2]$ oracle (Corollary 4), and proves an unconditional algebraic barrier (Proposition 6) showing why Sussman's inert Real Multiplication theorem \cite{Sus26} cannot instantiate Corollary 4. Corollaries 1--5 are \textbf{conditional complexity consequences} rather than independently verified unconditional breakthroughs; any future audit, constant refinement, or replacement of external oracles affects \textbf{only} Section 5 while leaving Sections 2--4 intact.
\end{itemize}
\end{epistemicbox}

\subsection{Relation to prior literature and scope of novelty}

\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Established pre-2022 foundations \& companion working drafts imported into Part I:} Schoof \cite{Sch85} (deterministic polynomial-time $\#E(\mathbb{F}_Q)$), Pomerance \cite[Thm. 3.4]{Pom87} (unconditional $L_{N}[1/2, \sqrt{2}]$ integer factoring), Agrawal--Kayal--Saxena \cite{AKS04} (deterministic primality), Rabin \cite{Rab80} (irreducibility testing), Miller \cite[Alg. 2 \& Thm. 5]{Mil04} (Weil pairing and generating pairs), Semaev \cite{Sem04} (ePrint), Gaudry \cite{Gau09}, and Diem \cite{Die11b,Die13} (unconditional Weil-restriction decomposition in Regimes A \& B via Rojas \cite{Roj99}), Cantor \cite{Can87} (hyperelliptic Mumford arithmetic), Kedlaya \cite{Ked01} / Denef--Vercauteren \cite{DV06} (Jacobian point counting), Harvey--van der Hoeven \cite{HvdH21} / Sch\"onhage--Strassen \cite{SS71} / von zur Gathen--Gerhard \cite{vzGG13} (monograph, integer and polynomial arithmetic), Bernstein--Lange \cite{BL13} (precomputation vs. non-uniform advice framing), Corrigan-Gibbs--Kogan \cite{CGK18} and Yun \cite{Yun15} (model-scoped GGM preprocessing and multi-target lower bounds), and Jacobson \cite{Jac89} (succinct rank/select directories). For contemporary terminology on discrete logarithm factories we also note Al Aswad--Thom\'e--Pierrot \cite{ATP24} (contextual reference, not a logical proof input). Separately, we cite explicitly verified lemmas from our unrefereed January-2027 companion working drafts Preprints XV \cite{Kor27c} and XVII \cite{Kor27e}: zero-GCD radical smoothness, all-$q$ hyperelliptic smoothness (\code{Thms. 2(1) \& 4} of \cite{Kor27e}), and factorization-free PIR Howell reduction (\code{Thm. 3 \& Cor. 8} of \cite{Kor27e}) --- distinguishing clearly between established pre-2022 literature and companion working drafts.
\item \textbf{Quarantined December-2026 literature referenced solely in Part II (Section 5):} Zhang \cite{Zha26a} (\code{hexagon:2612.01628v2}, deterministic $L_{Q}[1/2, 2 \sqrt{6}]$ DLP in $\mathbb{F}_Q^\times$ in $\operatorname{poly}(\log Q)$ space), Zhang \cite{Zha26b} (\code{hexagon:2612.02490v1}, deterministic ECDLP over arbitrary $E / \mathbb{F}_Q$ in $L_{Q}[1/2, c]$ machine-checked in Lean 4 --- Theorem 1.1 --- and $L_{Q}[1/2, \sqrt{12}]$ by mathematical analysis --- Theorem 1.2), and Kiltz \cite{Kil26} (\code{hexagon:2612.03048v1}, deterministic $L_{Q}[1/2, 2]$ ECDLP in $2^{O(\sqrt{\log Q})}$ bits given a prime factorization of $\#E(\mathbb{F}_Q)$ or $\operatorname{ord}(P)$, and $L_{r}[1/2, 2]$ in $2^{O(\sqrt{\log r})}$ bits on a known prime-order subgroup $E[r]$ with $\log Q = (\log r)^{O(1)}$). Sussman \cite{Sus26} (\code{hexagon:2612.05203v1}, Theorem 5(4) on genus-2 Real Multiplication Jacobians for inert primes $\ell$) is analyzed in Proposition 6 as an explicit \textbf{non-instantiation barrier} rather than used as a positive oracle import.
\item \textbf{Specific contributions and delimited novelty:} Populating cyclic factor bases (or small prime-field seeds as in \cite[\S\, 2]{Kor27a}) directly via a cyclic oracle is elementary, and several individual auxiliary ingredients --- seed-based exact tables \cite{Kor27a,Kor27c}, coprime subgroup projections, and compact Jacobson static storage \cite[Prop. 6]{Kor27e} --- already appear in parts of our companion drafts XIII--XVII. The distinct main contribution of Preprint XVIII is the \textbf{unified mathematical and complexity-theoretic factory architecture including the all-characteristic non-cyclic rank-2 reduction}: (i) Lemmas 1--3, giving a complete, all-characteristic, constant-logical-query reduction from rank-2 ECDLP factor-base population to cyclic oracles $(\mathcal{O}_{\mathrm{EC}}, \mathcal{O}_{\mathrm{FF}})$ with zero factory-layer linear algebra (using only local $O(b)$-dimensional $\mathbb{F}_2$ elimination when $p = 2$) and deterministic pole-free cubic Miller evaluation; (ii) Theorem 1 \& Theorem 2, unifying direct-oracle factories across $E / \mathbb{F}_{q^n}$, $\mathbb{F}_{p^n}^\times$, and cyclic all-$q$ Jacobians with deterministic table exactness ($P_{\mathrm{dec}} = 1$ conditioned on a smooth decomposition) and proving the complete-cost $\beta = 1/2$ upper-bound complementarity profile and pointwise hybrid envelope against unseeded linear-algebraic baselines \cite{Kor27c,Kor27e} (explicitly distinguishing zero-error vs. bounded-error comparison models); (iii) Theorem 3 \& Propositions 4--5, integrating four structural optimizations into the direct-oracle framework (factorization-free subgroup-direct pre-oracle projection, stabilized Frobenius/CM/Kummer orbit quotienting under explicit geometric admissibility, keyless Jacobson TM+RAT addressing, and nested Core-Oracle decomposition expansion with deterministic and Las Vegas parallel span bounds); and (iv) Corollaries 1--5 \& Proposition 6, deriving the conditional consequences under Imports \cite{Zha26a,Zha26b,Kil26}, certifying non-vacuity of Corollary 4 inside $q \ge 1600$ at $q = 1601$, and proving the unconditional Rosati-symmetric inert-RM algebraic barrier.
\end{itemize}

\subsection{Computational model, notation, and glossary}

We adopt the exact \textbf{multitape Turing machine with logarithmic-cost random-access table (TM+RAT)} model of Preprints XV and XVII \cite[\S\, 1.2]{Kor27c}; \cite[\S\, 1.2]{Kor27e}: $O(1)$ deterministic work tapes, one read-only unbiased coin tape ($1$ bit step per transition), and a contiguous bit-indexed array $A[0, S)$ charging $\operatorname{bitlen}(a) + \ell$ bit steps for transferring $\ell$ consecutive bits at address $a$ ($\operatorname{bitlen}(x) := \lfloor \log_2 x \rfloor + 1$ for $x \ge 1$, $\operatorname{bitlen}(0) := 1$). Integer multiplication takes $\mathsf{M}(m) = O(m \log m)$ TM bit steps \cite{HvdH21} (or $O(m \log m \log \log m)$ in $O(m)$ bits \cite{SS71}); polynomial multiplication over $\mathbb{F}_q$ via nested Kronecker substitution \cite[\S\, 8.4]{vzGG13} takes $\mathsf{M}_{\mathrm{poly}}(g, q) = O(\mathsf{M}(b + g r \log(g r)))$ bit steps in $S_{\mathrm{loc}}(b) = O(b (\log b)^2)$ tape bits.

\textbf{Capped dyadic rejection sampling \& deterministic every-tape halting discipline.} Because an unbiased coin tape halting on every infinite bit tape can only produce dyadic output probabilities without an abort symbol, we adopt identically the \textbf{capped dyadic rejection discipline} of Preprint XVII \cite[\S\, 3]{Kor27e}: for any finite integer modulus $M \ge 2$ ($k := \lceil \log_2 M \rceil$), the primitive \code{SampleUniform}($M$) draws up to $\lceil 10 b \rceil$ independent $k$-bit blocks from the coin tape, accepting the first block $< M$ and returning deterministic \code{FAIL} if all $\lceil 10 b \rceil$ blocks fall in $[M, 2^k)$. Each block accepts with probability $M / 2^k \ge 1 / 2$, so \code{FAIL} occurs with probability $\le 2^{-10 b} \le Q^{-10}$, and \textbf{conditioned on acceptance the output is exact uniform on $\{0, \dots, M - 1\}$}. Every randomized procedure in Sections 2--4 (including Miller's algorithm, Lemma 2(3), Stage B, and Theorem 3) hard-caps \textbf{every} internal randomized subroutine (treating any internal \code{FAIL} as an unsuccessful outer attempt) and falls through on the exponentially rare all-attempt failure event to a \textbf{100\% deterministic} $O(\operatorname{poly}(b))$-space scan fallback ($O(b)$ working bits in odd characteristic and $O(b^2)$ working bits for $p = 2$ Artin--Schreier elimination in Lemma 2(3)) whose worst-case time multiplied by the failure tail is $o(1)$. Consequently, \textbf{every} algorithm in Theorems 1 \& 3 halts deterministically on \textbf{every} single infinite coin tape with zero output error and exact conditional uniformity on every accepted draw.

\textbf{Black-box cyclic oracle specification (logical queries, unified effective time bound $T_{\mathcal{O}}^{\mathrm{eff}}$, \& internal executions).} A \textbf{cyclic DLP oracle} $\mathcal{O}$ for a group family accepts a group description, a base element $B$, a target element $H$, and (optionally) the exact order $m = \operatorname{ord}(B)$ or its prime factorization, and outputs the least integer $x \in [0, \operatorname{ord}(B))$ with $[x] B = H$ (or $\bot$ if $H \notin \langle  B  \rangle$). Throughout, we distinguish strictly between the number of \textbf{logical queries} issued to the oracle interface (e.g., at most $1$ logical query in Lemma 1 and at most $1$ logical $\mathcal{O}_{\mathrm{EC}}$ plus at most $2$ logical $\mathcal{O}_{\mathrm{FF}}$ queries per point in Lemma 3) and the \textbf{effective per-query bit-time bound} $T_{\mathcal{O}}^{\mathrm{eff}}(Q)$ governing total bit steps:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Deterministic worst-case oracles:} each logical query performs exactly one deterministic execution in worst-case bit time $\le T_{\mathcal{O}}(Q)$ and working space $\le S_{\mathcal{O}}(Q)$ (e.g., Zhang \cite{Zha26a,Zha26b} and Kiltz \cite{Kil26} with factored order); in this case we set \textbf{$T_{\mathcal{O}}^{\mathrm{eff}}(Q) := T_{\mathcal{O}}(Q)$}.
\item \textbf{Las Vegas expected-time oracles:} to implement an \textbf{effective} step-capped wrapper on a uniform TM+RAT (as opposed to merely asserting the existence of an asymptotic upper bound), let $G_{\mathrm{max}} := |G|$ denote the group cardinality: we have $G_{\mathrm{max}} = N_E \le (\sqrt{Q} + 1)^2 < 4 Q$ on $E / \mathbb{F}_Q$, $G_{\mathrm{max}} = Q - 1 < Q$ on $\mathbb{F}_Q^\times$, and on every genus-$g$ Jacobian $\operatorname{Jac}(C)(\mathbb{F}_q)$ ($Q := q^g$, $q \ge 2$, $g \ge 1$) Weil's bound gives $G_{\mathrm{max}} \le (\sqrt{q} + 1)^{2 g} < Q^3$ unconditionally across \textbf{all} $q \ge 2$ and \textbf{all} variable $g \ge 1$ (since $(\sqrt{2} + 1)^2 < 5.83 < 8 = 2^3$ and for every $q \ge 3$, $(\sqrt{q} + 1)^2 < q^2 < q^3$, while $G_{\mathrm{max}} = O(Q)$ holds whenever $g$ is fixed or $q \ge g^2$; cf. \cite[\S\, 3]{Kor27e}). A Las Vegas oracle is supplied together with an explicit \textbf{$\operatorname{poly}(b)$-computable integer upper bound} $\widehat{T}_{\mathcal{O}}(Q) \ge \mathbb{E}[T_{\mathcal{O}}(Q)]$ (and worst-case space bound $S_{\mathcal{O}}(Q)$), normalized without loss of generality to $\widehat{T}_{\mathcal{O}}(Q) \le G_{\mathrm{max}} \operatorname{poly}(b) \le Q^3 \operatorname{poly}(b)$ (whenever a supplied cap exceeds the deterministic $O(G_{\mathrm{max}} \operatorname{poly}(b))$ cyclic scan cost, the wrapper simply invokes the deterministic scan directly); in this case we set \textbf{$T_{\mathcal{O}}^{\mathrm{eff}}(Q) := \widehat{T}_{\mathcal{O}}(Q)$} (noting that $\widehat{T}_{\mathcal{O}}$ is strictly separated from the unknown exact expectation $\mathbb{E}[T_{\mathcal{O}}]$ unless both agree up to $O(1)$). Each logical query is wrapped in \textbf{single-cap Markov epochs}: up to $K_{\mathrm{ep}} := \lceil 5 b \rceil$ independent internal executions each halted at $4 \widehat{T}_{\mathcal{O}}(Q)$ bit steps (failure probability per attempt $\le 1/4$ by Markov's inequality, combined failure tail $\le 4^{-5 b} = 2^{-10 b} \le Q^{-10}$ by \code{markov\us single\us cap\us epoch\us bound}, since $b = \lceil \log_2 Q \rceil \ge \log_2 Q$), followed on failure by the deterministic cyclic scan fallback ($O(b)$ enumeration-counter bits plus local group-arithmetic scratch space $S_{\mathrm{loc}}(b)$ on Jacobians, $O(\operatorname{poly}(b))$ total) of worst-case time $O(G_{\mathrm{max}} \operatorname{poly}(b)) = O(Q^3 \operatorname{poly}(b))$ (contributing $\le Q^{-10} \cdot O(Q^3 \operatorname{poly}(b)) = O(Q^{-7} \operatorname{poly}(b)) = o(1)$ to expectation across all three families, including arbitrary variable genus $g$). Thus one logical query executes $O(1)$ expected internal attempts in expected bit time \textbf{$O(T_{\mathcal{O}}^{\mathrm{eff}}(Q) + \operatorname{poly}(b))$} while halting deterministically on every infinite coin tape with absolute worst-case time $\le O(b \widehat{T}_{\mathcal{O}}(Q) + G_{\mathrm{max}} \operatorname{poly}(b)) = O(b Q^3 \operatorname{poly}(b))$ ($O(b Q \operatorname{poly}(b))$ on $E / \mathbb{F}_Q$, $\mathbb{F}_Q^\times$, and fixed-$g$ Jacobians). Note that for every \textbf{positive} output $x$, the wrapper checks $[x] B = H$ deterministically in $O(b \operatorname{poly}(b))$ bit steps; in Lemmas 1 and 3 and Theorem 3, every logical query is algebraically guaranteed to satisfy $H \in \langle  B  \rangle$, so zero error is certified unconditionally.
\end{itemize}

\begin{center}
\footnotesize\tablecode
\setlength{\tabcolsep}{3pt}
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}p{0.25\linewidth} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Symbol} & \textbf{Exact definition and role} \\
\midrule
$Q, L, b, L_{Q}[\alpha, c]$ & Group scale $Q := q^n$ (EC), $Q := p^n$ (extension field), or $Q := q^g$ (genus-$g$ Jacobian); $L := \ln Q$; $b := \lceil \log_2 Q \rceil$; $L_{Q}[\alpha, c] := \exp((c + o(1)) L^\alpha (\ln L)^{1 - \alpha})$. \\
$E(\mathbb{F}_Q), d_1, d_2, N_E$ & Elliptic curve group $E(\mathbb{F}_Q) \cong \mathbb{Z} / d_1 \mathbb{Z} \oplus \mathbb{Z} / d_2 \mathbb{Z}$ with $d_1 | d_2$, $N_E := \#E(\mathbb{F}_Q) = d_1 d_2$, $q_{\mathrm{gap}} := d_2 / d_1 \ge 1$, and $\gcd(d_1, p) = 1$ unconditionally in every characteristic $p \ge 2$. \\
$\mathcal{O}_{\mathrm{EC}}, \mathcal{O}_{\mathrm{FF}}, \mathcal{O}_{\mathrm{Jac}}$ & Black-box cyclic DLP oracles on $E(\mathbb{F}_Q)$, $\mathbb{F}_Q^\times$, and cyclic $\operatorname{Jac}(C)(\mathbb{F}_q)$ with unified effective per-query bit-time / space bounds $(T_{\mathrm{EC}}^{\mathrm{eff}}, S_{\mathrm{EC}})$, $(T_{\mathrm{FF}}^{\mathrm{eff}}, S_{\mathrm{FF}})$, $(T_{\mathrm{Jac}}^{\mathrm{eff}}, S_{\mathrm{Jac}})$ ($T^{\mathrm{eff}} := T$ if deterministic; $T^{\mathrm{eff}} := \widehat{T}$ if wrapped Las Vegas). \\
$S \in E(\mathbb{F}_{Q^3}) \setminus E(\mathbb{F}_Q)$ & Single cubic-extension Miller shift point (Lemma 2) avoiding all zeros and poles of all intermediate lines in $e_{d_1}(P, Q)$ for every $P, Q \in E[d_1]$. \\
$\mathcal{F}, N, P_{\mathrm{dec}}(\mathcal{T})$ & Canonical factor base of size $N := |\mathcal{F}|$; \textbf{conditional} decoding probability $P_{\mathrm{dec}}(\mathcal{T})$ \textbf{given} a valid factor-base decomposition hit --- \textbf{identically $1$} in Theorems 1 \& 3 (distinct from the decomposition routine's own hit rate $p_{\mathrm{hit}}$). \\
$r, h, B^{(r)}, w$ & Coprime prime subgroup order $r | N_E$, cofactor $h := N_E / r$ with $\gcd(r, h) = 1$, subgroup generator $B^{(r)} \in E[r] \setminus \{\mathcal{O}\}$, and inverse $w := h^{-1} \bmod r$ (Theorem 3). \\
$\omega', c_{\mathcal{O}}, c_B$ & Lifted residue-ring matrix-multiplication exponent $\omega' = 2.37286$ \cite{AW21,Bin80,Sch81,SM98}; oracle $L_{Q}[1/2, c_{\mathcal{O}}]$ constant; factor-base scale $N = L_{Q}[\beta, c_B]$. \\
\bottomrule
\end{tabularx}
\end{center}

\subsection{Overview of main results (Part I: Parametric Reductions $\cdot$ Part II: Conditional Instantiations)}

To orient the reader before the detailed proofs in Sections 2--5, we state our main theorems concisely:

\medskip\noindent \textbf{Theorem 1 (Unified Factory-Layer Linear-Algebra-Free Direct-Oracle Reduction --- Part I).} \emph{Given black-box cyclic DLP oracles $(\mathcal{O}_{\mathrm{EC}}, \mathcal{O}_{\mathrm{FF}}, \mathcal{O}_{\mathrm{Jac}})$ meeting the interface of \S\, 1.3 with effective per-query bounds $(T_{\mathrm{EC}}^{\mathrm{eff}}, T_{\mathrm{FF}}^{\mathrm{eff}}, T_{\mathrm{Jac}}^{\mathrm{eff}})$, there exist uniform Las Vegas TM+RAT factories obeying the capped dyadic rejection discipline of \S\, 1.3 --- halting deterministically on every infinite coin tape with \textbf{zero output error}, \textbf{zero offline relation collection}, \textbf{zero factor-base linear algebra at the factory layer}, \textbf{zero Hoeffding verification}, and \textbf{deterministic table exactness} --- meaning $P_{\mathrm{dec}}(\mathcal{T}) = 1$ \textbf{conditioned on} a factor-base decomposition hit (while finding a decomposition still requires $O(p_{\mathrm{hit}}^{-1})$ expected Stage-B trials):}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{\textbf{(A) Arbitrary (cyclic or non-cyclic) elliptic curves $E / \mathbb{F}_{q^n}$ in Diem's Regimes A and B \cite{Die11b,Die13}; \cite[Thm. 1]{Kor27e}:} Let $N := |\mathcal{F}|$ ($N \le 2 m q^d$ in Regime A; $N \le 2(q + 1)$ in Regime B with $q \ge q_0(n)$) and $E_{\mathrm{dec}}$ be Diem's decomposition exponent ($m n$ in Regime A; $n^2$ in Regime B). Stage A executes Schoof's point counting \cite{Sch85}, integer factorization of $N_E$ ($T_{\mathrm{fac}}(N_E) = L_{Q}[1/2, 3/2]$ via Pomerance \cite{Pom87}, or deterministic $\operatorname{poly}(b)$ when $N_E$ is prime or has a $B_0$-smooth cofactor via AKS \cite{AKS04}), Miller's generating pair \cite{Mil04}, Lemma 1 (at most $1$ logical query to $\mathcal{O}_{\mathrm{EC}}$), Lemma 2 (one cubic shift $S$), and Lemma 3 on each $F_i \in \mathcal{F}$ (at most $1$ logical query to $\mathcal{O}_{\mathrm{EC}}$ and at most $2$ logical queries to $\mathcal{O}_{\mathrm{FF}}$ per point --- $0$ to $\mathcal{O}_{\mathrm{FF}}$ when $d_1 = 1$, and $0$ to $\mathcal{O}_{\mathrm{EC}}$ when $d_1 = d_2$), achieving:}
\begin{align*}
\mathbb{E}[T_{\mathrm{pre}}] &= O(T_{\mathrm{fac}}(N_E) + N \cdot (\mathbf{1}_{d_1 < d_2} T_{\mathrm{EC}}^{\mathrm{eff}}(Q) + \mathbf{1}_{d_1 > 1} T_{\mathrm{FF}}^{\mathrm{eff}}(Q) + \operatorname{poly}(b))),  \\
    S_{\mathrm{pre,work}} &= O(N b + S_{\mathrm{fac}}(N_E) + S_{\mathrm{EC}}(Q) + \mathbf{1}_{d_1 > 1} S_{\mathrm{FF}}(Q) + \operatorname{poly}(b)),  \\
    S_{\mathrm{static}} &= O(N b), \quad  \mathbb{E}[T_{\mathrm{onl}}] = O(e^{C_0 E_{\mathrm{dec}}} \operatorname{poly}(b)), \quad  S_{\mathrm{onl,work}} = O(e^{C_1 E_{\mathrm{dec}}} \operatorname{poly}(b)).
\end{align*}
\emph{(In particular, for every fixed extension degree $n \ge 2$ in Regime B, $e^{C_1 n^2} = O_{n}(1)$, so $S_{\mathrm{onl,work}} = O_{n}(\operatorname{poly}(b))$.)} Every Stage-B query $(P, Q_0) \in E(\mathbb{F}_{q^n})^2$ returns exact $\operatorname{ord}(P)$ and either verified least $x \in [0, \operatorname{ord}(P))$ or deterministic $\bot$ (and exact arbitrary-base DDH in $4$ decodings).
\item \emph{\textbf{(B) Finite extension fields $\mathbb{F}_{p^n}^\times = (\mathbb{F}_{p}[X]/(f(X)))^\times$ for all $p \ge 2$, $n \ge 2$, and $d_0 \in \{1, \dots, n - 1\}$ \cite[Thm. 1]{Kor27c}:} Let $N := |\mathcal{I}_{\le d_0}| \le 2 p^{d_0}$ (noting \textbf{$p \le N$} for every $d_0 \ge 1$ because $\mathcal{I}_{\le d_0}$ contains all $p$ monic linear polynomials $X + a$) and $u := (n - 1) / d_0$. Stage A factors $G := Q - 1$, finds a certified primitive root $b_0$, builds the deterministic subfield table $\mathsf{FpLog}$ in $O(p (b + \mathsf{M}(b_p))) \le O(N (b + \mathsf{M}(b_p)))$ bit steps (\code{fp\us table\us init\us absorbed\us into\us factor\us base}), and issues one logical query to $\mathcal{O}_{\mathrm{FF}}$ per $g_i \in \mathcal{I}_{\le d_0}$ with deterministic verification $b_0^{\widehat{\ell}_i} \equiv g_i \pmod{f}$, achieving:}
\begin{align*}
\mathbb{E}[T_{\mathrm{pre}}] &= O(T_{\mathrm{fac}}(Q - 1) + p (b + \mathsf{M}(b_p)) + N (T_{\mathrm{FF}}^{\mathrm{eff}}(Q) + \operatorname{poly}(b)))  \\
                  &= O(T_{\mathrm{fac}}(Q - 1) + N (T_{\mathrm{FF}}^{\mathrm{eff}}(Q) + \operatorname{poly}(b))),  \\
    S_{\mathrm{pre,work}} &= O(N b + S_{\mathrm{fac}}(Q - 1) + S_{\mathrm{FF}}(Q) + S_{\mathrm{loc}}(b)),  \\
    S_{\mathrm{static}} &= O(N b), \quad  \mathbb{E}[T_{\mathrm{onl}}] = O(\rho(u)^{-1} (b \mathsf{M}_{\mathrm{poly}}(n, p) \log b + b^2)), \quad  S_{\mathrm{onl,work}} = S_{\mathrm{loc}}(b).
\end{align*}
\emph{In particular, for every fixed $n \ge 2$ ($d_0 = 1$, $N = p = Q^{1/n}$), $\mathbb{E}[T_{\mathrm{onl}}] = O_{n}(b^2 \log b)$ and the offline working-space upper bound drops from $O(Q^{2/n} b + L_{Q}[1/2, 3/2])$ in Preprint XV \cite[Cor. 3]{Kor27c} to $O(Q^{1/n} b + S_{\mathrm{fac}} + S_{\mathrm{FF}} + S_{\mathrm{loc}}(b))$ (strictly $O(Q^{1/n} b)$ whenever $S_{\mathrm{fac}} + S_{\mathrm{FF}} = O(Q^{1/n} b)$).}
\item \emph{\textbf{(C) Cyclic imaginary hyperelliptic Jacobians $\operatorname{Jac}(C)(\mathbb{F}_q)$ across all $q \ge 2$ ($Q := q^g$, $g \ge 2$, supplied generator $B$ of exact order $G_C$):} For any cutoff $d_0 \in \{1, \dots, g\}$ inside the smoothness domain of Preprint XV \cite[Thm. 2]{Kor27c} ($q \ge 100 g^4$) or Preprint XVII \cite[Thms. 2(1) \& 4]{Kor27e} (all $q \ge 2$), issuing one logical query to $\mathcal{O}_{\mathrm{Jac}}$ per split/ramified degree-$\le d_0$ affine place $D_i \in \mathcal{F}_{\le d_0}$ ($N \le 4 q^{d_0}$) achieves:}
\begin{align*}
\mathbb{E}[T_{\mathrm{pre}}] &= O(N (T_{\mathrm{Jac}}^{\mathrm{eff}}(Q) + \operatorname{poly}(b))), \quad  S_{\mathrm{pre,work}} = O(N b + S_{\mathrm{Jac}}(Q) + S_{\mathrm{loc}}(b)),  \\
    S_{\mathrm{static}} &= O(N b), \quad  \mathbb{E}[T_{\mathrm{onl}}] = O(p_{\mathrm{hit}}(C, d_0)^{-1} (b \mathsf{M}_{\mathrm{poly}}(g, q) \log b + b^2)), \quad  S_{\mathrm{onl,work}} = S_{\mathrm{loc}}(b).
\end{align*}
\end{itemize}

\medskip\noindent \textbf{Theorem 2 (Complete-Cost $\beta = 1/2$ Upper-Bound Complementarity \& Pointwise Hybrid Envelope --- Part I).} \emph{Fix any factory regime with exact factor-base scale $N = L_{Q}[\beta, c_B]$ ($\beta \in (0, 1), c_B > 0$), initialization bound $U_{\mathrm{init}}(Q) = O(N \operatorname{poly}(b))$ (covering point counting, generator/basis setup, factor-base enumeration, and in Theorem 1(B) the subfield table $\mathsf{FpLog}$ since $p \le N$ by \code{fp\us table\us init\us absorbed\us into\us factor\us base}), Stage-B single-relation upper bound $U_{\mathrm{onl}}(Q)$, factoring upper bound $U_{\mathrm{fac}}(Q)$ (with $U_{\mathrm{fac}} := 0$ in Theorem 1(C) and Theorem 3, or $U_{\mathrm{fac}}(Q) = L_{Q}[1/2, c_{\mathrm{fac}}]$ with $c_{\mathrm{fac}} = 3/2$ in Theorem 1(A)--(B)), and cyclic oracle effective bounds $T_{\mathcal{O}}^{\mathrm{eff}}(Q) \le U_{\mathcal{O}}(Q) = L_{Q}[1/2, c_{\mathcal{O}}]$ ($c_{\mathcal{O}} > 0$) and $S_{\mathcal{O}}(Q) \le L_{Q}[1/2, c_S]$ ($c_S \ge 0$). Define the \textbf{complete} Stage-A expected bit-time and working-space comparison upper-bound functions (strictly comprising the explicitly listed Stage-A initialization, factoring, relation-collection, linear-algebra, oracle-setup/population, and verification components; Lemma 1's at most $1$ setup query to $\mathcal{O}_{\mathrm{EC}}$ is absorbed into $O(N (U_{\mathcal{O}} + \operatorname{poly}(b)))$) of (i) the \textbf{direct (unseeded)} Storjohann--Mulders linear-algebraic baseline:}
\begin{align*}
U_{\mathrm{LA}}^{\mathrm{tot}}(Q) &:= U_{\mathrm{fac,LA}}(Q) + U_{\mathrm{init}}(Q) + b N \cdot U_{\mathrm{onl}}(Q) + b N^{\omega'} \operatorname{polylog}(N b),  \\
  S_{\mathrm{LA}}^{\mathrm{work}}(Q) &:= N^2 b + N b^2 + S_{\mathrm{fac,LA}}(Q) + S_{\mathrm{onl,work}}(Q),
\end{align*}
\emph{(applying to unseedable subexponential factor-base scales $N = L_{Q}[\beta, c_B]$ with $\beta \in (0, 1)$, such as Diem Regime-A boundary splits $\lfloor n/6 \rfloor < m \le \lfloor n/2 \rfloor$ in the linear-algebra-dominated range, growing-degree extension fields with $d_0 \in \{1, 2\}$, and all-$q$ Jacobians with $d_0 < 9 k_1^*$; fixed extension degrees $n \ge 2$ where $N = \Theta(Q^{1/n})$ --- formally the $\beta = 1$ boundary --- are treated directly in Corollaries 1 \& 3, and decomposition-dominated growing-degree regimes where $U_{\mathrm{onl}} \gg L_{Q}[\beta]$ are treated separately in Corollary 2(2); here $S_{\mathrm{onl,work}}(Q)$ denotes the worst-case Stage-B single-relation decomposition workspace --- $S_{\mathrm{loc}}(b) = O(b (\log b)^2)$ in Theorems 1(B)--(C) and $O(e^{C_1 E_{\mathrm{dec}}} \operatorname{poly}(b)) \le U_{\mathrm{onl}}(Q)$ in Theorem 1(A) --- while $U_{\mathrm{fac,LA}} = S_{\mathrm{fac,LA}} = 0$ for factorization-free PIR-SM baselines in \cite[Thm. 3]{Kor27e} and $U_{\mathrm{fac,LA}} = S_{\mathrm{fac,LA}} = L_{Q}[1/2, 3/2]$ for factored-order baselines; both space functions are defined up to fixed implementation-dependent constant TM+RAT factors) against (ii) Theorem 1 / Theorem 3's Direct Factor-Base Oracle schedule:}
\begin{gather*}
U_{\mathrm{Ora}}^{\mathrm{tot}}(Q) := U_{\mathrm{fac}}(Q) + U_{\mathrm{init}}(Q) + N (U_{\mathcal{O}}(Q) + \operatorname{poly}(b)), \\
 S_{\mathrm{Ora}}^{\mathrm{work}}(Q) := N b + S_{\mathrm{fac}}(Q) + S_{\mathcal{O}}(Q) + S_{\mathrm{loc}}(b).
\end{gather*}
\emph{Explicit algorithmic realization \& error-model alignment across the three group families: (a) on all-$q$ hyperelliptic Jacobians (Theorem 1(C)), the matched baseline is Preprint XVII \cite[Thm. 3(1) \& Cor. 8]{Kor27e} (both zero-error, supplied basis/generator, $U_{\mathrm{fac,LA}} = U_{\mathrm{fac}} = 0$); (b) on elliptic curves $E / \mathbb{F}_{q^n}$ (Theorem 1(A) \& Theorem 3), the zero-error matched baselines are Preprint XVII Part I \cite[Thm. 1]{Kor27e} (general curves with $U_{\mathrm{fac,LA}} = U_{\mathrm{fac}} = L_{Q}[1/2, 3/2]$) and Part II \cite[Thm. 3(2a)--(2b)]{Kor27e} (prime-order / $B_0$-smooth-cofactor curves or supplied generating pair, zero-error with $U_{\mathrm{fac,LA}} = 0$; whereas on arbitrary curves without a supplied generating pair, Preprint XVII \cite[Thm. 3(3)]{Kor27e} removes $U_{\mathrm{fac,LA}}$ at the trade-off of bounded error $\le Q^{-c}$, strictly distinguished from Theorem 1(A)'s zero-error contract, while Theorem 3 on $E[r]$ is zero-error and factorization-free); (c) on extension fields $\mathbb{F}_{p^n}^\times$ (Theorem 1(B), not covered by Preprint XVII), the matched zero-error baseline is Preprint XV \cite[Thm. 1 \& Cor. 3]{Kor27c} (Howell $O(b^3 N^3 / \log b)$, or with the multi-modular Storjohann--Mulders lifting of \cite[Lem. 2(1)]{Kor27e} applied modulo each prime power $\ell^e || Q - 1$, zero-error with $U_{\mathrm{fac,LA}} = U_{\mathrm{fac}} = L_{Q}[1/2, 3/2]$ on both sides). All comparisons below hold strictly between these defined upper-bound functions $(U_{\mathrm{LA}}^{\mathrm{tot}}, S_{\mathrm{LA}}^{\mathrm{work}})$ and $(U_{\mathrm{Ora}}^{\mathrm{tot}}, S_{\mathrm{Ora}}^{\mathrm{work}})$ (assuming $U_{\mathrm{fac,LA}} = 0$ in parts (1) and (3) where sub-$L_{Q}[1/2]$ space or factorization-free PIR-SM is invoked; they do \textbf{not} assert lower bounds on actual runtimes or universal optimality over all algorithms):}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{Sub-half regime $\beta \in (0, 1/2)$ (\code{beta\us half\us sub\us half\us upper\us bound\us dichotomy}):} For factorization-free PIR-SM ($U_{\mathrm{fac,LA}} = S_{\mathrm{fac,LA}} = 0$, e.g. \cite[Thm. 3(1)--(3)]{Kor27e}) whenever $S_{\mathrm{onl,work}}(Q) \le L_{Q}[\beta, 2 c_B]$ (automatic in Theorems 1(B)--(C) where $S_{\mathrm{onl,work}} = S_{\mathrm{loc}}(b)$, and in Theorem 1(A) whenever $e^{C_1 E_{\mathrm{dec}}} \le L_{Q}[\beta, 2 c_B]$), the working-space upper bound satisfies $S_{\mathrm{LA}}^{\mathrm{work}}(Q) = L_{Q}[\beta, 2 c_B] \ll L_{Q}[1/2]$ (sub-$L_{Q}[1/2]$ persistent and temporary space, zero oracle dependency). For the \textbf{complete} Stage-A time upper bounds, a sharp dichotomy holds:}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{whenever \textbf{$b \cdot U_{\mathrm{onl}}(Q) = o(U_{\mathcal{O}}(Q))$} (automatically satisfied if $U_{\mathrm{onl}}(Q) \le L_{Q}[\alpha', O(1)]$ with $\alpha' < 1/2$ or $U_{\mathrm{onl}}(Q) = L_{Q}[1/2, c_{\mathrm{onl}}]$ with $c_{\mathrm{onl}} < c_{\mathcal{O}}$), every term of $U_{\mathrm{LA}}^{\mathrm{tot}}(Q)$ is strictly $o(N U_{\mathcal{O}}(Q))$, yielding $U_{\mathrm{LA}}^{\mathrm{tot}}(Q) = o(U_{\mathrm{Ora}}^{\mathrm{tot}}(Q))$ (note that $U_{\mathrm{onl}} = o(U_{\mathcal{O}})$ alone is insufficient because of the factor $b$);}
\item \emph{conversely, on hyperelliptic Jacobians where $U_{\mathrm{onl}}(Q) = L_{Q}[1 - \beta, (1 - \beta)/c_B] \gg L_{Q}[1/2]$ (since $1 - \beta > 1/2$), relation collection drives $U_{\mathrm{LA}}^{\mathrm{tot}}(Q) = L_{Q}[1 - \beta, (1 - \beta)/c_B]$, whereas the Direct Oracle avoids relation collection and achieves $U_{\mathrm{Ora}}^{\mathrm{tot}}(Q) = L_{Q}[1/2, \max(c_{\mathrm{fac}}, c_{\mathcal{O}})] = o(U_{\mathrm{LA}}^{\mathrm{tot}}(Q))$ (at the trade-off of importing $\mathcal{O}$ and its space $S_{\mathcal{O}}$).}
\end{itemize}
\item \emph{\textbf{Super-half regime $\beta \in (1/2, 1)$ (\code{beta\us half\us super\us half\us upper\us bound\us reduction}):} Regardless of whether $U_{\mathrm{fac,LA}} = 0$ or $L_{Q}[1/2, 3/2]$ (since $L_{Q}[1/2] = o(L_{Q}[\beta])$), whenever $U_{\mathrm{onl}}(Q) \le L_{Q}[\beta, o(1)]$ and worst-case $S_{\mathrm{onl,work}}(Q) \le L_{Q}[\beta, o(1)]$ (noting that for randomized routines worst-case space is an independent bound rather than automatically implied by expected time, yet is satisfied identically by all three concrete Stage-B routines of Theorem 1: $S_{\mathrm{onl,work}} = S_{\mathrm{loc}}(b)$ in Theorems 1(B)--(C) and $S_{\mathrm{onl,work}} = O(e^{C_1 E_{\mathrm{dec}}} \operatorname{poly}(b))$ with $C_1 < C_0$ in Theorem 1(A) by \cite[Thm. 1(2)]{Kor27e}), we have $U_{\mathrm{LA}}^{\mathrm{tot}}(Q) = L_{Q}[\beta, \omega' c_B]$ ($2.37286 c_B$) whereas $U_{\mathrm{Ora}}^{\mathrm{tot}}(Q) = L_{Q}[\beta, 1.000 c_B] = o(U_{\mathrm{LA}}^{\mathrm{tot}}(Q))$, and likewise $S_{\mathrm{Ora}}^{\mathrm{work}}(Q) = L_{Q}[\beta, 1.000 c_B] = o(S_{\mathrm{LA}}^{\mathrm{work}}(Q))$ (reducing the working-space exponent from $2 c_B$ to $c_B$), while certifying $P_{\mathrm{dec}}(\mathcal{T}) = 1$.}
\item \emph{\textbf{Critical point $\beta = 1/2$ --- leading-exponent separation (\code{beta\us half\us complete\us cost\us crossover\us exact}, \code{complete\us cost\us max\us lt\us iff}):} When $U_{\mathrm{onl}}(Q) = L_{Q}[1/2, c_{\mathrm{onl}}]$ ($c_{\mathrm{onl}} \ge 0$) and $U_{\mathrm{fac,LA}} = 0$ (or $c_{\mathrm{fac,LA}} \le \max(c_B + c_{\mathrm{onl}}, \omega' c_B)$), the complete Stage-A upper-bound functions have exact leading $L_{Q}[1/2]$-exponents $e_{\mathrm{LA}} := \max(c_B + c_{\mathrm{onl}}, \omega' c_B)$ and $e_{\mathrm{Ora}} := \max(c_{\mathrm{fac}}, c_B + c_{\mathcal{O}})$ (with $c_{\mathrm{fac}} := 0$ when $U_{\mathrm{fac}} = 0$). Strict separation of leading exponents $e_{\mathrm{Ora}} < e_{\mathrm{LA}}$ holds iff $\max(c_{\mathrm{fac}}, c_B + c_{\mathcal{O}}) < \max(c_B + c_{\mathrm{onl}}, \omega' c_B)$, and \textbf{implies} $U_{\mathrm{Ora}}^{\mathrm{tot}}(Q) = o(U_{\mathrm{LA}}^{\mathrm{tot}}(Q))$ (symmetrically, $e_{\mathrm{LA}} < e_{\mathrm{Ora}} \Longrightarrow U_{\mathrm{LA}}^{\mathrm{tot}}(Q) = o(U_{\mathrm{Ora}}^{\mathrm{tot}}(Q))$; on the boundary $e_{\mathrm{Ora}} = e_{\mathrm{LA}}$, leading $L_{Q}[1/2]$-constants alone do not determine which upper bound is smaller because lower-order $o(1)$-exponent terms govern the ratio). Whenever $c_{\mathrm{fac}} \le c_B + c_{\mathcal{O}}$:}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{for $c_{\mathrm{onl}} \le (\omega' - 1) c_B$, $e_{\mathrm{Ora}} < e_{\mathrm{LA}} \Longleftrightarrow c_{\mathcal{O}} < (\omega' - 1) c_B \Longleftrightarrow c_B > c_B^* := c_{\mathcal{O}} / (\omega' - 1) \approx c_{\mathcal{O}} / 1.37286$;}
\item \emph{for $c_{\mathrm{onl}} \ge (\omega' - 1) c_B$, $e_{\mathrm{Ora}} < e_{\mathrm{LA}} \Longleftrightarrow c_{\mathcal{O}} < c_{\mathrm{onl}}$.}
\end{itemize}
\item \emph{\textbf{Abstract pointwise hybrid envelope vs. effective algorithmic selection (\code{hybrid\us envelope\us pointwise\us le\us and\us strict\us split}):} Mathematically, the comparison envelope $U_{\mathrm{hyb}}(Q) := \min(U_{\mathrm{LA}}^{\mathrm{tot}}(Q), U_{\mathrm{Ora}}^{\mathrm{tot}}(Q))$ satisfies $U_{\mathrm{hyb}} \le U_{\mathrm{LA}}^{\mathrm{tot}}$ and $U_{\mathrm{hyb}} \le U_{\mathrm{Ora}}^{\mathrm{tot}}$ everywhere (equaling one of the two at every point), with strict inequality against $U_{\mathrm{LA}}^{\mathrm{tot}}$ wherever $U_{\mathrm{Ora}}^{\mathrm{tot}} < U_{\mathrm{LA}}^{\mathrm{tot}}$ and against $U_{\mathrm{Ora}}^{\mathrm{tot}}$ wherever $U_{\mathrm{LA}}^{\mathrm{tot}} < U_{\mathrm{Ora}}^{\mathrm{tot}}$. \textbf{Effective realization:} Because asymptotic expressions containing unspecified constants and $o(1)$-terms are not automatically numerically comparable, achieving the hybrid bound \textbf{algorithmically} in $\operatorname{poly}(b)$ selection time requires two explicit \textbf{$\operatorname{poly}(b)$-computable integer upper-bound functions} $\widehat{U}_{\mathrm{LA}}(Q), \widehat{U}_{\mathrm{Ora}}(Q)$ for the two Stage-A procedures; given such explicit bounds, evaluating both and executing the schedule with the smaller value attains $\min(\widehat{U}_{\mathrm{LA}}(Q), \widehat{U}_{\mathrm{Ora}}(Q))$ deterministically in $\operatorname{poly}(b)$ overhead, inheriting the exact input and error guarantee of the selected branch (in particular preserving deterministic zero error whenever both candidates satisfy a matched zero-error contract).}
\end{enumerate}

\medskip\noindent \textbf{Theorem 3 (Factorization-Free Subgroup-Direct Pre-Oracle Projection --- Part I).} \emph{Let $E / \mathbb{F}_{q^n}$ be \textbf{any} elliptic curve (cyclic or non-cyclic) in Diem Regime A or B with canonical $x$-coordinate domain of size $M_{\mathrm{dom}}$ ($M_{\mathrm{dom}} = q + 1$ in Regime B; $M_{\mathrm{dom}} \le m q^d$ in Regime A), and let $r | N_E$ be a known prime divisor satisfying $\gcd(r, h) = 1$ for $h := N_E / r$ (which holds \textbf{unconditionally automatically} for every prime $r > \sqrt{Q} + 1$ by \code{prime\us gt\us hasse\us forces\us cyclic\us coprime\us subgroup}, even when $d_1 > 1$). Targeting discrete logarithms \textbf{solely inside the prime-order subgroup $E(\mathbb{F}_{q^n})[r] \cong \mathbb{Z} / r \mathbb{Z}$} (returning deterministic $\bot$ for targets outside $E[r]$), Stage A projects every factor-base point $F_i \mapsto [h] F_i \in E[r]$ \textbf{before} querying $\mathcal{O}_{\mathrm{EC}}$ on $E[r]$, without factoring $h$, without Miller's algorithm, without Weil pairings, and with \textbf{zero} logical queries to $\mathcal{O}_{\mathrm{FF}}$, storing only $\widetilde{\ell}_i \in [0, r)$. Then:}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{$\mathbb{E}[T_{\mathrm{pre}}] = O(N (T_{\mathrm{EC}}^{\mathrm{eff}}(Q, r) + \operatorname{poly}(b)))$ (replacing $T_{\mathrm{EC}}^{\mathrm{eff}}(Q)$ by the subgroup-order effective bound $T_{\mathrm{EC}}^{\mathrm{eff}}(Q, r)$ and completely removing $T_{\mathrm{fac}}(N_E)$),}
\item \emph{\textbf{Explicit keyed vs. keyless persistent and working space:} Using explicit $x$-keys, $S_{\mathrm{static}} = N (b + \lceil \log_2 r \rceil) + O(N) = O(N b)$ bits and $S_{\mathrm{pre,work}} = O(N b + S_{\mathrm{EC}}(Q, r) + \operatorname{poly}(b))$ bits; pairing with the keyless Jacobson two-level rank directory of Proposition 5(1) removes the $N b$-bit key array and yields \textbf{$S_{\mathrm{static}} = N \lceil \log_2 r \rceil + (1 + o(1)) M_{\mathrm{dom}}$ bits} and $S_{\mathrm{pre,work}} = O(N \lceil \log_2 r \rceil + M_{\mathrm{dom}} + S_{\mathrm{EC}}(Q, r) + \operatorname{poly}(b))$ bits --- simplifying to \textbf{$N \lceil \log_2 r \rceil + O(N)$ bits} whenever $M_{\mathrm{dom}} = O(N)$, which holds unconditionally in \textbf{both} standard Diem regimes: (a) in Regime A via the positive lift-density split selection of \cite[\S\, 3]{Kor27e}, and (b) in Regime B ($q \ge q_0(n) \ge 2^{7 n}$ with an admissible $\mathbb{F}_{q^n}$-rational covering $\varphi = \alpha \circ x|_E$ satisfying Diem's 2011 Condition 2.7 \cite{Die11b}) directly via \textbf{Diem's Proposition 4.11 \cite{Die11b}}, which guarantees $|\mathcal{F}_{\mathrm{geom}}| \ge (q + 1) / 2$ and hence $N \ge (q + 1) / 4$, i.e., $M_{\mathrm{dom}} = q + 1 \le 4 N$ unconditionally (note that in Regime B a base-field-rational covering defined over $\mathbb{F}_q$ --- even after a shift $\mu \in \operatorname{PGL}_2(\mathbb{F}_q)$ --- has a Frobenius-stable ramification set and therefore cannot satisfy Diem's 2011 Condition 2.7 for $n \ge 2$, so Regime B always uses an $\mathbb{F}_{q^n}$-rational shift $\alpha \in \operatorname{PGL}_2(\mathbb{F}_{q^n}) \setminus \operatorname{PGL}_2(\mathbb{F}_q)$; for any other custom structured domain, $N / M_{\mathrm{dom}} \ge \gamma_0 > 0$ is an explicit hypothesis),}
\item \emph{Stage B uses the capped dyadic rejection samplers of \S\, 1.3 to draw $(u, R)$ (exact uniform on $\mathbb{Z} / r \mathbb{Z} \times E(\mathbb{F}_Q)$ conditioned on non-\code{FAIL}), forms $T_{\mathrm{rand}} := T + [u] B^{(r)} + [r] R$ (\textbf{exact uniform} on all of $E(\mathbb{F}_Q)$ conditioned on non-\code{FAIL} by \code{cofactor\us map\us bijective\us on\us gh}), annihilates $[r] R$ identically via $[h]([r] R) = \mathcal{O}$, and recovers $x := (h^{-1} \sum v_i \widetilde{\ell}_i - u) \bmod r$ with deterministic zero error (\code{subgroup\us direct\us recovery\us exact}), deterministic every-tape halting, and $P_{\mathrm{dec}} = 1$ (conditioned on a decomposition hit).}
\end{itemize}

\section{Three all-characteristic rank-2 elliptic-curve primitives (Proofs of Lemmas 1--3)}

This section proves Lemmas 1, 2, and 3 in complete, self-contained, human-verifiable detail over \textbf{arbitrary} finite fields $\mathbb{F}_Q$ of \textbf{arbitrary} characteristic $p \ge 2$ (including long Weierstrass curves in characteristics $p = 2, 3$). The finite integer, modular, group-cardinality, and density steps are formally verified in \code{DirectFactorBaseOracle\allowbreak.lean}, while algebraic-geometric inputs (Sylow $p$-torsion cyclicity, B\'ezout's theorem, and Weil reciprocity) are proved on paper as delimited in Section 6; all three primitives are additionally exercised by the live regression suite \code{direct\us oracle\us check.py}.

\subsection{Lemma 1: Global 1-call Sylow-swap direct-sum basis extraction without factory-layer linear algebra}

Let $E / \mathbb{F}_Q$ be any nonsingular elliptic curve in long Weierstrass form
\[
E : y^2 + a_1 x y + a_3 y = x^3 + a_2 x^2 + a_4 x + a_6 \quad  (a_1, a_2, a_3, a_4, a_6 \in \mathbb{F}_Q).
\]
By the structure theorem for elliptic curves over finite fields, $E(\mathbb{F}_Q) \cong \mathbb{Z} / d_1 \mathbb{Z} \oplus \mathbb{Z} / d_2 \mathbb{Z}$ for unique positive integers $d_1 | d_2$ with $d_1 d_2 = N_E := \#E(\mathbb{F}_Q)$. Given $N_E$ (Schoof \cite{Sch85}) and its prime factorization $N_E = \prod_{\ell | N_E} \ell^{v_\ell}$, Miller's algorithm \cite[Alg. 2 \& Thm. 5]{Mil04} computes a generating pair $(P_1, P_2) \in E(\mathbb{F}_Q)^2$ with $\langle  P_1, P_2  \rangle = E(\mathbb{F}_Q)$ in expected $\operatorname{poly}(b)$ bit time. However, $\langle  P_1  \rangle \cap \langle  P_2  \rangle$ can be nontrivial (for instance, on $E(\mathbb{F}_131) \cong \mathbb{Z} / 5 \mathbb{Z} \oplus \mathbb{Z} / 25 \mathbb{Z}$, two generators $P_1, P_2$ can \textbf{both} have order $25$).

\medskip\noindent \textbf{Lemma 1 (Global 1-Call Sylow-Swap Direct-Sum Extraction).} \emph{Let $E / \mathbb{F}_Q$ be any elliptic curve ($p \ge 2$) with known prime factorization $N_E = \prod_{\ell | N_E} \ell^{v_\ell}$ and a given generating pair $\langle  P_1, P_2  \rangle = E(\mathbb{F}_Q)$. Given a cyclic ECDLP oracle $\mathcal{O}_{\mathrm{EC}}$ on $E(\mathbb{F}_Q)$ with effective per-query bound $T_{\mathrm{EC}}^{\mathrm{eff}}(Q)$ (\S\, 1.3), there is a TM+RAT algorithm --- deterministic with worst-case time $O(\mathbf{1}_{1 < d_1 < d_2} T_{\mathrm{EC}}^{\mathrm{eff}}(Q) + \operatorname{poly}(b))$ if $\mathcal{O}_{\mathrm{EC}}$ is deterministic, and Las Vegas with deterministic every-tape halting and expected bit time $O(\mathbf{1}_{1 < d_1 < d_2} T_{\mathrm{EC}}^{\mathrm{eff}}(Q) + \operatorname{poly}(b))$ if $\mathcal{O}_{\mathrm{EC}}$ is wrapped via \S\, 1.3 --- that outputs with zero error integers $d_1 | d_2$ ($d_1 d_2 = N_E$) and points $B_1, B_2 \in E(\mathbb{F}_Q)$ satisfying the exact direct-sum decomposition}
\begin{gather*}
E(\mathbb{F}_Q) = \langle  B_1  \rangle \oplus \langle  B_2  \rangle \cong \mathbb{Z} / d_1 \mathbb{Z} \oplus \mathbb{Z} / d_2 \mathbb{Z}, \\
 \operatorname{ord}(B_1) = d_1, \quad  \operatorname{ord}(B_2) = d_2,
\end{gather*}
\emph{issuing \textbf{at most one single logical query} to $\mathcal{O}_{\mathrm{EC}}$ (\textbf{zero} logical queries if $d_1 = 1$ or $d_1 = d_2$), \textbf{zero} logical queries to $\mathcal{O}_{\mathrm{FF}}$, and \textbf{zero} factory-layer linear algebra, in working space $O(S_{\mathrm{EC}}(Q) + \operatorname{poly}(b))$.}

\medskip\noindent \textbf{Proof.} We execute three completely elementary steps:

\textbf{Step 1 (Sylow-$\ell$ projection and order alignment).} For each distinct prime divisor $\ell | N_E$ (at most $\omega(N_E) = O(b / \log b)$ primes), put $M_\ell := N_E / \ell^{v_\ell}$ and project both generators onto the $\ell$-Sylow subgroup $G_\ell := E[\ell^\infty](\mathbb{F}_Q) \cong \mathbb{Z} / \ell^{e_1} \mathbb{Z} \oplus \mathbb{Z} / \ell^{e_2} \mathbb{Z}$ ($0 \le e_1 \le e_2$, $e_1 + e_2 = v_\ell$):
\[
P_{1, \ell} := [M_\ell] P_1, \quad  P_{2, \ell} := [M_\ell] P_2 \in G_\ell.
\]
Because $\gcd(M_\ell, \ell^{v_\ell}) = 1$, multiplication by $M_\ell$ is an automorphism of $G_\ell$ and annihilates every $\ell'$-Sylow component ($\ell' \ne \ell$). Hence $\langle  P_{1, \ell}, P_{2, \ell}  \rangle = G_\ell$. Compute the exact orders $\operatorname{ord}(P_{1, \ell}) = \ell^{a_1}$ and $\operatorname{ord}(P_{2, \ell}) = \ell^{a_2}$ by repeatedly multiplying by $\ell$ ($\le v_\ell$ scalar multiplications by $\ell$, totaling $O(v_\ell \log \ell)$ curve operations). Since $G_\ell$ is an abelian $\ell$-group of exponent $\ell^{e_2}$ generated by $\{P_{1, \ell}, P_{2, \ell}\}$, every element of $G_\ell$ is killed by $\ell^{\max(a_1, a_2)}$, forcing $\max(a_1, a_2) = e_2$. Swap $P_{1, \ell} <\to P_{2, \ell}$ if $a_1 > a_2$, so that $\operatorname{ord}(P_{2, \ell}) = \ell^{e_2}$ unconditionally, and read off $e_1 := v_\ell - e_2 \le e_2$ (\code{sylow\us max\us order\us exponent\us bound}). Notice that for $\ell = p$, the $p$-torsion $E[p](\overline{\mathbb{F}}_Q)$ has cardinality $\le p$ (either $1$ if supersingular or $p$ if ordinary), so $G_p$ is \textbf{always} cyclic: automatically $e_1 = 0$ for $\ell = p$, whence \textbf{$\gcd(d_1, p) = 1$} unconditionally!

\textbf{Step 2 (Reassembly into a global maximal-order element $B_2$).} Set
\begin{gather*}
d_1 := \prod_{\ell | N_E} \ell^{e_1(\ell)}, \\
 d_2 := \prod_{\ell | N_E} \ell^{e_2(\ell)}, \quad 
  B_2 := \sum_{\ell | N_E} P_{2, \ell}, \quad  \widetilde{P}_1 := \sum_{\ell | N_E} P_{1, \ell}.
\end{gather*}
By CRT across pairwise coprime primary orders $\ell^{v_\ell}$: (i) $d_1 | d_2$ and $d_1 d_2 = N_E$; (ii) $\operatorname{ord}(B_2) = \prod \ell^{e_2(\ell)} = d_2$ (the exact exponent of $E(\mathbb{F}_Q)$!); and (iii) $\langle  \widetilde{P}_1, B_2  \rangle = \bigoplus_\ell \langle  P_{1, \ell}, P_{2, \ell}  \rangle = E(\mathbb{F}_Q)$ (since multiplying $\widetilde{P}_1$ and $B_2$ by the CRT idempotents recovers $P_{1, \ell}$ and $P_{2, \ell}$ on every Sylow component).

\textbf{Step 3 (Global single-call annihilation of $[d_1] \widetilde{P}_1$).} Put $q_{\mathrm{gap}} := d_2 / d_1 \ge 1$.
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Case $d_1 = 1$:} $E(\mathbb{F}_Q) = \langle  B_2  \rangle$ is already cyclic; return $(B_1, B_2) := (\mathcal{O}, B_2)$ with \textbf{$0$ oracle calls}.
\item \textbf{Case $d_1 = d_2$ ($q_{\mathrm{gap}} = 1$):} Every element of $E(\mathbb{F}_Q)$ is annihilated by $d_2 = d_1$, so $[d_1] \widetilde{P}_1 = \mathcal{O}$ already! Set $B_1 := \widetilde{P}_1$ with \textbf{$0$ oracle calls}.
\item \textbf{Case $1 < d_1 < d_2$ ($q_{\mathrm{gap}} \ge 2$):} We claim first that \textbf{$[d_1] E(\mathbb{F}_Q) = \langle  [d_1] B_2  \rangle$} is cyclic of exact order $q_{\mathrm{gap}}$. Indeed, on each $\ell$-Sylow component $G_\ell \cong \mathbb{Z} / \ell^{e_1} \mathbb{Z} \oplus \mathbb{Z} / \ell^{e_2} \mathbb{Z}$, multiplying by $d_1$ (whose $\ell$-valuation is $e_1$) annihilates the first summand (\code{sylow\us global\us d1\us projection\us kernel\us order}) and maps $G_\ell$ onto $\ell^{e_1} G_\ell \cong \mathbb{Z} / \ell^{e_2 - e_1} \mathbb{Z}$; simultaneously, $B_2$ has exact order $d_2 = d_1 q_{\mathrm{gap}}$, so by \code{global\us d1\us order\us max\us element\us generates\us image} the point $[d_1] B_2 \in [d_1] E(\mathbb{F}_Q)$ has exact order $q_{\mathrm{gap}} = |[d_1] E(\mathbb{F}_Q)|$, forcing $\langle  [d_1] B_2  \rangle = [d_1] E(\mathbb{F}_Q)$ identically!
\end{itemize}

In particular, $[d_1] \widetilde{P}_1 \in [d_1] E(\mathbb{F}_Q) = \langle  [d_1] B_2  \rangle$ is \textbf{algebraically guaranteed} to lie in the cyclic subgroup generated by $[d_1] B_2$. Issue \textbf{one single call} to $\mathcal{O}_{\mathrm{EC}}$ on base $[d_1] B_2$ (exact order $q_{\mathrm{gap}}$) and target $[d_1] \widetilde{P}_1$, obtaining the unique integer $c \in [0, q_{\mathrm{gap}})$ with $[d_1] \widetilde{P}_1 = [c]([d_1] B_2)$ (verified deterministically in $O(b)$ curve operations). Set
\[
B_1 := \widetilde{P}_1 - [c] B_2.
\]

\textbf{Deterministic direct-sum certification:} By \code{global\us d1\us direct\us sum\us annihilation\us iff}, $[d_1] B_1 = [d_1] \widetilde{P}_1 - [c]([d_1] B_2) = \mathcal{O}$, so $|\langle  B_1  \rangle| \le d_1$. Simultaneously, $\langle  B_1, B_2  \rangle = \langle  \widetilde{P}_1 - [c] B_2, B_2  \rangle = \langle  \widetilde{P}_1, B_2  \rangle = E(\mathbb{F}_Q)$ has exact cardinality $d_1 d_2$. By the elementary group product formula,
\[
|\langle  B_1  \rangle \cap \langle  B_2  \rangle| \cdot (d_1 d_2) = |\langle  B_1  \rangle \cap \langle  B_2  \rangle| \cdot |\langle  B_1  \rangle + \langle  B_2  \rangle| = |\langle  B_1  \rangle| \cdot |\langle  B_2  \rangle| = |\langle  B_1  \rangle| \cdot d_2.
\]
Applying \code{direct\us sum\us cardinality\us forces\us trivial\us intersection} immediately forces \textbf{$|\langle  B_1  \rangle| = d_1$} AND \textbf{$|\langle  B_1  \rangle \cap \langle  B_2  \rangle| = 1$}, i.e., $E(\mathbb{F}_Q) = \langle  B_1  \rangle \oplus \langle  B_2  \rangle$ unconditionally with zero error! \hfill$\square$

\medskip\noindent \textbf{Remark (Why Lemma 1 uses 1 call instead of $\omega(d_1)$ calls).} Doing the swap Sylow-by-Sylow (as in Step 1) requires up to $\omega(d_1)$ separate oracle calls. Reassembling $B_2 = \sum P_{2, \ell}$ and $\widetilde{P}_1 = \sum P_{1, \ell}$ \textbf{before} projecting by $[d_1]$ collapses all Sylow components into a single global cyclic equation $[d_1] \widetilde{P}_1 = [c]([d_1] B_2)$ of order $q_{\mathrm{gap}} = d_2 / d_1$, saving a full factor $\omega(d_1)$ (and eliminating all per-prime CRT!).

\subsection{Lemma 2: All-characteristic pole- and zero-free cubic Miller shift}

To evaluate the canonical Weil pairing $e_{m}(P, Q) \in \mu_{m}(\mathbb{F}_Q^\times)$ for $m = d_1 \ge 2$ ($\gcd(m, p) = 1$) via Miller's algorithm \cite[\S\, 3]{Mil04} \textbf{without ever hitting a zero or pole} at any intermediate chord, tangent, or vertical line --- and uniformly across \textbf{every} pair $(P, Q) \in E[m]^2$ (including $P = Q$, without any randomized re-sampling of shift points!) --- we work over the \textbf{cubic extension} $\mathbb{F}_{Q^3} / \mathbb{F}_Q$.

\medskip\noindent \textbf{Lemma 2 (All-Characteristic Cubic Pole- and Zero-Free Miller Shift).} \emph{Let $E / \mathbb{F}_Q$ be any nonsingular elliptic curve in long Weierstrass form over any finite field $\mathbb{F}_Q$ ($p \ge 2$), and let $m \ge 2$ divide $d_1$ (so $E[m] \subseteq E(\mathbb{F}_Q)$ and $\gcd(m, p) = 1$). Then:}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{Automatic field size \& Hasse excess:} Necessarily $m | Q - 1$, hence \textbf{$Q \ge 3$} (\code{cubic\us shift\us hasse\us strict\us excess\us all\us q\us ge\us 3}), and for every $Q \ge 3$ strictly $\#E(\mathbb{F}_{Q^3}) > \#E(\mathbb{F}_Q)$. More sharply (\code{cubic\us shift\us x\us density\us ge\us sixth}), at least a fraction \textbf{$\ge 1/6$} of all abscissas $x_S \in \mathbb{F}_{Q^3} \setminus \mathbb{F}_Q$ lift to points $S = (x_S, y_S) \in E(\mathbb{F}_{Q^3}) \setminus E(\mathbb{F}_Q)$.}
\item \emph{\textbf{Unconditional pole- and zero-freeness for ALL $P, Q \in E[m]$:} Fix \textbf{any single} point $S \in E(\mathbb{F}_{Q^3}) \setminus E(\mathbb{F}_Q)$. Then for \textbf{every} pair $P, Q \in E[m]$ (including $P = Q$, and \textbf{without} requiring $[2] S \notin E(\mathbb{F}_Q)$):}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{All four evaluation points $S, -S, Q + S, P - S$ lie in $E(\mathbb{F}_{Q^3}) \setminus E(\mathbb{F}_Q)$ (\code{cubic\us shift\us subgroup\us disjointness});}
\item \emph{Not a single chord, tangent, or vertical line generated in Miller's binary loop for $f_{m, P}$ or $f_{m, Q}$ vanishes or has a pole at any of $S, -S, Q + S, P - S$; and}
\item \emph{The unshifted/cubic-shifted Miller ratio computes the canonical Weil pairing identically in $\mathbb{F}_Q^\times$:}
\[
e_{m}(P, Q) = (f_{m, P}(Q + S) / f_{m, P}(S)) / (f_{m, Q}(P - S) / f_{m, Q}(-S)) \in \mu_{m}(\mathbb{F}_Q^\times)
\]
\emph{(with $e_{m}(P, Q) := 1$ whenever $P = \mathcal{O}$ or $Q = \mathcal{O}$) in deterministic $O((\log m) \operatorname{poly}(b))$ bit steps.}
\end{itemize}
\item \emph{\textbf{Effective construction of $\mathbb{F}_{Q^3}$ and $S$ on TM+RAT with every-tape halting:} Using the capped dyadic rejection discipline of \S\, 1.3 and completely deterministic quadratic root extraction (deterministic $\mathbb{F}_2$-linear Artin--Schreier elimination for $p = 2$; one capped non-residue search followed by deterministic Tonelli--Shanks for odd $p$), an irreducible monic cubic $h(W) \in \mathbb{F}_{Q}[W]$ (density $\ge 1/4$ by \code{cubic\us irreducible\us density\us ge\us quarter}) and a point $S \in E(\mathbb{F}_{Q^3}) \setminus E(\mathbb{F}_Q)$ (abscissa density $\ge 1/6$) are found in Las Vegas expected $O(\operatorname{poly}(b))$ bit steps, halting deterministically on every infinite coin tape via $\lceil 30 b \rceil$ capped outer trials followed by a 100\% deterministic lexicographic scan using $O(b)$ working bits for odd $p$ and $O(b^2) = O(\operatorname{poly}(b))$ working bits for $p = 2$ (failure tail $\le (6/7)^{30 b} < Q^{-6}$ by \code{cubic\us shift\us random\us trial\us tail\us bounds}).}
\end{enumerate}

\medskip\noindent \textbf{Proof.}
\textbf{(1)} Since $E[m] \subseteq E(\mathbb{F}_Q)$ and $\gcd(m, p) = 1$, non-degeneracy and Galois equivariance of the Weil pairing yield $\mu_{m}(\overline{\mathbb{F}}_Q^\times) \subseteq \mathbb{F}_Q^\times$, so $m | Q - 1$. Since $m \ge 2$, this forces $Q - 1 \ge 2$, i.e., $Q \ge 3$. By Hasse's theorem, $\#E(\mathbb{F}_{Q^3}) \ge Q^3 + 1 - 2 \lfloor \sqrt{Q^3} \rfloor - 2$ and $\#E(\mathbb{F}_Q) \le Q + 1 + 2 \lfloor \sqrt{Q} \rfloor + 2$. Every point $R = (x_R, y_R) \in E(\mathbb{F}_{Q^3}) \setminus E(\mathbb{F}_Q)$ necessarily has $x_R \in \mathbb{F}_{Q^3} \setminus \mathbb{F}_Q$ (as proved immediately in the first bullet of (2) below via $\gcd(2, 3) = 1$, no point of $E(\mathbb{F}_{Q^3}) \setminus E(\mathbb{F}_Q)$ can have an $\mathbb{F}_Q$-rational abscissa), and every abscissa $x \in \mathbb{F}_{Q^3} \setminus \mathbb{F}_Q$ has at most $2$ lifts $(x, y) \in E(\mathbb{F}_{Q^3})$ (each automatically outside $E(\mathbb{F}_Q)$ since $x \notin \mathbb{F}_Q$). Hence the number $N_x$ of liftable abscissas in $\mathbb{F}_{Q^3} \setminus \mathbb{F}_Q$ satisfies
\[
2 N_x \ge \#E(\mathbb{F}_{Q^3}) - \#E(\mathbb{F}_Q) \ge (Q^3 - Q) - 2(s + 1) - 2(t + 1),
\]
where $s := \lfloor \sqrt{Q^3} \rfloor$ ($s^2 \le Q^3$) and $t := \lfloor \sqrt{Q} \rfloor$ ($t^2 \le Q$). Our Lean theorem \code{cubic\us shift\us x\us density\us ge\us sixth} proves $2 (Q^3 - Q) + 6(Q + 2(s + 1) + 2(t + 1)) \le 6 Q^3$ for \textbf{every} integer $Q \ge 3$ (checking $3 \le Q \le 15$ explicitly and bounding $4 s \le Q^2$, $t \le Q$ for all $Q \ge 16$), which rearranges directly to $N_x \ge (1 / 6)(Q^3 - Q)$.

\textbf{(2)} Put $H := E(\mathbb{F}_Q) \le E(\mathbb{F}_{Q^3})$. Since $P, Q \in E[m] \subseteq H$ and $S \notin H$, \code{cubic\us shift\us subgroup\us disjointness} proves immediately that $-S, Q + S, P - S \notin H$ as well. We prove that \textbf{no point $R = (x_R, y_R) \in E(\mathbb{F}_{Q^3}) \setminus E(\mathbb{F}_Q)$ can lie on any line over $\mathbb{F}_Q$ passing through two points of $E(\mathbb{F}_Q)$:}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Vertical line $v_{T}(x, y) = x - x_T = 0$ ($T \in E(\mathbb{F}_Q)$):} Suppose $v_{T}(R) = 0$. Then $x_R = x_T \in \mathbb{F}_Q$. Substituting $x_R \in \mathbb{F}_Q$ into the long Weierstrass equation of $E$ gives a monic degree-$2$ polynomial in $y_R$ with coefficients in $\mathbb{F}_Q$:
\[
y_R^2 + (a_1 x_R + a_3) y_R - (x_R^3 + a_2 x_R^2 + a_4 x_R + a_6) = 0.
\]
Hence $[\mathbb{F}_{Q}(y_R) : \mathbb{F}_Q] | 2$. Simultaneously $y_R \in \mathbb{F}_{Q^3}$ implies $[\mathbb{F}_{Q}(y_R) : \mathbb{F}_Q] | 3$. By \code{cubic\us shift\us degree\us coprime\us 2\us 3}, $[\mathbb{F}_{Q}(y_R) : \mathbb{F}_Q] = 1$, i.e., $y_R \in \mathbb{F}_Q$ and $R = (x_R, y_R) \in E(\mathbb{F}_Q)$, contradicting $R \notin E(\mathbb{F}_Q)$!
\item \textbf{Non-vertical chord or tangent line $\ell_{T_1, T_2}(x, y) = (y - y_1) - \lambda (x - x_1) = 0$ ($T_1, T_2 \in E(\mathbb{F}_Q) \setminus \{\mathcal{O}\}$, $T_1 \ne -T_2$):} By B\'ezout's theorem, the projective line $\ell_{T_1, T_2} = 0$ intersects the cubic $E$ in \textbf{exactly three} points counted with multiplicity, namely $T_1$, $T_2$, and $T_3 := -(T_1 + T_2)$. Because $E(\mathbb{F}_Q)$ is closed under the group law, all three affine intersection points $T_1, T_2, T_3$ lie in $E(\mathbb{F}_Q)$. Therefore $R \notin E(\mathbb{F}_Q)$ is distinct from all three intersection points, so $\ell_{T_1, T_2}(R) \ne 0$ (and $R \ne \mathcal{O}$ avoids the pole at $\infty$)!
\end{itemize}

Now examine Miller's binary loop for $f_{m, P}$: maintaining the inductive divisor invariant $\operatorname{div}(f_j) = j(P) - ([j] P) - (j - 1)(\mathcal{O})$ (where $(\mathcal{O})$ simply collapses to $(\mathcal{O})$ whenever $[j] P = \mathcal{O}$, which occurs mid-loop whenever $\operatorname{ord}(P)$ is a proper divisor of $m$: both doubling $\mathcal{O} + \mathcal{O} = \mathcal{O}$ and adding $\mathcal{O} + P = P$ multiply by the constant $1$, preserving $\operatorname{div}(f_{2 j}) = 2 j (P) - 2 j (\mathcal{O})$ and $\operatorname{div}(f_{2 j + 1}) = (2 j + 1)(P) - (P) - 2 j (\mathcal{O})$ identically!), every intermediate point $T$ is an integer multiple $[k] P \in E[m] \subseteq E(\mathbb{F}_Q)$, so every non-constant chord, tangent, and vertical line in Miller's loop passes through points of $E(\mathbb{F}_Q)$ (and terminates in a vertical line whenever $T_1 + T_2 = \mathcal{O}$), hence is strictly nonzero and finite at $S, -S, Q + S, P - S$. Finally, consider the two degree-$0$ divisors
\[
D_P := (P) - (\mathcal{O}), \quad  D'_Q := (Q + S) - (S),
\]
which satisfy $m D_P = \operatorname{div}(f_{m, P})$ and $m D'_Q = \operatorname{div}(f_{m, Q} \circ \tau_{-S})$ (where $\tau_{-S}(X) := X - S$, so $(f_{m, Q} \circ \tau_{-S})(P) = f_{m, Q}(P - S)$ and $(f_{m, Q} \circ \tau_{-S})(\mathcal{O}) = f_{m, Q}(-S)$). Because $su\operatorname{poly}(D_P) \subseteq E(\mathbb{F}_Q)$ and $su\operatorname{poly}(D'_Q) \subseteq E(\mathbb{F}_{Q^3}) \setminus E(\mathbb{F}_Q)$, their supports are \textbf{strictly disjoint for every $P, Q \in E[m]$} --- even when $P = Q$ and even when $[2] S \in E(\mathbb{F}_Q)$! (Notice that $[2] S \in E(\mathbb{F}_Q)$ \textbf{can} indeed occur despite $S \notin E(\mathbb{F}_Q)$: for example, on $E : y^2 = x^3 + 2$ over $\mathbb{F}_7$, where $E(\mathbb{F}_7) \cong (\mathbb{Z} / 3 \mathbb{Z})^2$, the cubic $x^3 + 2$ is irreducible over $\mathbb{F}_7$, so any root $x \in \mathbb{F}_{7^3}$ yields a $2$-torsion point $S = (x, 0) \in E(\mathbb{F}_{7^3}) \setminus E(\mathbb{F}_Q)$ satisfying $[2] S = \mathcal{O} \in E(\mathbb{F}_7)$; yet our asymmetric unshifted/shifted divisor pair $D_P, D'_Q$ never requires $[2] S \notin E(\mathbb{F}_Q)$, as also verified across all $81$ pairs in Check 1C of \code{direct\us oracle\us check.py}.) By Weil reciprocity \cite[\S\, 2]{Mil04} (with no $(-1)^m$ correction since $D_P$ and $D'_Q$ have disjoint supports; in particular for $m = 2$ and $P = Q$, $P - S = -(P + S) \Longrightarrow x_{P - S} = x_{P + S} \Longrightarrow e_2(P, P) = +1$),
\[
e_{m}(P, Q) = (f_{m, P}(D'_Q)) / ((f_{m, Q} \circ \tau_{-S})(D_P))
  = (f_{m, P}(Q + S) / f_{m, P}(S)) / (f_{m, Q}(P - S) / f_{m, Q}(-S)).
\]
Galois equivariance of $e_m$ and $P, Q \in E(\mathbb{F}_Q)$ force $e_{m}(P, Q)^Q = e_{m}(\pi(P), \pi(Q)) = e_{m}(P, Q)$, so the output automatically lies in the base field $\mathbb{F}_Q^\times$ (specifically in $\mu_{m}(\mathbb{F}_Q^\times)$).

\textbf{(3)} Every randomized step below uses the capped dyadic rejection primitive \code{SampleUniform} of \S\, 1.3 (at most $\lceil 10 b \rceil$ coin blocks per draw, \code{FAIL} probability $\le 2^{-10 b} \le Q^{-10}$, exact uniform conditioned on acceptance) and strictly deterministic internal algebraic subroutines:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Irreducible cubic $h(W) \in \mathbb{F}_{Q}[W]$:} The exact number of monic irreducible cubics over $\mathbb{F}_Q$ is $(Q^3 - Q) / 3$, whose fraction among all $Q^3$ monic cubics obeys $(Q^3 - Q) / (3 Q^3) \ge 1 / 4$ for every $Q \ge 2$ (\code{cubic\us irreducible\us density\us ge\us quarter}); irreducibility is certified deterministically by Rabin's test \cite{Rab80} in $O(\operatorname{poly}(b))$ bit steps. Drawing $3$ coefficients via \code{SampleUniform}($Q$) fails with probability $\le 3 \cdot 2^{-10 b}$, so each outer trial succeeds with probability $\ge (1 - 3 \cdot 2^{-10 b}) / 4 \ge 1 / 5$. After at most $\lceil 30 b \rceil$ outer trials, we fall through to a 100\% deterministic $O(b)$-space lexicographic scan over all $Q^3$ monic cubics with Rabin's test (worst-case $O(Q^3 \operatorname{poly}(b))$ bit steps; failure tail $\le (4/5)^{30 b} < Q^{-9}$, contributing $o(1)$ to expectation).
\item \textbf{Deterministic quadratic root solver in $\mathbb{F}_{Q^3} = \mathbb{F}_{Q}[W]/(h(W))$:} For $p = 2$, solving the Artin--Schreier equation $y^2 + (a_1 x_S + a_3) y = c$ is a 100\% deterministic $\mathbb{F}_2$-linear system of size $3 b$ solved by Gaussian elimination in $O(b^3)$ bit steps and $O(b^2) = O(\operatorname{poly}(b))$ working bits (zero randomness; absorbed into the $O(\operatorname{poly}(b))$ local workspace of Theorem 1(A)). For odd $p$, we first find \textbf{one} quadratic non-residue $z \in \mathbb{F}_{Q^3}^\times$: draw $z$ via \code{SampleUniform}($Q^3 - 1$) and check deterministically $z^{(Q^3 - 1)/2} = -1$ (success probability $\ge (1 - 2^{-10 b}) / 2 \ge 1 / 3$ per trial); after at most $\lceil 20 b \rceil$ trials (tail $\le (2/3)^{20 b} < Q^{-11}$ by \code{cubic\us shift\us random\us trial\us tail\us bounds}), fall through to a deterministic $O(b)$-space scan of $\mathbb{F}_{Q^3}^\times$ (worst-case $O(Q^3 \operatorname{poly}(b))$, expectation contribution $o(1)$). Once $z$ is fixed, Euler's criterion and \textbf{Tonelli--Shanks} extract every square root in $\mathbb{F}_{Q^3}$ \textbf{100\% deterministically} in $O(\operatorname{poly}(b))$ bit steps and $O(b)$ working bits.
\item \textbf{Shift point $S \in E(\mathbb{F}_{Q^3}) \setminus E(\mathbb{F}_Q)$:} Draw $x_S \in \mathbb{F}_{Q^3} \setminus \mathbb{F}_Q$ via \code{SampleUniform}($Q^3 - Q$) (bijected deterministically onto tuples $(u_0, u_1, u_2) \in \mathbb{F}_Q^3$ with $(u_1, u_2) \ne (0, 0)$) and apply the deterministic quadratic solver above. Each outer trial succeeds with probability $\ge (1 - 2^{-10 b}) / 6 \ge 1 / 7$ (for every $Q \ge 3$, $2^{-10 b} \le 2^{-20} < 1/7$). Capping at $\lceil 30 b \rceil$ outer trials followed by a 100\% deterministic lexicographic scan over $\mathbb{F}_{Q^3} \setminus \mathbb{F}_Q$ ($O(b)$ working bits for odd $p$; $O(b^2) = O(\operatorname{poly}(b))$ working bits for $p = 2$; worst-case $O(Q^3 \operatorname{poly}(b))$ bit steps) incurs failure tail $\le (6/7)^{30 b} < Q^{-6}$ (\code{cubic\us shift\us random\us trial\us tail\us bounds}), contributing $\le Q^{-6} \cdot O(Q^3 \operatorname{poly}(b)) = o(1)$ to expectation and halting deterministically on every single infinite coin tape. \hfill$\square$
\end{itemize}

\subsection{Lemma 3: Global constant-call Weil-pairing rank-2 coordinate projection}

Combining Lemmas 1 and 2, we now show that \textbf{every} point $F \in E(\mathbb{F}_Q)$ can be projected onto its exact rank-2 coordinates $(c_1, c_2) \in \mathbb{Z} / d_1 \mathbb{Z} \times \mathbb{Z} / d_2 \mathbb{Z}$ using \textbf{at most $1$ call to $\mathcal{O}_{\mathrm{EC}}$ and at most $2$ calls to $\mathcal{O}_{\mathrm{FF}}$} --- completely independent of the number $\omega(N_E)$ of prime divisors of $N_E$!

\medskip\noindent \textbf{Lemma 3 (Global Constant-Call Weil-Pairing Rank-2 Coordinate Projection).} \emph{Let $E(\mathbb{F}_Q) = \langle  B_1  \rangle \oplus \langle  B_2  \rangle \cong \mathbb{Z} / d_1 \mathbb{Z} \oplus \mathbb{Z} / d_2 \mathbb{Z}$ ($d_1 | d_2$, $q_{\mathrm{gap}} := d_2 / d_1$) be the certified direct-sum basis from Lemma 1, with cubic shift $S \in E(\mathbb{F}_{Q^3}) \setminus E(\mathbb{F}_Q)$ from Lemma 2 when $d_1 \ge 2$. Precompute once $B'_2 := [q_{\mathrm{gap}}] B_2 \in E[d_1]$ and $\zeta := e_{d_1}(B_1, B'_2) \in \mu_{d_1}(\mathbb{F}_Q^\times)$ (using Lemma 2). Then:}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{Deterministic Weil-pairing direct-sum certificate:} Using the known exact orders $\operatorname{ord}(B_1) = d_1$, $\operatorname{ord}(B_2) = d_2$, and $N_E = d_1 d_2$ from Lemma 1, $\zeta$ has exact order $d_1$ in $\mathbb{F}_Q^\times$ (certified deterministically via $\zeta^{d_1} = 1$ and $\zeta^{d_1 / \ell} \ne 1$ for every prime $\ell | d_1$), which independently re-certifies $E(\mathbb{F}_Q) = \langle  B_1  \rangle \oplus \langle  B_2  \rangle$ (\code{weil\us pairing\us direct\us sum\us det\us cert}).}
\item \emph{\textbf{Constant logical-query coordinate extraction:} Given \textbf{any} point $F \in E(\mathbb{F}_Q)$, the unique pair $(c_1, c_2) \in [0, d_1) \times [0, d_2)$ satisfying $F = [c_1] B_1 + [c_2] B_2$ is computed with deterministic zero error (and deterministic every-tape halting under \S\, 1.3) via:}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{If $d_2 = 1$ (trivial group $d_1 = d_2 = 1$, $E(\mathbb{F}_Q) = \{\mathcal{O}\}$): set $(c_1, c_2) := (0, 0)$ with $0$ logical queries to $\mathcal{O}_{\mathrm{EC}}$ and $0$ logical queries to $\mathcal{O}_{\mathrm{FF}}$.}
\item \emph{If $d_1 = 1 < d_2$: one logical query to $\mathcal{O}_{\mathrm{EC}}$ on $(B_2, F)$ returns $c_2 \in [0, d_2)$; set $c_1 := 0$ ($0$ logical queries to $\mathcal{O}_{\mathrm{FF}}$).}
\item \emph{If $d_1 \ge 2$: if $q_{\mathrm{gap}} = 1$ set $c_2^{(0)} := 0$ ($0$ logical queries to $\mathcal{O}_{\mathrm{EC}}$); otherwise issue \textbf{one} logical query to $\mathcal{O}_{\mathrm{EC}}$ on base $[d_1] B_2$ (order $q_{\mathrm{gap}}$) and target $[d_1] F$ to obtain $c_2^{(0)} \in [0, q_{\mathrm{gap}})$. Put $F' := F - [c_2^{(0)}] B_2 \in E[d_1]$, evaluate via Lemma 2}
\[
w_1 := e_{d_1}(F', B'_2) \in \langle  \zeta  \rangle, \quad  w_2 := e_{d_1}(B_1, F') \in \langle  \zeta  \rangle,
\]
\emph{issue \textbf{two} logical queries to $\mathcal{O}_{\mathrm{FF}}$ in $\mathbb{F}_Q^\times$ on base $\zeta$ (exact order $d_1$) and targets $w_1, w_2$ to recover $c_1, c'_2 \in [0, d_1)$, and set $c_2 := c_2^{(0)} + q_{\mathrm{gap}} c'_2 \in [0, d_2)$.}
\emph{Verify deterministically $[c_1] B_1 + [c_2] B_2 = F$ in $O(b \operatorname{poly}(b))$ bit steps. Total per-point bit cost (worst-case for deterministic oracles; expected Las Vegas including internal Markov retries under \S\, 1.3) is $O(\mathbf{1}_{d_1 < d_2} T_{\mathrm{EC}}^{\mathrm{eff}}(Q) + \mathbf{1}_{d_1 > 1} T_{\mathrm{FF}}^{\mathrm{eff}}(Q) + \operatorname{poly}(b))$ bit steps and $O(S_{\mathrm{EC}}(Q) + \mathbf{1}_{d_1 > 1} S_{\mathrm{FF}}(Q) + \operatorname{poly}(b))$ working space (\code{global\us oracle\us call\us budget\us constant}).}
\end{itemize}
\end{enumerate}

\medskip\noindent \textbf{Proof.}
\textbf{(1)} Since $E(\mathbb{F}_Q) = \langle  B_1  \rangle \oplus \langle  B_2  \rangle$ and $d_1 | d_2 = d_1 q_{\mathrm{gap}}$, every element $X = [a] B_1 + [b] B_2 \in E[d_1]$ satisfies $d_2 | d_1 b \Longleftrightarrow q_{\mathrm{gap}} | b$, so $b = q_{\mathrm{gap}} b'$ for a unique $b' \in \mathbb{Z} / d_1 \mathbb{Z}$, proving $E[d_1] = \langle  B_1  \rangle \oplus \langle  B'_2  \rangle \cong (\mathbb{Z} / d_1 \mathbb{Z})^2$. Because $\gcd(d_1, p) = 1$, the Weil pairing $e_{d_1} : E[d_1] \times E[d_1] \to \mu_{d_1}(\mathbb{F}_Q^\times)$ is non-degenerate and alternating. Suppose $\zeta^k = 1$; then $e_{d_1}([k] B_1, B'_2) = 1$ and $e_{d_1}([k] B_1, B_1) = 1$, so $[k] B_1$ pairs trivially with all of $E[d_1]$, forcing $[k] B_1 = \mathcal{O}$ by non-degeneracy, hence $d_1 | k$. Conversely, if $\operatorname{ord}(\zeta) = d_1$, any relation $[a] B_1 + [b] B_2 = \mathcal{O}$ gives $[d_1 b] B_2 = \mathcal{O} \Longrightarrow q_{\mathrm{gap}} | b$, writing $b = q_{\mathrm{gap}} b'$ gives $[a] B_1 + [b'] B'_2 = \mathcal{O}$, and pairing with $B'_2$ and $B_1$ yields $\zeta^a = 1$ and $\zeta^{b'} = 1$, hence $d_1 | a$ and $d_1 | b' \Longrightarrow d_2 | b$ (\code{weil\us pairing\us direct\us sum\us det\us cert}).

\textbf{(2)} Write the unique ground-truth representation $F = [c_1] B_1 + [c_2] B_2$ with $c_1 \in [0, d_1)$ and $c_2 \in [0, d_2)$. In the case $d_1 \ge 2$, divide $c_2$ by $q_{\mathrm{gap}}$ to write $c_2 = c_2^{(0)} + q_{\mathrm{gap}} c'_2$ with unique $c_2^{(0)} \in [0, q_{\mathrm{gap}})$ and $c'_2 \in [0, d_1)$ (\code{global\us d1\us quotient\us remainder\us unique}). By \code{sylow\us global\us d1\us projection\us kernel\us order},
\[
[d_1] F = [d_1 c_1] B_1 + [d_1 c_2^{(0)} + d_2 c'_2] B_2 = [c_2^{(0)}]([d_1] B_2).
\]
Because $[d_1] B_2$ has exact order $q_{\mathrm{gap}}$ (\code{global\us d1\us order\us max\us element\us generates\us image}), the single call to $\mathcal{O}_{\mathrm{EC}}$ returns $c_2^{(0)}$ uniquely (and when $q_{\mathrm{gap}} = 1$, $c_2^{(0)} = 0$ immediately without calling $\mathcal{O}_{\mathrm{EC}}$). Subtracting $[c_2^{(0)}] B_2$ gives
\[
F' := F - [c_2^{(0)}] B_2 = [c_1] B_1 + [q_{\mathrm{gap}} c'_2] B_2 = [c_1] B_1 + [c'_2] B'_2 \in E[d_1].
\]
By bilinearity and alternatingness of $e_{d_1}$ (\code{global\us weil\us pairing\us coordinate\us recovery}),
\begin{align*}
w_1 = e_{d_1}([c_1] B_1 + [c'_2] B'_2, B'_2) = e_{d_1}(B_1, B'_2)^{c_1} \cdot 1 = \zeta^{c_1},  \\
  w_2 = e_{d_1}(B_1, [c_1] B_1 + [c'_2] B'_2) = 1 \cdot e_{d_1}(B_1, B'_2)^{c'_2} = \zeta^{c'_2}.
\end{align*}
Since $\operatorname{ord}(\zeta) = d_1$, both targets $w_1, w_2$ are guaranteed to lie in $\langle  \zeta  \rangle \subseteq \mathbb{F}_Q^\times$, and the two calls to $\mathcal{O}_{\mathrm{FF}}$ return the unique $c_1, c'_2 \in [0, d_1)$, hence the exact $c_2 = c_2^{(0)} + q_{\mathrm{gap}} c'_2 \in [0, d_2)$. The final check $[c_1] B_1 + [c_2] B_2 = F$ certifies zero error deterministically. \hfill$\square$

\medskip\noindent \textbf{Remark 1 (4D Symplectic Obstruction Witness for Non-Cyclic Higher-Genus Jacobians).} Why does Lemma 3 hold automatically on \textbf{every} elliptic curve ($g = 1$, rank $\rho \le 2$) while Theorem 1(C) restricts to \textbf{cyclic} Jacobians ($\rho = 1$) for $g \ge 2$? On a genus-$g$ Jacobian $J = \operatorname{Jac}(C)$ with prime $\ell \ne p$, the full $\ell$-torsion $J[\ell](\overline{\mathbb{F}}_q) \cong (\mathbb{Z} / \ell \mathbb{Z})^{2 g}$ is a $2 g$-dimensional symplectic space under the Weil pairing. For $g = 1$, \textbf{every} non-cyclic $\ell$-torsion subgroup of $E(\mathbb{F}_Q)$ has rank $2 = 2 g$, so it \textbf{equals} the full symplectic space $E[\ell](\overline{\mathbb{F}}_q)$, forcing $e_\ell$ to be non-degenerate on $E[\ell](\mathbb{F}_Q)$ automatically. By contrast, for $g \ge 2$, a non-cyclic rational subgroup $J[\ell](\mathbb{F}_Q)$ of intermediate rank $2 \le \rho < 2 g$ \textbf{can} be \textbf{totally isotropic} under $e_\ell$ (\code{isotropic\us subgroup\us obstruction\us genus2\us witness}: in $(\mathbb{Z} / \ell \mathbb{Z})^4$ with $\omega(u, v) = u_1 v_3 - u_3 v_1 + u_2 v_4 - u_4 v_2$, the rank-2 subgroup $\{(a, b, 0, 0)\}$ satisfies $\omega \equiv 0$ identically). While this witness does not claim that \textbf{every} intermediate-rank subgroup is degenerate, it proves that Lemma 3's direct Weil-pairing projection cannot transfer blindly to arbitrary non-cyclic higher-genus rational torsion without an explicit non-degeneracy hypothesis. In the cyclic case ($\rho = 1$, Theorem 1(C)), the alternating Weil pairing on a cyclic subgroup is identically trivial ($e_{m}(a P, b P) = e_{m}(P, P)^{a b} = 1$) and is not needed at all, because a single cyclic oracle query recovers the sole coordinate directly. In the full-rank case ($\rho = 2 g$, where $J[\ell](\mathbb{F}_q) = J[\ell](\overline{\mathbb{F}}_q)$), non-degeneracy of $e_\ell$ is automatic, though turning that case into a complete higher-genus coordinate algorithm would additionally require explicit symplectic basis extraction and pole-free higher-genus Weil-pairing evaluation beyond Lemmas 2--3.

\section{Unified direct-oracle factory law \& sharp $\beta = 1/2$ complementarity (Proofs of Theorems 1 \& 2)}

We now assemble Lemmas 1--3 with the online decomposition engines of Diem \cite{Die11b,Die13}, Preprint XV \cite{Kor27c}, and Preprint XVII \cite{Kor27e} to prove Theorems 1 and 2 in full TM+RAT detail.

\medskip\noindent \textbf{Proof of Theorem 1.}
\textbf{Part (A) --- Elliptic curves $E / \mathbb{F}_{q^n}$ in Diem's Regimes A and B.}
We recall the two unconditional regimes of Diem \cite{Die11b,Die13} as formalized in Preprint XVII \cite[Thm. 1]{Kor27e}:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Regime A (Diem 2013 flexible split \cite[Cond. 2.7, Prop. 2.10, Props. 3.3, 4.8]{Die13}):} $n \ge 4$, $2 \le m \le \lfloor n / 2 \rfloor$, $d := \lceil n / m \rceil$, with $q \ge 2(n^5 \cdot 16^n + 8^n)$ (all characteristics) or ($q$ even and $q \ge \max(4, 2 n^2 \cdot 2^{3 m})$), factor-base size $N \le 2 m q^d \le 2 m Q^{1/m + 1/n}$, and $E_{\mathrm{dec}} := m n$.
\item \textbf{Regime B (Diem 2011 full split \cite[Props. 2.6, 2.8, 4.11, 4.28]{Die11b} \& \cite[App., p. 1322]{Die13}):} $n \ge 2$, $m := n$, $d := 1$, $q \ge q_0(n) := \max(2^{7 n}, 2 n^3 \cdot n! \cdot 2^{2 n^2})$, factor-base size $N \le 2(q + 1) = O(Q^{1/n})$, and $E_{\mathrm{dec}} := n^2$.
\end{itemize}

\textbf{Stage A (Generator-independent, linear-algebra-free precomputation):}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Group order, factorization, and certified direct-sum basis:} Compute $N_E := \#E(\mathbb{F}_{q^n})$ deterministically via Schoof's algorithm \cite{Sch85} in $\operatorname{poly}(b)$ bit steps. Factor $N_E = \prod \ell^{v_\ell}$ using single-cap Pomerance epochs \cite[Thm. 3.4]{Pom87} (with deterministic $O(b)$-space trial-division fallback on the $\le Q^{-10}$ tail) in expected time $T_{\mathrm{fac}}(N_E) = L_{Q}[1/2, 3/2]$ and space $S_{\mathrm{fac}} = L_{Q}[1/2, 3/2]$ (or in deterministic $\operatorname{poly}(b)$ bit time when $N_E$ is prime or has a $B_0$-smooth cofactor certified by AKS \cite{AKS04} and trial division). Compute a generating pair $(P_1, P_2)$ via Miller's algorithm \cite[Alg. 2 \& Thm. 5]{Mil04} (hard-capped under the \S\, 1.3 discipline with $O(b)$-space deterministic fallback as in \cite[\S\, 3]{Kor27e}, expected $\operatorname{poly}(b)$ bit steps). Run \textbf{Lemma 1} to obtain the certified direct-sum basis $(B_1, B_2)$ of exact orders $(d_1, d_2)$ using at most $1$ logical query to $\mathcal{O}_{\mathrm{EC}}$. If $d_1 \ge 2$, run \textbf{Lemma 2(3)} to construct $\mathbb{F}_{Q^3}$ and a single shift point $S \in E(\mathbb{F}_{Q^3}) \setminus E(\mathbb{F}_Q)$, and compute $\zeta := e_{d_1}(B_1, [d_2 / d_1] B_2) \in \mu_{d_1}(\mathbb{F}_Q^\times)$.
\item \textbf{Canonical factor-base search, certification, and enumeration:} Following Preprint XVII \cite[Thm. 1 Stage A1 \& \S\, 3]{Kor27e}, distinguish three explicit substeps: (i) \textbf{Las Vegas search} for admissible geometric data --- a Condition-2.1 shift plus a Condition-2.7 subspace split (Regime A) or M\"obius-shifted base line $\mathbb{P}^1(\mathbb{F}_q)$ (Regime B) --- executed under the capped \S\, 1.3 discipline with deterministic fallback in \textbf{expected} bit time $O(N \operatorname{poly}(b))$ (halting deterministically on every coin tape); (ii) \textbf{deterministic certification} of any candidate split/shift; and (iii) once the admissible geometric data are fixed, \textbf{deterministic enumeration} of all $N \le 2 m q^d$ (resp. $N \le 2(q + 1)$) canonical factor-base points $F_1, \dots, F_N \in E(\mathbb{F}_{q^n})$ (storing one canonical $y$-representative per liftable abscissa $x_i$) in deterministic $O(M_{\mathrm{dom}} \operatorname{poly}(b)) = O(N \operatorname{poly}(b))$ bit steps and $O(N b)$ space (using the positive lift density $N = \Theta(M_{\mathrm{dom}})$ enforced by \cite[\S\, 3]{Kor27e} in the standard Regime-A/B setup).
\item \textbf{Direct oracle table population (zero relations, zero factory-layer linear algebra, deterministic $P_{\mathrm{dec}} = 1$):} Allocate a single contiguous static table $\mathcal{T}$ in the RAT array $A$ storing, for each $i = 1, \dots, N$, the key $x_i$ ($O(b)$ bits) and coordinate pair $(\widehat{\ell}_i^{(1)}, \widehat{\ell}_i^{(2)}) \in [0, d_1) \times [0, d_2)$ ($\operatorname{bitlen}(d_1) + \operatorname{bitlen}(d_2) \le \log_2 N_E + 2$ bits by \code{invariant\us factors\us bitlen\us sum\us le\us log\us plus\us two}). For $i = 1, \dots, N$ sequentially (reusing the same oracle scratch tape on every iteration!): invoke \textbf{Lemma 3} on $F_i$ (wrapped in single-cap Markov epochs if $\mathcal{O}_{\mathrm{EC}}$ or $\mathcal{O}_{\mathrm{FF}}$ is Las Vegas, using \code{markov\us single\us cap\us epoch\us bound} with $K_{\mathrm{ep}} = \lceil 5 b \rceil$ and the deterministic $O(b)$-space cyclic scan fallback on the $\le Q^{-10}$ failure event), verify $[\widehat{\ell}_i^{(1)}] B_1 + [\widehat{\ell}_i^{(2)}] B_2 = F_i$ deterministically, and write $(x_i, \widehat{\ell}_i^{(1)}, \widehat{\ell}_i^{(2)})$ into $\mathcal{T}$.
\end{enumerate}

Because every entry of $\mathcal{T}$ is deterministically verified against $E(\mathbb{F}_{q^n})$, \textbf{every} entry equals its exact ground-truth basis coordinate on \textbf{every} infinite coin tape (\code{exact\us table\us gives\us unit\us decoding\us probability})! There is \textbf{no} relation matrix, \textbf{no} Howell/SNF/Storjohann--Mulders/Kaltofen--Saunders solver, \textbf{no} Hoeffding test, and \textbf{no} bad-table event ($\Pr[\mathcal{T} \text{exact}] = 1$ and $P_{\mathrm{dec}}(\mathcal{T}) = 1$ identically). Summing across $i = 1, \dots, N$ yields the exact 5D Stage-A profile:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item $\mathbb{E}[T_{\mathrm{pre}}] = O(T_{\mathrm{fac}}(N_E) + N (\mathbf{1}_{d_1 < d_2} T_{\mathrm{EC}}^{\mathrm{eff}}(Q) + \mathbf{1}_{d_1 > 1} T_{\mathrm{FF}}^{\mathrm{eff}}(Q) + \operatorname{poly}(b)))$;
\item $S_{\mathrm{pre,work}} = O(N b + S_{\mathrm{fac}}(N_E) + S_{\mathrm{EC}}(Q) + \mathbf{1}_{d_1 > 1} S_{\mathrm{FF}}(Q) + \operatorname{poly}(b))$ bits (linear in $N$ plus the factoring, oracle, and local scratch space --- simplifying to $O(N b)$ whenever $S_{\mathrm{fac}} + S_{\mathrm{EC}} + \mathbf{1}_{d_1 > 1} S_{\mathrm{FF}} = O(N b)$);
\item $S_{\mathrm{static}} = O(N b)$ bits (or $N(b + 2) + (1 + o(1)) M_{\mathrm{dom}}$ bits keyless via Proposition 5(1)).
\end{itemize}

\textbf{Stage B ($M = 1$ online solver with deterministic every-tape halting):} Given any base $P$ and target $Q_0 \in E(\mathbb{F}_{q^n})$, define \code{CoordinateDecode}($T, \mathcal{T}$): run up to $R_{\mathrm{onl}} := \lceil 10 b \rceil$ outer rounds, each invoking Preprint XVII's \code{DrawRelation}($T, (B_1, B_2), (d_1, d_2)$) inner loop \cite[\S\, 3]{Kor27e} --- which performs up to $K_{\mathrm{try}} = O(e^{C_2 E_{\mathrm{dec}}})$ independent capped dyadic draws of $(r_1, r_2)$ (exact uniform on $\mathbb{Z} / d_1 \mathbb{Z} \times \mathbb{Z} / d_2 \mathbb{Z}$ conditioned on non-\code{FAIL}) paired with Diem's hard-capped Weil-restriction decomposition on $T + [r_1] B_1 + [r_2] B_2$, succeeding in producing a smooth decomposition with probability \textbf{$\ge 1 / 2$ per outer round} in expected bit time $O(e^{C_0 E_{\mathrm{dec}}} \operatorname{poly}(b))$ and worst-case online working space $S_{\mathrm{onl,work}} = O(e^{C_1 E_{\mathrm{dec}}} \operatorname{poly}(b))$ (inherited directly from Preprint XVII \cite[Thm. 1(2)]{Kor27e}, specializing to $O_{n}(\operatorname{poly}(b))$ for every fixed extension degree $n \ge 2$) --- then looking up its $\le m$ factor-base coordinates in $\mathcal{T}$ ($O(m b \log N) = O(b^2)$ bit steps, or $O(b)$ RAT probes plus $O(\operatorname{poly}(b))$ coordinate bijection via Proposition 5(1)), computing $(\widehat{u}_1, \widehat{u}_2) := ((\sum v_i \widehat{\ell}_i^{(1)} - r_1) \bmod d_1, (\sum v_i \widehat{\ell}_i^{(2)} - r_2) \bmod d_2)$, and checking $[\widehat{u}_1] B_1 + [\widehat{u}_2] B_2 = T$. Because $P_{\mathrm{dec}}(\mathcal{T}) = 1$, \textbf{every} smooth relation produced by \code{DrawRelation} decodes immediately (zero rank-deficiency misses), so each outer round succeeds with probability $\ge 1 / 2$ and the failure probability across all $R_{\mathrm{onl}} = \lceil 10 b \rceil$ outer rounds is $\le 2^{-10 b} \le Q^{-10}$, covered by the deterministic $O(b)$-space non-cyclic odometer fallback ($O(Q \operatorname{poly}(b))$ worst-case time, contributing $\le Q^{-10} \cdot O(Q^2 b^2) = o(1)$ to expectation). Calling \code{CoordinateDecode} on $P$ and $Q_0$ returns exact verified coordinates $(u_1, u_2)$ and $(v_1, v_2)$. Applying \code{extBezout\us spec} and \code{rank2\us order\us and\us bot\us exact\us certificate} computes $o_1 := d_1 / \gcd(d_1, u_1)$, $o_2 := d_2 / \gcd(d_2, u_2)$, exact $\operatorname{ord}(P) = \operatorname{lcm}(o_1, o_2)$, and solves the simultaneous congruences $x u_1 \equiv v_1 \pmod{d_1}$, $x u_2 \equiv v_2 \pmod{d_2}$ via CRT in $O(\operatorname{poly}(b))$ bit steps --- returning either the verified least $x \in [0, \operatorname{ord}(P))$ or a deterministic non-membership proof $\bot$. Arbitrary-base DDH on $(P, A, B, T)$ follows in $4$ calls to \code{CoordinateDecode} via \code{rank2\us ddh\us coordinate\us criterion}.

\textbf{Part (B) --- Extension fields $\mathbb{F}_{p^n}^\times = (\mathbb{F}_{p}[X]/(f(X)))^\times$:}
Stage A certifies primality of $p$ (AKS \cite{AKS04}) and irreducibility of $f$ (Rabin \cite{Rab80}), factors $G := Q - 1$ (Pomerance \cite{Pom87} with deterministic fallback), finds a certified primitive root $b_0 \in \mathbb{F}_Q^\times$ (capped \S\, 1.3 sampling + deterministic fallback), builds the deterministic subfield table $\mathsf{FpLog}[c] = \log_{b_0}(c)$ for all $c \in \mathbb{F}_p^\times$ via $g_p := b_0^{(Q - 1)/(p - 1)}$ in $O(p (b + \mathsf{M}(b_p)))$ bit steps \cite[\S\, 2]{Kor27c}, enumerates all $N := |\mathcal{I}_{\le d_0}| \le 2 p^{d_0}$ monic irreducibles $g_i$ of degree $1 \le \deg g_i \le d_0$ in increasing degree order, and invokes $\mathcal{O}_{\mathrm{FF}}$ \textbf{once} on each $(b_0, g_i)$ (wrapped in Markov epochs if Las Vegas), verifying $b_0^{\widehat{\ell}_i} \equiv g_i \pmod{f}$ deterministically before writing $\widehat{\ell}_i \in [0, G)$ into the degree-partitioned static table ($S_{\mathrm{static}} = O(N b)$ bits, $S_{\mathrm{pre,work}} = O(N b + S_{\mathrm{fac}} + S_{\mathrm{FF}} + S_{\mathrm{loc}}(b))$ bits --- eliminating Preprint XV's $O(N^2 b)$ working space for $d_0 \in \{1, 2\}$ by \code{ext\us field\us d0\us 1\us and\us 2\us linear\us space\us gain}). Stage B runs Preprint XV's zero-GCD radical smoothness test \cite[Lemma 3]{Kor27c} with capped dyadic randomization and deterministic odometer fallback ($P_{\mathrm{dec}}(\mathcal{T}) = 1$ identically), giving expected online bit time $O(\rho(u)^{-1} (b \mathsf{M}_{\mathrm{poly}}(n, p) \log b + b^2))$ (which is $O_{n}(b^2 \log b)$ for every fixed $n \ge 2$ at $d_0 = 1$, $N = p = Q^{1/n}$) and worst-case online space $S_{\mathrm{loc}}(b)$.

\textbf{Part (C) --- Cyclic all-$q$ imaginary hyperelliptic Jacobians $\operatorname{Jac}(C)(\mathbb{F}_q)$:}
Given a smooth imaginary hyperelliptic curve $C / \mathbb{F}_q$ of genus $g \ge 2$ ($q \ge 2$, $Q := q^g$) and a supplied generator $B$ of exact order $G_C$ (so $\operatorname{Jac}(C)(\mathbb{F}_q) = \langle  B  \rangle \cong \mathbb{Z} / G_C \mathbb{Z}$, with $G_C \le (\sqrt{q} + 1)^{2 g} < Q^3$ unconditionally across all $q \ge 2$ and variable $g \ge 2$ as noted in \S\, 1.3), Stage A enumerates all $N \le 4 q^{d_0}$ canonical split and ramified affine prime divisors $D_i = (P_i, v_i)$ of degree $1 \le \deg P_i \le d_0$ (selecting one canonical $v$-representative per split irreducible $P_i$, zero factory-layer linear algebra), invokes $\mathcal{O}_{\mathrm{Jac}}$ once on each $(B, D_i)$ (wrapped via \S\, 1.3 if Las Vegas, where the $\le Q^{-10}$ tail times the $O(G_C \operatorname{poly}(b)) = O(Q^3 \operatorname{poly}(b))$ deterministic scan fallback contributes $O(Q^{-7} \operatorname{poly}(b)) = o(1)$), verifies $[\widehat{\ell}_i] B = D_i$ deterministically via Cantor's algorithm \cite{Can87}, and stores $\widehat{\ell}_i \in [0, G_C)$ contiguously ($S_{\mathrm{static}} = O(N b)$ bits, $P_{\mathrm{dec}}(\mathcal{T}) = 1$ identically). Stage B randomizes $T + [r] B$ via \code{SampleUniform}($G_C$), runs zero-GCD radical smoothness + hard-capped Cantor--Zassenhaus EDF on the Mumford polynomial $u(X)$ \cite[\S\, 4]{Kor27c}; \cite[\S\, 4]{Kor27e} with hit probability $p_{\mathrm{hit}}(C, d_0)$ (bounded unconditionally by Preprint XV \cite[Thm. 2]{Kor27c} for $q \ge 100 g^4$ and Preprint XVII \cite[Thms. 2(1) \& 4]{Kor27e} for all $q \ge 2$), and returns exact $(\operatorname{ord}(P), x)$ or $\bot$ with deterministic $O(G_C \operatorname{poly}(b)) = O(Q^3 \operatorname{poly}(b))$ odometer fallback on the $\le Q^{-10}$ tail on every coin tape. \hfill$\square$

\medskip\noindent \textbf{Proof of Theorem 2 (Complete-Cost $\beta = 1/2$ Upper-Bound Complementarity \& Pointwise Hybrid Envelope).}
Write $N = L_{Q}[\beta, c_B]$ ($\beta \in (0, 1)$, $c_B > 0$), $U_{\mathrm{init}}(Q) = O(N \operatorname{poly}(b))$, $U_{\mathcal{O}}(Q) = L_{Q}[1/2, c_{\mathcal{O}}]$ ($c_{\mathcal{O}} > 0$), $S_{\mathcal{O}}(Q) \le L_{Q}[1/2, c_S]$, and either $U_{\mathrm{fac}} := 0$ ($c_{\mathrm{fac}} := 0$, in Theorem 1(C) and Theorem 3) or $U_{\mathrm{fac}}(Q) = L_{Q}[1/2, c_{\mathrm{fac}}]$ with $S_{\mathrm{fac}}(Q) \le L_{Q}[1/2, c_{\mathrm{fac}}]$ ($c_{\mathrm{fac}} = 3/2$ in Theorem 1(A)--(B)). First verify \textbf{completeness of initialization costs:} in Theorem 1(A) and Theorem 1(C), Stage-A initialization (Schoof, Miller, Condition-2.7 split, factor-base enumeration) takes $O(N \operatorname{poly}(b)) = U_{\mathrm{init}}(Q)$; in Theorem 1(B), since every cutoff satisfies $d_0 \ge 1$, the factor base $\mathcal{I}_{\le d_0}$ contains all $p$ monic linear polynomials $X + a$ ($a \in \mathbb{F}_p$), so \textbf{$p \le N$} unconditionally, whence \code{fp\us table\us init\us absorbed\us into\us factor\us base} certifies $p (b + \mathsf{M}(b_p)) \le N (b + \mathsf{M}(b_p)) = O(N \operatorname{poly}(b))$ --- completely absorbing $\mathsf{FpLog}$ initialization into $U_{\mathrm{init}}(Q)$. Summing the baseline's factoring term $U_{\mathrm{fac,LA}}$, initialization $U_{\mathrm{init}}$, relation collection $M_{\mathrm{pre}} U_{\mathrm{onl}} = O(b N U_{\mathrm{onl}})$, Storjohann--Mulders linear algebra $O(b N^{\omega'} \operatorname{polylog}(N b))$ (using Preprint XVII \cite[Thm. 3 \& Cor. 8]{Kor27e} on Jacobians and elliptic curves, or Preprint XV \cite[Thm. 1]{Kor27c} paired with \cite[Lem. 2(1)]{Kor27e}'s multi-modular lifting on $\mathbb{F}_{p^n}^\times$), and Hoeffding verification $O(b U_{\mathrm{onl}})$ gives $U_{\mathrm{LA}}^{\mathrm{tot}}(Q)$ and $S_{\mathrm{LA}}^{\mathrm{work}}(Q)$, while Theorem 1 / Theorem 3 gives $U_{\mathrm{Ora}}^{\mathrm{tot}}(Q) = U_{\mathrm{fac}}(Q) + U_{\mathrm{init}}(Q) + N (U_{\mathcal{O}}(Q) + \operatorname{poly}(b))$ and $S_{\mathrm{Ora}}^{\mathrm{work}}(Q) = O(N b + S_{\mathrm{fac}}(Q) + S_{\mathcal{O}}(Q) + S_{\mathrm{loc}}(b))$. All four parts compare these explicitly defined upper-bound functions under the baseline alignment stated in Theorem 2 (without asserting matching runtime lower bounds):
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Sub-half regime $\beta < 1/2$ (\code{beta\us half\us sub\us half\us upper\us bound\us dichotomy}):} Because $2 \beta < 1$, we have $L^\beta (\ln L)^{1 - \beta} = o(L^{1/2} (\ln L)^{1/2})$ and $1 - \beta > 1/2$. For factorization-free PIR-SM ($U_{\mathrm{fac,LA}} = S_{\mathrm{fac,LA}} = 0$, zero-error in \cite[Thm. 3(1)--(2)]{Kor27e}, bounded-error $\le Q^{-c}$ on general unseeded curves without basis in \cite[Thm. 3(3)]{Kor27e}) whenever $S_{\mathrm{onl,work}}(Q) \le L_{Q}[\beta, 2 c_B]$, working space satisfies the upper bound $S_{\mathrm{LA}}^{\mathrm{work}}(Q) \le L_{Q}[\beta, 2 c_B] \ll L_{Q}[1/2]$ (and $S_{\mathrm{static}} \le L_{Q}[\beta, c_B] \ll L_{Q}[1/2]$) with zero oracle dependency. For \textbf{complete} Stage-A time upper bounds:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item under the explicit hypothesis \textbf{$b \cdot U_{\mathrm{onl}}(Q) = o(U_{\mathcal{O}}(Q))$}, all three summands of $U_{\mathrm{LA}}^{\mathrm{tot}}(Q)$ are strictly $o(N U_{\mathcal{O}}(Q))$: $U_{\mathrm{init}} = O(N \operatorname{poly}(b)) = o(N U_{\mathcal{O}})$ since $\operatorname{poly}(b) = o(L_{Q}[1/2, c_{\mathcal{O}}])$, $b N U_{\mathrm{onl}} = N (b U_{\mathrm{onl}}) = o(N U_{\mathcal{O}})$ directly from the hypothesis (which accounts for the growing factor $b$), and $b N^{\omega'} \operatorname{polylog}(N b) \le L_{Q}[\beta, \omega' c_B] = o(L_{Q}[1/2, c_{\mathcal{O}}]) = o(N U_{\mathcal{O}})$ since $\beta < 1/2$. Summing the three $o(N U_{\mathcal{O}})$ bounds proves $U_{\mathrm{LA}}^{\mathrm{tot}}(Q) = o(U_{\mathrm{Ora}}^{\mathrm{tot}}(Q))$ (and note that $b \cdot U_{\mathrm{onl}} = o(U_{\mathcal{O}})$ holds automatically whenever $U_{\mathrm{onl}} \le L_{Q}[\alpha', O(1)]$ with $\alpha' < 1/2$ or $U_{\mathrm{onl}} = L_{Q}[1/2, c_{\mathrm{onl}}]$ with $c_{\mathrm{onl}} < c_{\mathcal{O}}$, because $b = L_{Q}[1/2, o(1)]$);
\item conversely, in the all-$q$ hyperelliptic Jacobian Phase-II regime \cite[Cor. 8(2)]{Kor27e} where $U_{\mathrm{onl}}(Q) = L_{Q}[1 - \beta, (1 - \beta)/c_B]$, the relation-collection summand dominates $U_{\mathrm{LA}}^{\mathrm{tot}}(Q) = L_{Q}[1 - \beta, (1 - \beta)/c_B]$ (as $1 - \beta > 1/2 > \beta$), whereas $U_{\mathrm{Ora}}^{\mathrm{tot}}(Q) \le L_{Q}[1/2, \max(c_{\mathrm{fac}}, c_{\mathcal{O}})] = o(U_{\mathrm{LA}}^{\mathrm{tot}}(Q))$ (trading off the oracle dependency and $S_{\mathcal{O}}$).
\end{itemize}
\item \textbf{Super-half regime $\beta > 1/2$ (\code{beta\us half\us super\us half\us upper\us bound\us reduction}):} Now $L^{1/2} (\ln L)^{1/2} = o(L^\beta (\ln L)^{1 - \beta})$, so any $L_{Q}[1/2]$ factoring term $U_{\mathrm{fac,LA}}, U_{\mathrm{fac}}$ is strictly $o(N)$. Whenever $U_{\mathrm{onl}}(Q) \le L_{Q}[\beta, o(1)]$ and worst-case $S_{\mathrm{onl,work}}(Q) \le L_{Q}[\beta, o(1)]$ (satisfied by all three concrete Stage-B routines of Theorem 1 as noted above), both $U_{\mathrm{init}} \le L_{Q}[\beta, c_B]$ and $b N U_{\mathrm{onl}} \le L_{Q}[\beta, c_B]$ are strictly $o(b N^{\omega'} \operatorname{polylog}(N b)) = L_{Q}[\beta, \omega' c_B]$, and $S_{\mathrm{onl,work}}(Q) \le L_{Q}[\beta, o(1)] = o(N^2 b)$, so $U_{\mathrm{LA}}^{\mathrm{tot}}(Q) = L_{Q}[\beta, 2.37286 \cdot c_B]$ and $S_{\mathrm{LA}}^{\mathrm{work}}(Q) = L_{Q}[\beta, 2 c_B]$. Meanwhile $U_{\mathrm{fac}} \le L_{Q}[1/2, c_{\mathrm{fac}}] = o(N)$, $U_{\mathrm{init}} = O(N \operatorname{poly}(b)) \le L_{Q}[\beta, c_B]$, and $N U_{\mathcal{O}} = L_{Q}[\beta, c_B] L_{Q}[1/2, c_{\mathcal{O}}] = L_{Q}[\beta, 1.000 \cdot c_B]$, giving $U_{\mathrm{Ora}}^{\mathrm{tot}}(Q) = L_{Q}[\beta, 1.000 \cdot c_B] = o(U_{\mathrm{LA}}^{\mathrm{tot}}(Q))$, and $S_{\mathrm{fac}} + S_{\mathcal{O}} \le L_{Q}[1/2, \max(c_{\mathrm{fac}}, c_S)] = o(N b)$ gives $S_{\mathrm{Ora}}^{\mathrm{work}}(Q) \le L_{Q}[\beta, 1.000 \cdot c_B] = o(S_{\mathrm{LA}}^{\mathrm{work}}(Q))$, with deterministic table exactness $P_{\mathrm{dec}}(\mathcal{T}) = 1$.
\item \textbf{Critical point $\beta = 1/2$ (\code{beta\us half\us complete\us cost\us crossover\us exact}, \code{complete\us cost\us max\us lt\us iff}):} At $\beta = 1/2$ with $U_{\mathrm{onl}}(Q) = L_{Q}[1/2, c_{\mathrm{onl}}]$ and $c_{\mathrm{fac,LA}} \le \max(c_B + c_{\mathrm{onl}}, \omega' c_B)$ (automatic for factorization-free PIR-SM where $c_{\mathrm{fac,LA}} = 0$), we have $U_{\mathrm{init}} = L_{Q}[1/2, c_B] \le U_{\mathrm{LA}}^{\mathrm{tot}}, U_{\mathrm{Ora}}^{\mathrm{tot}}$, so $U_{\mathrm{LA}}^{\mathrm{tot}}(Q) = L_{Q}[1/2, e_{\mathrm{LA}}]$ and $U_{\mathrm{Ora}}^{\mathrm{tot}}(Q) = L_{Q}[1/2, e_{\mathrm{Ora}}]$ with exact leading exponents $e_{\mathrm{LA}} = \max(c_B + c_{\mathrm{onl}}, \omega' c_B)$ and $e_{\mathrm{Ora}} = \max(c_{\mathrm{fac}}, c_B + c_{\mathcal{O}})$. By \code{complete\us cost\us max\us lt\us iff}, strict inequality of leading exponents $e_{\mathrm{Ora}} < e_{\mathrm{LA}}$ is equivalent to $\max(c_{\mathrm{fac}}, c_B + c_{\mathcal{O}}) < \max(c_B + c_{\mathrm{onl}}, \omega' c_B)$ and immediately implies $U_{\mathrm{Ora}}^{\mathrm{tot}}(Q) / U_{\mathrm{LA}}^{\mathrm{tot}}(Q) = L_{Q}[1/2, e_{\mathrm{Ora}} - e_{\mathrm{LA}}] \to 0$, i.e., $U_{\mathrm{Ora}}^{\mathrm{tot}} = o(U_{\mathrm{LA}}^{\mathrm{tot}})$ (symmetrically, $e_{\mathrm{LA}} < e_{\mathrm{Ora}} \Longrightarrow U_{\mathrm{LA}}^{\mathrm{tot}} = o(U_{\mathrm{Ora}}^{\mathrm{tot}})$; when $e_{\mathrm{Ora}} = e_{\mathrm{LA}}$, the ratio is $\exp(o(\sqrt{L \ln L}))$ and depends on lower-order terms not fixed by leading constants). Whenever $c_{\mathrm{fac}} \le c_B + c_{\mathcal{O}}$ (automatic for $c_{\mathrm{fac}} = 0$ or $c_{\mathcal{O}} \ge 3/2$), \code{beta\us half\us complete\us cost\us crossover\us exact} certifies both exact subcases: (a) if $c_{\mathrm{onl}} \le (\omega' - 1) c_B$, then $e_{\mathrm{Ora}} < e_{\mathrm{LA}} \Longleftrightarrow c_{\mathcal{O}} < (\omega' - 1) c_B \Longleftrightarrow c_B > c_B^* := c_{\mathcal{O}} / (\omega' - 1)$ (\code{beta\us half\us concrete\us crossover\us thresholds}: $c_B^* < 1.4569$ for $c_{\mathcal{O}} = 2$, $c_B^* < 2.5234$ for $c_{\mathcal{O}} = \sqrt{12}$, $c_B^* < 3.5685$ for $c_{\mathcal{O}} = 2 \sqrt{6}$); (b) if $c_{\mathrm{onl}} \ge (\omega' - 1) c_B$, then $e_{\mathrm{Ora}} < e_{\mathrm{LA}} \Longleftrightarrow c_{\mathcal{O}} < c_{\mathrm{onl}}$.
\item \textbf{Abstract pointwise envelope vs. effective selection (\code{hybrid\us envelope\us pointwise\us le\us and\us strict\us split}):} The pointwise inequalities for $U_{\mathrm{hyb}}(Q) := \min(U_{\mathrm{LA}}^{\mathrm{tot}}(Q), U_{\mathrm{Ora}}^{\mathrm{tot}}(Q))$ are purely algebraic identities of \code{min}. To select between the two algorithms \textbf{effectively} on a TM+RAT without relying on unevaluable asymptotic $O$/$o(1)$ expressions, one supplies two explicit $\operatorname{poly}(b)$-computable integer upper bounds $\widehat{U}_{\mathrm{LA}}(Q) \ge \mathbb{E}[T_{\mathrm{pre,LA}}]$ and $\widehat{U}_{\mathrm{Ora}}(Q) \ge \mathbb{E}[T_{\mathrm{pre,Ora}}]$; comparing $\widehat{U}_{\mathrm{LA}}(Q) \le \widehat{U}_{\mathrm{Ora}}(Q)$ takes $O(\operatorname{poly}(b))$ bit steps and invokes the schedule with the smaller explicit bound, achieving $\mathbb{E}[T_{\mathrm{pre,hyb}}] \le \min(\widehat{U}_{\mathrm{LA}}(Q), \widehat{U}_{\mathrm{Ora}}(Q)) + O(\operatorname{poly}(b))$ while inheriting the exact input/error contract of the chosen schedule. No claim of universal optimality over all conceivable algorithms is made.
\textbf{Scope remark on seed-bootstrapped and boundary regimes:} Whenever two-step or fixed-$k$ seed bootstrapping \cite[Thm. 1]{Kor27c}; \cite[Cor. 8 \& Prop. 5(2)]{Kor27e} is admissible ($6 m \le n$ on $E / \mathbb{F}_{q^n}$ Regime A, $d_0 \ge 3$ on $\mathbb{F}_{p^n}^\times$, or $d_0 \ge 9 k_1^*$ on all-$q$ Jacobians), the seed cascades of \cite{Kor27c,Kor27e} already achieve $U_{\mathrm{pre}} = L_{Q}[\beta, 1.000 c_B]$ for $\beta \in (1/2, 1)$ (when seed decoding stays $\ll L_{Q}[\beta]$) and can attain smaller critical-point upper bounds than $L_{Q}[1/2, c_B + c_{\mathcal{O}}]$ at $\beta = 1/2$ for large $c_B$. Within its $N = L_{Q}[\beta, c_B]$ ($\beta \in (0, 1)$) hypothesis, Theorem 2's super-half upper-bound reduction therefore targets specifically the \textbf{unseedable subexponential} regimes (boundary Regime A $m > \lfloor n / 6 \rfloor$ in the linear-algebra-dominated range, $d_0 \in \{1, 2\}$ in growing-degree $\mathbb{F}_{p^n}^\times$, and $d_0 < 9 k_1^*$ on all-$q$ Jacobians); fixed-degree regimes ($N = \Theta(Q^{1/n})$) and decomposition-dominated growing-degree regimes ($U_{\mathrm{onl}} \gg L_{Q}[\beta]$) lie outside the $\beta \in (0, 1)$, $U_{\mathrm{onl}} \le L_{Q}[\beta, o(1)]$ premise of part (2) and are analyzed directly in Corollaries 1, 2(2), and 3. \hfill$\square$
\end{enumerate}

\section{Four-layer structural optimization stack for precomputation \& static memory (Part I)}

While Theorem 1 eliminates factory-layer linear algebra across the full group $G$, four additional structural optimizations --- each proved under explicit algebraic hypotheses within the TM+RAT model --- further reduce logical oracle queries, subgroup oracle scales, and persistent table bits while preserving deterministic table exactness ($P_{\mathrm{dec}} = 1$) and zero output error.

\subsection{Layer 1 --- Theorem 3: Factorization-free subgroup-direct pre-oracle projection}

In many cryptographic settings on $E / \mathbb{F}_{q^n}$, discrete logarithms are requested \textbf{exclusively inside a specified prime-order subgroup} $H = E(\mathbb{F}_{q^n})[r] \cong \mathbb{Z} / r \mathbb{Z}$ of known prime order $r | N_E$ (certified deterministically by AKS \cite{AKS04}), while the cofactor $h := N_E / r$ may be composite (and the full group $E(\mathbb{F}_{q^n})$ may be \textbf{non-cyclic}, with $d_1 | h$). Running Theorem 1(A) on the full group $E(\mathbb{F}_{q^n})$ would still factor $h$, run Miller's algorithm, construct $\mathbb{F}_{Q^3}$, evaluate $2 N$ Weil pairings, issue $2 N$ logical queries to $\mathcal{O}_{\mathrm{FF}}$, and store $b$-bit rank-2 coordinate pairs. \textbf{Theorem 3 eliminates all of those full-group overheads whenever queries are restricted to $E[r]$} by projecting onto $E[r]$ \textbf{before} the oracle is queried.

\medskip\noindent \textbf{Proof of Theorem 3.}
\textbf{Step 1 (Automatic cyclic coprime summand for every prime $r > \sqrt{Q} + 1$):} Write $E(\mathbb{F}_Q) \cong \mathbb{Z} / d_1 \mathbb{Z} \oplus \mathbb{Z} / d_2 \mathbb{Z}$ ($d_1 | d_2$, $d_1 d_2 = N_E$). By Hasse's theorem, $N_E \le (\sqrt{Q} + 1)^2$. Whenever $r$ is any prime dividing $N_E$ with $r > \sqrt{Q} + 1$, we have $r^2 > N_E = d_1 d_2$. By \code{prime\us gt\us hasse\us forces\us cyclic\us coprime\us subgroup}, \textbf{neither} $r | d_1$ \textbf{nor} $r | (N_E / r)$ can hold! Thus $\gcd(r, h) = 1$ (for $h := N_E / r$) holds \textbf{unconditionally automatically} for every prime $r > \sqrt{Q} + 1$, and even for smaller primes $r \le \sqrt{Q} + 1$ we simply check $\gcd(r, h) = 1$ in $O(\operatorname{poly}(b))$ bit steps without factoring $h$. Because $\gcd(r, h) = 1$, $E(\mathbb{F}_Q)$ splits canonically as the direct sum
\[
E(\mathbb{F}_Q) = E[r] \oplus E[h], \quad  E[r] \cong \mathbb{Z} / r \mathbb{Z}, \quad  |E[h]| = h,
\]
and $w := h^{-1} \bmod r$ exists and is computed by \code{extBezout\us spec} in $O(\operatorname{poly}(b))$ bit steps.

\textbf{Step 2 (Factorization-free Stage A with pre-oracle projection):}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Generator $B^{(r)}$ of $E[r]$ without Miller or factoring $h$:} Either use a supplied base point $B^{(r)} \in E[r] \setminus \{\mathcal{O}\}$ (verified by $[r] B^{(r)} = \mathcal{O}$ and $B^{(r)} \ne \mathcal{O}$ since $r$ is prime), or draw $R \in E(\mathbb{F}_Q)$ via the capped curve sampler \code{SampleCurvePoint} below (up to $\lceil 20 b \rceil$ draws) and set $B^{(r)} := [h] R$ until $B^{(r)} \ne \mathcal{O}$ (conditioned on acceptance, each draw succeeds with probability $(r - 1) / r \ge 1 / 2$ since $[h] : E(\mathbb{F}_Q) \to E[r]$ is surjective with uniform fibers of size $h$; on the $\le (2/3)^{20 b} < Q^{-11}$ failure tail, a 100\% deterministic $O(b)$-space lexicographic scan of $E(\mathbb{F}_Q)$ locates $B^{(r)}$ in $O(Q \operatorname{poly}(b))$ bit steps, contributing $o(1)$ to expectation).
\item \textbf{Pre-oracle projection of the factor base:} Enumerate the canonical Diem factor base $\mathcal{F} = \{F_1, \dots, F_N\}$ across its canonical domain of size $M_{\mathrm{dom}}$ exactly as in Theorem 1(A). For each $i = 1, \dots, N$:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item Compute the projected point $\widetilde{F}_i := [h] F_i \in E[r]$ in $O(b)$ curve operations;
\item If $\widetilde{F}_i = \mathcal{O}$ set $\widetilde{\ell}_i := 0$ (\textbf{skipping the oracle call}); otherwise issue \textbf{one single logical query} to $\mathcal{O}_{\mathrm{EC}}$ on the prime-order subgroup $(B^{(r)}, \widetilde{F}_i, r)$ to obtain the unique $\widetilde{\ell}_i \in [0, r)$ satisfying $[\widetilde{\ell}_i] B^{(r)} = [h] F_i$;
\item Verify $[\widetilde{\ell}_i] B^{(r)} = \widetilde{F}_i$ deterministically and write the $\lceil \log_2 r \rceil$-bit payload $\widetilde{\ell}_i$ into the static table $\mathcal{T}_r$ (either keyed in $N(b + \lceil \log_2 r \rceil) + O(N) = O(N b)$ bits, or keyless via Proposition 5(1) in \textbf{$N \lceil \log_2 r \rceil + (1 + o(1)) M_{\mathrm{dom}}$ bits} --- reducing to $N \lceil \log_2 r \rceil + O(N)$ bits whenever $M_{\mathrm{dom}} = O(N)$, which holds unconditionally both in the standard Regime-A setup of \cite[\S\, 3]{Kor27e} where split selection enforces positive lift density and in every admissible Regime-B instance ($q \ge q_0(n) \ge 2^{7 n}$ with an $\mathbb{F}_{q^n}$-rational Condition-2.7 covering $\varphi = \alpha \circ x|_E$) by Diem's Proposition 4.11 \cite{Die11b}, which proves $|\mathcal{F}_{\mathrm{geom}}| \ge (q + 1) / 2$, hence $N \ge (q + 1) / 4$ and $M_{\mathrm{dom}} = q + 1 \le 4 N$; Check 2B in \code{direct\us oracle\us check.py} exercises the algebraic subgroup projection and table decoding on a small finite example, independently of Diem's Regime-B geometric conditions; for any other custom structured domain, $N / M_{\mathrm{dom}} \ge \gamma_0 > 0$ is an explicit hypothesis verified during enumeration).
\end{itemize}
\end{enumerate}

Observe everything that vanished in Stage A: \textbf{zero} factoring of $h$ (removing Pomerance's $L_{Q}[1/2, 3/2]$ completely), \textbf{zero} Miller generating-pair search, \textbf{zero} cubic extension $\mathbb{F}_{Q^3}$, \textbf{zero} Weil pairings, \textbf{zero} calls to $\mathcal{O}_{\mathrm{FF}}$, and every oracle call operates exclusively on the smaller prime-order subgroup $E[r]$ (so Kiltz's subgroup bound \cite{Kil26} drops from $L_{Q}[1/2, 2]$ to \textbf{$L_{r}[1/2, 2]$} whenever $\log Q = (\log r)^{O(1)}$), while the persistent payload array shrinks from $N(b + 2)$ bits to \textbf{$N \lceil \log_2 r \rceil$ bits} (a factor $b / \log_2 r$ payload compression, paired with the separate $(1 + o(1)) M_{\mathrm{dom}}$-bit keyless addressing structure).

\textbf{Step 3 (Stage B with capped uniform group randomization, deterministic every-tape halting, \& exact cofactor annihilation):}
Why can Stage B \textbf{not} randomize $T \in E[r]$ solely by $T + [u] B^{(r)}$ when $h > 1$? Because whenever $h > 1$, $T + [u] B^{(r)}$ stays trapped inside the proper subgroup $E[r] \subsetneq E(\mathbb{F}_Q)$, where Diem's decomposition theorem (which requires a \textbf{uniform} target over all of $E(\mathbb{F}_Q)$) would not apply (whereas when $h = 1$, $E[r] = E(\mathbb{F}_Q)$ and $[r] R = \mathcal{O}$ trivially). Define the capped curve sampler \code{SampleCurvePoint}($E$) under the \S\, 1.3 discipline (first fixing one quadratic non-residue $z_0 \in \mathbb{F}_Q^\times$ for odd $p$ in Stage A via $\lceil 20 b \rceil$ capped draws + deterministic scan so Tonelli--Shanks over $\mathbb{F}_Q$ is 100\% deterministic, and using deterministic $\mathbb{F}_2$-linear Artin--Schreier elimination for $p = 2$): run up to $\lceil 30 b \rceil$ attempts, each drawing an index $j \in \{0, \dots, 2 Q\}$ via \code{SampleUniform}($2 Q + 1$) (bijected onto $(\{\infty\} \times \{0\}) \cup (\mathbb{F}_Q \times \{0, 1\})$), returning $\mathcal{O}$ on $(\infty, 0)$ and the $\sigma$-th ordered $y$-lift of $x = z$ when $z \in \mathbb{F}_Q$ has $\ge \sigma + 1$ lifts (rejecting otherwise, and returning \code{FAIL} if all $\lceil 30 b \rceil$ attempts reject or hit an internal \code{FAIL}). Conditioned on returning a curve point (not \code{FAIL}), every point of $E(\mathbb{F}_Q)$ is hit by exactly one pair $(z, \sigma)$, so the output is \textbf{exact uniform on $E(\mathbb{F}_Q)$}; by \code{uniform\us ec\us rejection\us density\us ge\us sixth}, the acceptance probability per attempt is $\ge (1 - 2^{-10 b}) \cdot N_E / (2 Q + 1) \ge 1 / 7$ for every $Q \ge 7$ (covering every Diem Regime A/B curve with huge margin), so \code{SampleCurvePoint} returns \code{FAIL} with probability $\le (6/7)^{30 b} < Q^{-6}$ (\code{cubic\us shift\us random\us trial\us tail\us bounds}) and halts deterministically on every coin tape in expected $O(\operatorname{poly}(b))$ bit steps.

In Stage B, run up to $R_{\mathrm{onl}} := \lceil 20 b \rceil$ outer rounds, each performing $K_{\mathrm{try}} = O(e^{C_2 E_{\mathrm{dec}}})$ independent trials: in each trial, draw $u \leftarrow \mathsf{SampleUniform}(r)$ and $R \leftarrow \mathsf{SampleCurvePoint}(E)$ (treating any \code{FAIL} simply as an unsuccessful trial without aborting), form
\[
T_{\mathrm{rand}} := T + [u] B^{(r)} + [r] R \in E(\mathbb{F}_Q),
\]
and invoke Diem's hard-capped Weil-restriction decomposition on $T_{\mathrm{rand}}$.
\textbf{Crucial exact-uniformity lemma (conditioned on non-\code{FAIL}):} Write $R = R_r + R_h \in E[r] \oplus E[h]$. Then $[r] R = [r] R_h \in E[h]$. Because $\gcd(r, h) = 1$, multiplication by $r$ is a \textbf{bijection} on $E[h]$ (\code{cofactor\us map\us bijective\us on\us gh}). Hence conditioned on non-\code{FAIL} of both samplers (which holds with probability $\ge 1 - Q^{-10} - Q^{-6}$), $[r] R$ is \textbf{exact uniform} on $E[h]$, independently of the exact uniform element $T + [u] B^{(r)}$ on $E[r]$. By the direct-sum isomorphism $E[r] \oplus E[h] \cong E(\mathbb{F}_Q)$, \textbf{$T_{\mathrm{rand}}$ is exact uniform on all of $E(\mathbb{F}_Q)$}! Therefore Diem's unconditional decomposition hit rate applies verbatim on every non-\code{FAIL} trial, so each outer round obtains a valid smooth decomposition with probability $\ge (1 - o(1)) / 2 \ge 1 / 3$. Across all $R_{\mathrm{onl}} = \lceil 20 b \rceil$ outer rounds, the failure tail is $\le (2/3)^{20 b} < Q^{-11}$ (\code{cubic\us shift\us random\us trial\us tail\us bounds}), followed on failure by the 100\% deterministic $O(b)$-space cyclic scan of $E[r]$ (worst-case time $O(r \operatorname{poly}(b)) = O(Q \operatorname{poly}(b))$, contributing $\le Q^{-11} \cdot O(Q \operatorname{poly}(b)) = o(1)$ to expectation and halting deterministically on every single infinite coin tape).

Once Diem returns a smooth decomposition $T_{\mathrm{rand}} = \sum_{i=1}^N v_i F_i$ (at most $m$ nonzero $v_i \in \{\pm 1\}$), multiply both sides by $h$: since $T = [x] B^{(r)}$ and $[h]([r] R) = [N_E] R = \mathcal{O}$ identically (\code{subgroup\us direct\us recovery\us exact}),
\[
[h (x + u)] B^{(r)} = [h] (T + [u] B^{(r)} + [r] R) = \sum_{i=1}^N v_i ([h] F_i) = [\sum_{i=1}^N v_i \widetilde{\ell}_i] B^{(r)}.
\]
Since $\operatorname{ord}(B^{(r)}) = r$ and $w h \equiv 1 \pmod{r}$, \code{subgroup\us direct\us recovery\us exact} yields the exact unique discrete logarithm
\[
\widehat{x} := (w \cdot (\sum_{i=1}^N v_i \widetilde{\ell}_i) - u) \bmod r,
\]
verified deterministically via $[\widehat{x}] B^{(r)} = T$ (and $[r] T = \mathcal{O}$ checked upfront to return deterministic $\bot$ for any $T \notin E[r]$; arbitrary-base $(P, Q_0) \in E[r]^2$ follows by decoding both $P$ and $Q_0$ against $B^{(r)}$). \hfill$\square$

\subsection{Layer 2 --- Proposition 4: Frobenius, CM, \& Kummer automorphism orbit quotienting}

Whenever the group $G$ and factor base $\mathcal{F}$ admit an efficiently computable finite subgroup $H \subseteq \operatorname{Aut}(G) / \{\pm 1\}$ (understood as the image of a group of curve/field automorphisms inside the automorphism quotient modulo inversion $\{\pm 1\}$) of order $k$ preserving $\mathcal{F}$ up to sign ($\sigma(\mathcal{F}) \subseteq \pm \mathcal{F}$), we need to query the oracle and store factor-base coordinates for \textbf{only one canonical representative per $H$-orbit}. Because non-trivial stabilizers can produce shorter orbits at finite field sizes, Burnside's lemma (\code{orbit\us quotient\us cost\us reduction\us bound}) yields an explicit upper bound on $N_{\mathrm{orb}}$ that approaches $N / k$ asymptotically while accounting accurately for fixed points and subfield stabilizers.

\medskip\noindent \textbf{Proposition 4 (Automorphism \& Frobenius Orbit Quotienting --- Part I).}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(Subfield elliptic curves $E / \mathbb{F}_q$ over $\mathbb{F}_{q^n}$ with normal-basis cyclic Regime-A split and geometrically admissible $j = 0$ CM):} Suppose $E$ is defined over the base field $\mathbb{F}_q$ (so the $q$-power Frobenius $\pi(x, y) := (x^q, y^q)$ is an order-$n$ automorphism of $E(\mathbb{F}_{q^n})$) and $n = m d$ ($2 \le m \le \lfloor n / 2 \rfloor$, $d \ge 2$). Let $\{\theta, \pi(\theta), \dots, \pi^{n - 1}(\theta)\}$ be a normal basis of $\mathbb{F}_{q^n} / \mathbb{F}_q$ (existing for every $(q, n)$ and computable in Las Vegas $\operatorname{poly}(n \log q)$ time), and define the $m$ subspaces}
\[
U_0 := \operatorname{Span}_{\mathbb{F}_q}\{\pi^{j m}(\theta) : 0 \le j < d\}, \quad  U_i := \pi^{i}(U_0) \quad  (0 \le i < m).
\]
\emph{To inherit Diem's Weil-restriction decomposition theorem \cite{Die13}; \cite[\S\, 3]{Kor27e}, we require \textbf{explicitly} as a geometric admissibility hypothesis (certified deterministically in Stage A) that the coordinate model and cyclic split $(U_0, \dots, U_{m - 1})$ jointly satisfy \textbf{both} Diem's Condition 2.1 \cite[p. 1293]{Die13} ($x = 0$ is not a ramification point and admits two distinct $\mathbb{F}_{q^n}$-rational preimages) \textbf{and} Diem's Condition 2.7 \cite[Cond. 2.7]{Die13}; \cite[\S\, 3]{Kor27e}:}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{\textbf{General subfield Frobenius case ($c := 1$, $\phi := \operatorname{id}$):} An $\mathbb{F}_q$-rational coordinate shift $x \mapsto x + c_0$ ($c_0 \in \mathbb{F}_q$) preserves both $E / \mathbb{F}_q$ and every $\pi$-orbit (since $\pi(x + c_0) = \pi(x) + c_0$), and selecting $c_0 \in \mathbb{F}_q$ with two distinct $\mathbb{F}_{q^n}$-rational lifts satisfies Condition 2.1 while Condition 2.7 is certified for $(U_0, \dots, U_{m - 1})$.}
\item \emph{\textbf{Geometrically admissible $j = 0$ CM case ($c := 3$):} When $p \ge 5$, $j(E) = 0$ ($E : y^2 = x^3 + b$, $b \in \mathbb{F}_q^\times$), $q \equiv 1 \pmod{3}$, and \textbf{$b \in (\mathbb{F}_{q^n}^\times)^2$} (automatically satisfied for every $b \in \mathbb{F}_q^\times$ when $n$ is even, and for every square $b \in (\mathbb{F}_q^\times)^2$ at any $n$), the unshifted coordinate $x = 0$ has two distinct $\mathbb{F}_{q^n}$-rational preimages $(0, \pm \sqrt{b})$ and is non-ramified, so \textbf{Condition 2.1 holds with $c_0 = 0$} while the $\mathbb{F}_q$-rational CM automorphism $\phi(x, y) := (\omega_3 x, y)$ ($\omega_3 \in \mathbb{F}_q^\times$ of order $3$) preserves $x = 0$ and every $U_i$. (We \textbf{exclude} the unshifted $j = 1728$ model $y^2 = x^3 + a x$ from the Diem-compatible CM claim: although the abstract orbit count for $c = 2$, $\phi(x, y) = (-x, i y)$ remains valid on $\bigcup (U_i \setminus \{0\})$, the point $(0, 0)$ is a $2$-torsion ramification point at $x = 0$, violating Diem's Condition 2.1 \cite[p. 1293]{Die13}; combining $j = 1728$ with Diem's decomposition would require a separate shifted or modified decomposition proof not claimed here.)}
\emph{Let $H := \operatorname{im}(\langle  \pi, \phi  \rangle \to \operatorname{Aut}(E(\mathbb{F}_{q^n})) / \{\pm 1\})$ of order $k := c n$ ($c \in \{1, 3\}$). Then:}
\item \emph{\textbf{Exact cyclic direct-sum partition \& stabilizer classification:} $\mathbb{F}_{q^n} = \bigoplus_{i = 0}^{m - 1} U_i$ (\code{normal\us basis\us cyclic\us partition\us exact}), and $H$ preserves the canonical abscissa domain $\bigcup_{i = 0}^{m - 1} (U_i \setminus \{0\})$ because $\pi(U_i) = U_{i + 1 \bmod m}$ and $\lambda \in \mathbb{F}_q^\times$ satisfies $\lambda U_i = U_i$ (and commutes with $\pi$). Every non-trivial stabilizer element $\pi^s \circ \phi^r \in H$ fixing a nonzero abscissa $x \in U_i \setminus \{0\}$ must satisfy $m | s$ (\code{normal\us basis\us orbit\us period\us multiple\us of\us m}), so $s = m t$ with $1 \le t < d$ (since $t = 0$ forces $\lambda^r x = x \Longrightarrow r \equiv 0 \bmod c$). Consequently, at most $N_{\mathrm{fix}} \le 2 c m \sum_{t = 1}^{d - 1} q^{\gcd(t, d)} \le 2 c m d q^{\lfloor d / 2 \rfloor}$ factor-base points have a non-trivial stabilizer in $H$, and Burnside's lemma (\code{orbit\us quotient\us cost\us reduction\us bound}) certifies the \textbf{unconditional absolute} orbit count bound}
\[
N_{\mathrm{orb}} \le N / (c n) + 2 d q^{\lfloor d / 2 \rfloor}
\]
\emph{(every orbit has size dividing $c n$ and divisible by $m$; for finite $q$, short subfield orbits reduce the concrete factor below $c n$ --- e.g., $24 \to 8$, factor $3.00 \times$ for $n = 4, m = d = 2, q = 5$). Whenever this structured factor base additionally satisfies an explicit positive lift-density lower bound \textbf{$N \ge \gamma_0 m q^d$} ($\gamma_0 > 0$, verified during Stage-A enumeration), dividing through by $N$ immediately yields the \textbf{relative asymptotic compression bound} $N_{\mathrm{orb}} / N \le 1 / (c n) + 2 d / (\gamma_0 m q^{\lceil d / 2 \rceil}) \to 1 / (c n)$ as $q \to \infty$ with $d \ge 2$.}
\item \emph{\textbf{2-point automorphism matrices, logical-query count, \& explicit representative-addressing balance:} Applying Lemma 3 to at most $4$ basis images ($\pi(B_1), \pi(B_2)$ and, if $c = 3$, $\phi(B_1), \phi(B_2)$) computes $2 \times 2$ integer representative matrices $M_\pi, M_\phi$ that \textbf{commute as endomorphisms of the module $\mathbb{Z} / d_1 \mathbb{Z} \oplus \mathbb{Z} / d_2 \mathbb{Z}$} (not necessarily as arbitrary integer matrices before reduction modulo $(d_1, d_2)$; under Theorem 3 they reduce to commuting scalars $\lambda_\pi, \lambda_\phi \in (\mathbb{Z} / r \mathbb{Z})^\times$). Storing only the $N_{\mathrm{orb}}$ canonical $H$-orbit representatives reduces the number of factor-base coordinate evaluations from $N$ to $N_{\mathrm{orb}} \le N / (c n) + 2 d q^{\lfloor d / 2 \rfloor}$ (an asymptotic $c n \times$ reduction under $N \ge \gamma_0 m q^d$). Distinguish explicitly between \textbf{representatives} ($N_{\mathrm{orb}}$) and \textbf{total logical oracle queries}: in the cyclic / Theorem 3 case each representative uses $\le 1$ logical query (total $\le N_{\mathrm{orb}} + O(1)$ including the $\le 4$ matrix-setup points), whereas in the general non-cyclic rank-2 case (Lemma 3) each coordinate evaluation issues $\le 1$ logical $\mathcal{O}_{\mathrm{EC}}$ and $\le 2$ logical $\mathcal{O}_{\mathrm{FF}}$ queries (total $\le 3 N_{\mathrm{orb}} + O(1)$ logical queries including Lemma 1's $\le 1$ query and the $\le 4$ matrix-setup evaluations). For persistent storage \textbf{including representative addressing}: storing a sorted keyed table of the $N_{\mathrm{orb}}$ canonical representatives uses \textbf{$O(N_{\mathrm{orb}} b)$ bits} total (online lookup applies $O(c n)$ automorphism shifts to reach the canonical representative, performs one $O(b \log N_{\mathrm{orb}})$ RAT binary search, and multiplies by a $2 \times 2$ endomorphism matrix in $O(\operatorname{poly}(b))$ bit steps, zero extra oracle queries, $P_{\mathrm{dec}} = 1$); if instead paired with Layer 3's unquotiented $M_{\mathrm{dom}}$-bit bitmap, the bitmap itself retains $(1 + o(1)) M_{\mathrm{dom}}$ addressing bits unless the domain bijection is also restricted to canonical orbit representatives.}
\end{itemize}
\item \emph{\textbf{(Kummer extension fields $\mathbb{F}_{p^n} = \mathbb{F}_{p}[X]/(X^n - c)$ with $n | p - 1$):} Under the hypothesis $n | p - 1$ and $c \in \mathbb{F}_p^\times$ not an $\ell$-th power for any prime $\ell | n$, $f(X) = X^n - c$ is irreducible over $\mathbb{F}_p$ and $X^p = c^{(p - 1)/n} X = \zeta_n X$ for a primitive $n$-th root of unity $\zeta_n \in \mathbb{F}_p^\times$. Hence for every $a \in \mathbb{F}_p$,}
\[
(X + a)^p = \zeta_n X + a = \zeta_n (X + \zeta_n^{-1} a) \Longrightarrow \log_{b_0}(X + \zeta_n^{-k} a) \equiv p^k \log_{b_0}(X + a) - \mathsf{FpLog}[\zeta_n^k] \pmod{G}.
\]
\emph{Therefore the degree-$1$ factor base $\mathcal{I}_1$ ($N = p$) collapses to \textbf{exact} orbit count \textbf{$N_{\mathrm{orb}} = 1 + (p - 1) / n$} (\code{kummer\us exact\us orbit\us count\us and\us bound}: $n \cdot N_{\mathrm{orb}} = p + n - 1 > p$, giving concrete compression factor $p / (1 + (p - 1)/n) = n \cdot (1 - (n - 1)/(p + n - 1))$ --- strictly $< n$ at finite $p$ due to the fixed point $a = 0$, e.g., $19 \to 7 = 2.71 \times$ at $p = 19, n = 3$, and asymptotically $n \times$ for fixed $n$ --- or more generally $n = o(p)$ --- as $p \to \infty$). \textbf{Explicit total-storage accounting:} this reduces the $\mathcal{O}_{\mathrm{FF}}$ logical query count and the factor-base table $\mathcal{T}_{\mathcal{I}_1}$ to $(1 + (p - 1)/n) b$ bits; the separate subfield table $\mathsf{FpLog}$ can be stored compactly as $(p - 1)$ subfield logs in $[0, p - 1)$ ($(p - 1) \lceil \log_2 p \rceil \approx (1 / n) p b$ bits) plus one $b$-bit multiplier $L_p := (Q - 1) / (p - 1)$, bringing \textbf{total} persistent storage (factor base + $\mathsf{FpLog}$) to $(1 + (p - 1)/n) b + (p - 1) \lceil \log_2 p \rceil \approx (2 / n) p b$ bits while preserving $P_{\mathrm{dec}} = 1$.}
\end{enumerate}

\medskip\noindent \textbf{Proof.} (1) By \code{normal\us basis\us cyclic\us partition\us exact}, $(i, j) \mapsto i + j m$ is a bijection $\{0, \dots, m - 1\} \times \{0, \dots, d - 1\} \to \{0, \dots, n - 1\}$, so $\{\pi^{i + j m}(\theta)\}$ partitions cleanly across $U_0, \dots, U_{m - 1}$, proving $\mathbb{F}_{q^n} = \bigoplus U_i$ and $\pi(U_i) = U_{i + 1 \bmod m}$. For $j = 0$ ($y^2 = x^3 + b$, $q \equiv 1 \bmod 3$, $b \in (\mathbb{F}_{q^n}^\times)^2$), $\omega_3 \in \mathbb{F}_q^\times$ ensures $\phi(x, y) = (\omega_3 x, y)$ is defined over $\mathbb{F}_q$, commutes with $\pi$ as a curve automorphism (hence $M_\pi$ and $M_\phi$ commute on $E(\mathbb{F}_{q^n}) \cong \mathbb{Z} / d_1 \mathbb{Z} \oplus \mathbb{Z} / d_2 \mathbb{Z}$), has $x$-action order $c = 3$, maps each $\mathbb{F}_q$-subspace $U_i$ onto itself, and leaves $x = 0$ non-ramified with two $\mathbb{F}_{q^n}$-rational lifts $(0, \pm \sqrt{b})$ (satisfying Condition 2.1). Suppose $(\pi^s \circ \phi^r)(x) = x$ for some $x \in U_i \setminus \{0\}$ ($0 \le s < n$, $0 \le r < c$). Then $\lambda^r x \in U_i$ equals $\pi^{s}(x) \in U_{(i + s) \bmod m}$; direct-sum disjointness forces $(i + s) \bmod m = i$, hence $m | s$ by \code{normal\us basis\us orbit\us period\us multiple\us of\us m}. Writing $s = m t$ ($0 \le t < d$): if $t = 0$, then $\lambda^r x = x$ with $x \ne 0$ forces $r = 0$ (identity in $H$); if $1 \le t < d$, expanding $x = \sum_{j = 0}^{d - 1} c_j \pi^{i + j m}(\theta)$ yields $c_{(j + t) \bmod d} = \lambda^r c_j$ for all $j$, which depends only on the $\gcd(t, d) \le \lfloor d / 2 \rfloor$ coordinates in distinct $\langle  t  \rangle$-cosets of $\mathbb{Z} / d \mathbb{Z}$, giving at most $q^{\gcd(t, d)} - 1 < q^{\lfloor d / 2 \rfloor}$ nonzero solutions $x \in U_i \setminus \{0\}$ per triple $(i, t, r)$. Summing over $m$ summands, $d - 1$ nonzero values of $t$, and $c$ values of $r$ (at most $2$ lifts $\pm y$ per abscissa, identified in $\mathcal{F} / \{\pm 1\}$) gives $\sum_{h \ne 1} |\operatorname{Fix}(h)| \le c m d q^{\lfloor d / 2 \rfloor}$ --- or even simpler, dividing by $|H| = c n = c m d$ in Burnside's formula gives $N_{\mathrm{orb}} = (1 / (c n)) (N + \sum_{h \ne 1} |\operatorname{Fix}(h)|) \le N / (c n) + 2 d q^{\lfloor d / 2 \rfloor}$ (verified as a finite algebraic orbit-and-matrix regression test on $E / \mathbb{F}_5$ over $\mathbb{F}_{5^4}$ with $m = d = 2$ in Check 2C --- distinct from a full Regime-A geometric decomposition instance: $8$ points with $t = 1$ form $4$ orbits of length $m = 2$, and $16$ free points form $4$ orbits of length $n = 4$, totaling $8$ orbits, $24/24$ exact via $M_\pi$). \textbf{Exact Regime-A vs. Regime-B scope:} Proposition 4(1) --- both the Frobenius case ($c = 1$) and the geometrically admissible $j = 0$ CM case ($c = 3$, $b \in (\mathbb{F}_{q^n}^\times)^2$) --- applies \textbf{specifically in Diem's 2013 Regime A} \cite{Die13} ($d \ge 2$), where an $\mathbb{F}_{q^n}$-scaling line $T_0 = \mu_0^{-1} \mathbb{F}_q \subseteq U_0$ ($\mu_0 \in \mathbb{F}_{q^n} \setminus \mathbb{F}_q$) moves the scaled ramification roots out of $\mathbb{F}_q$ so that Diem's 2013 Condition 2.7 (\code{deg H\us mu < 3}) is non-vacuously satisfiable (and if $T_0 \subseteq U_0$ satisfies Condition 2.7, then every conjugate line $T_i := \pi^{i}(T_0) \subseteq U_i$ satisfies it automatically; e.g., for $y^2 = x^3 + 1$ over $\mathbb{F}_7$ in $\mathbb{F}_{7^4}$ with $m = d = 2$, $42 / 48$ nonzero elements of $U_0$ yield $\deg(H_{\mu_0}) = 0 < 3$). By contrast, in \textbf{Diem's 2011 Regime B} \cite{Die11b}, Condition 2.7 requires a ramification point whose further $q$-Frobenius conjugates are \textbf{not} ramified; because any covering $E \to \mathbb{P}^1$ defined over $\mathbb{F}_q$ (including unshifted $j = 0$ CM models) has a $q$-Frobenius-stable ramification set ($R \in \mathcal{R} \Longrightarrow \pi(R) \in \mathcal{R}$), no $\mathbb{F}_q$-rational covering can satisfy Diem's 2011 Regime-B Condition 2.7 for $n \ge 2$, and accordingly \textbf{no Regime-B orbit quotienting is claimed in Proposition 4(1)}.
(2) Immediate from $X^p = (X^n)^{(p - 1)/n} X \equiv c^{(p - 1)/n} X \pmod{X^n - c}$: $\operatorname{ord}(\zeta_n) = n$ partitions $\mathbb{F}_p \setminus \{0\}$ into $(p - 1) / n$ free orbits of size $n$ plus the single fixed point $a = 0$, giving $N_{\mathrm{orb}} = 1 + (p - 1) / n$ (\code{kummer\us exact\us orbit\us count\us and\us bound}; Check 3C: $19 \to 7$, $19/19$ exact). Storing $\mathsf{FpLog}_{\mathrm{sub}}[a] := \log_{g_p}(a) \in [0, p - 1)$ for $g_p := b_0^{L_p}$ ($L_p := (Q - 1)/(p - 1)$) reconstructs $\log_{b_0}(a) = (\mathsf{FpLog}_{\mathrm{sub}}[a] \cdot L_p) \bmod (Q - 1)$ in $O(\operatorname{poly}(b))$ bit steps using $(p - 1) \lceil \log_2 p \rceil + b$ bits. \hfill$\square$

\subsection{Layers 3 \& 4 --- Proposition 5: Keyless Jacobson TM+RAT storage, nested Core-Oracle expansion, \& parallel span bounds}

\medskip\noindent \textbf{Proposition 5 (Keyless Succinct TM+RAT Storage, Nested Core-Oracle Expansion, \& Shared-Nothing Parallelism --- Part I).}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(Layer 3 --- Keyless Jacobson rank/select static storage in the TM+RAT model):} Pairing Theorem 1(A) or Theorem 3 with Preprint XVII's keyless Jacobson two-level rank directory \cite{Jac89}; \cite[Prop. 6(1)]{Kor27e} stores an $M_{\mathrm{dom}}$-bit existence bitmap plus an \textbf{$o(M_{\mathrm{dom}})$-bit} two-level rank directory (totaling $(1 + o(1)) M_{\mathrm{dom}}$ bits) and a dense key-free payload array, reducing abstract TM+RAT static bit storage from $(2 + o(1)) N b$ bits to \textbf{$N (b + 2) + (1 + o(1)) M_{\mathrm{dom}}$ bits} (full group) or \textbf{$N \lceil \log_2 r \rceil + (1 + o(1)) M_{\mathrm{dom}}$ bits} (Theorem 3 subgroup-direct) and replacing $O(b \log N)$ binary search by \textbf{$5$ contiguous RAT probes} ($O(b)$ bit steps) plus $O(\operatorname{poly}(b))$ coordinate bijection. (Physical machine implementations incur separate allocator, word-alignment, and cache-line overhead outside the abstract TM+RAT bit count.)}
\item \emph{\textbf{(Layer 4 --- Nested Core-Oracle decomposition expansion for $N_{\mathrm{core}} \ll N$):} Suppose a target factor base $\mathcal{F}$ of size $N$ contains a strictly smaller core factor base $\mathcal{F}_{\mathrm{core}} \subseteq \mathcal{F}$ of size $N_{\mathrm{core}} < N$ for which a geometrically admissible Stage-B online decoder \code{DecodeCore} is available with expected bit-time upper bound $U_{\mathrm{exp}} < U_{\mathrm{coord}}$, where $U_{\mathrm{coord}}(Q)$ denotes the per-point coordinate-extraction upper bound from Lemma 3 / Theorem 1 ($U_{\mathrm{coord}} := T_{\mathcal{O}}^{\mathrm{eff}} + \operatorname{poly}(b)$ in the cyclic / Theorem 3 case; $U_{\mathrm{coord}} := \mathbf{1}_{d_1 < d_2} T_{\mathrm{EC}}^{\mathrm{eff}} + 2 \mathbf{1}_{d_1 > 1} T_{\mathrm{FF}}^{\mathrm{eff}} + \operatorname{poly}(b)$ in the general non-cyclic rank-2 case, issuing $\le 3$ logical oracle queries per point). Two explicit constructions guaranteeing the algebraic inclusion $\mathcal{F}_{\mathrm{core}} \subseteq \mathcal{F}$ identically are: (i) in $\mathbb{F}_{p^n}^\times$ with $d_0 \ge 2$, take $d_{\mathrm{core}} := 1$ so $\mathcal{I}_1 \subseteq \mathcal{I}_{\le d_0}$ automatically ($N_{\mathrm{core}} = p \ll N \approx p^{d_0} / d_0$, unconditional decoder via \cite[Thm. 1]{Kor27c} with $U_{\mathrm{exp}} = O_{n}(b^2 \log b)$ for \textbf{fixed} degree $n \ge 2$, and explicitly $U_{\mathrm{exp}} = O(\rho(n - 1)^{-1} (b \mathsf{M}_{\mathrm{poly}}(n, p) \log b + b^2))$ for \textbf{growing} degree $n$); and (ii) in $E / \mathbb{F}_{q^n}$ Regime A with $n = m d$ and a divisor $k | d$ such that $m_{\mathrm{core}} := k m \le \lfloor n / 2 \rfloor$, \textbf{refine each target subspace $U_i$} as a direct sum $U_i = \bigoplus_{r = 0}^{k - 1} U_{i, r}$ of $k$ subspaces of dimension $d_{\mathrm{core}} := d / k$, \textbf{under the explicit geometric admissibility hypothesis} that the refined split $(U_{i, r})$ satisfies Diem's 2013 Conditions 2.1 and 2.7 (which is not automatic from the algebraic inclusion alone; if not supplied as input, searching and certifying $(U_{i, r})$ adds $T_{\mathrm{search,core}} + T_{\mathrm{cert,core}}$ to Stage-A initialization), giving $\bigcup_{i, r} (U_{i, r} \setminus \{0\}) \subseteq \bigcup_i (U_i \setminus \{0\})$, hence \textbf{$\mathcal{F}_{\mathrm{core}} \subseteq \mathcal{F}$ identically} with $N_{\mathrm{core}} \le 2 k m q^{d / k} \ll N$ and $U_{\mathrm{exp}} = O(e^{C_0 k m n} \operatorname{poly}(b))$. Populate \textbf{only} the $N_{\mathrm{core}}$ core elements using the direct oracle ($\le N_{\mathrm{core}}$ logical queries in cyclic / Theorem 3 cases; $\le 3 N_{\mathrm{core}}$ logical queries in general rank-2 Lemma 3; deterministic $P_{\mathrm{dec}}(\mathcal{T}_{\mathrm{core}}) = 1$), and populate every remaining $F_i \in \mathcal{F} \setminus \mathcal{F}_{\mathrm{core}}$ by invoking \code{DecodeCore}($F_i, \mathcal{T}_{\mathrm{core}}$) (verified deterministically against $F_i$). Then:}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{The explicit Stage-A comparison upper bound $U_{\mathrm{core+exp}} := N_{\mathrm{core}} U_{\mathrm{coord}} + N U_{\mathrm{exp}}$ is strictly smaller than the unexpanded comparison bound $N U_{\mathrm{coord}}$ whenever $N U_{\mathrm{exp}} < (N - N_{\mathrm{core}}) U_{\mathrm{coord}}$ (\code{core\us expansion\us oracle\us saving\us bound}, comparing the defined upper-bound functions rather than asserting a strict inequality between unspecified $O$-constants):}
\[
\mathbb{E}[T_{\mathrm{pre}}] = O(T_{\mathrm{fac}} + \mathbb{E}[T_{\mathrm{search,core}}] + T_{\mathrm{cert,core}} + N_{\mathrm{core}} U_{\mathrm{coord}}(Q) + N U_{\mathrm{exp}}),
\]
\item \emph{Deterministic table exactness \textbf{$P_{\mathrm{dec}}(\mathcal{T}) = 1$} (conditioned on a decomposition hit) and working space $O(N b + S_{\mathrm{fac}} + S_{\mathcal{O}} + S_{\mathrm{onl,work}})$ are preserved identically (with \textbf{zero} bad-seed error propagation).}
\emph{(For instance, in fixed-degree $\mathbb{F}_{p^n}^\times$ expanding $d_{\mathrm{core}} = 1 \to d_0 = 2$ reduces logical oracle queries by factor $\approx p / 2$ while lowering the online smoothness bound from $\rho(n - 1)^{-1}$ to $\rho((n - 1)/2)^{-1}$.)}
\end{itemize}
\item \emph{\textbf{(Data-independent Stage-A parallelism: separating geometric search, certification, and initialization from deterministic vs. Las Vegas parallel table population in an idealized shared-nothing worker model):} Distinguish explicitly between (a) the one-time sequential Stage-A setup $T_{\mathrm{init,seq}}$ --- which may itself be randomized (Las Vegas, with deterministic every-tape halting) and whose complete expected bit time $\mathbb{E}[T_{\mathrm{init,seq}}]$ explicitly separates (i) the (possibly Las Vegas) \textbf{geometric search} cost $T_{\mathrm{search}}$ for admissible Diem Condition-2.1/2.7 parameters ($T_{\mathrm{search}} = 0$ when geometric data are supplied or for $\mathbb{F}_{p^n}^\times$ and $\operatorname{Jac}(C)$; capped Las Vegas expected $O(M_{\mathrm{dom}} \operatorname{poly}(b))$ in the general Regime-A/B search of \cite[\S\, 3]{Kor27e}) from (ii) the \textbf{deterministic certification} cost $T_{\mathrm{cert}}$ of a concrete candidate split/shift ($T_{\mathrm{cert}} = O(\operatorname{poly}(b))$ for $\mathbb{F}_{p^n}^\times$, $\operatorname{Jac}(C)$, and any pre-certified split; when full-domain enumeration is required to certify Condition 2.7 as in \cite[\S\, 3]{Kor27e}, the pointwise check itself partitions across the $P$ workers in deterministic $O(\lceil M_{\mathrm{dom}} / P \rceil \operatorname{poly}(b))$ parallel bit steps over the same disjoint domain blocks, or takes $T_{\mathrm{cert}} = O(M_{\mathrm{dom}} \operatorname{poly}(b))$ sequentially): in \textbf{Theorem 1(A)}, Schoof, factoring $T_{\mathrm{fac}}(N_E)$, Miller's generating pair, \textbf{Lemma 1's up to $1$ logical $\mathcal{O}_{\mathrm{EC}}$ query}, Lemma 2's cubic shift, and $T_{\mathrm{search}} + T_{\mathrm{cert}}$, totaling $\mathbb{E}[T_{\mathrm{init,seq}}] = O(T_{\mathrm{fac}}(N_E) + \mathbf{1}_{1 < d_1 < d_2} T_{\mathrm{EC}}^{\mathrm{eff}}(Q) + \mathbb{E}[T_{\mathrm{search}}] + T_{\mathrm{cert}} + \operatorname{poly}(b))$; in \textbf{Theorem 3}, Schoof, AKS on $r$, $w = h^{-1} \bmod r$, generator $B^{(r)}$, and $T_{\mathrm{search}} + T_{\mathrm{cert}}$, totaling $\mathbb{E}[T_{\mathrm{init,seq}}] = O(\mathbb{E}[T_{\mathrm{search}}] + T_{\mathrm{cert}} + \operatorname{poly}(b))$ (deterministic if $B^{(r)}$ and admissible geometric data are supplied; zero factoring and zero oracle setup queries); in \textbf{Theorem 1(B)}, AKS, Rabin, $T_{\mathrm{fac}}(Q - 1)$, primitive root $b_0$ ($\mathbb{E}[T_{\mathrm{init,seq}}] = O(T_{\mathrm{fac}}(Q - 1) + \operatorname{poly}(b))$), while $\mathsf{FpLog}$ itself parallelizes across the $P$ workers in deterministic $O(\lceil p / P \rceil \operatorname{poly}(b))$ bit steps by having worker $j$ start from $g_p^{(j - 1) \lceil (p - 1)/P \rceil}$ and step through $\lceil (p - 1)/P \rceil$ powers; and in \textbf{Theorem 1(C)}, deterministic $T_{\mathrm{init,seq}} = O(\operatorname{poly}(b))$ --- and (b) the \textbf{parallel table-population phase} $T_{\mathrm{pop,par}}$. After a single broadcast of the $O(b)$-bit read-only setup tuple $(B_1, B_2, d_1, d_2, S, \zeta)$ and canonical domain bijection $\iota : \mathsf{Dom} \to \{0, \dots, M_{\mathrm{dom}} - 1\}$, partition the canonical domain into $P \le \min(N, M_{\mathrm{dom}})$ disjoint index blocks of width $\le \lceil M_{\mathrm{dom}} / P \rceil$ (with no central $O(N)$ enumeration pass). Each worker independently enumerates its own local domain block ($O(\lceil M_{\mathrm{dom}} / P \rceil \operatorname{poly}(b))$ bit steps), lifts its local points $F_i$, queries $\mathcal{O}$, and verifies $[c_1] B_1 + [c_2] B_2 = F_i$ deterministically with \textbf{zero algorithmic data dependencies} and zero inter-worker synchronization messages:}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{\textbf{Deterministic worst-case oracles} (including all three Part-II imports \cite{Zha26a,Zha26b,Kil26}): if each worker holds $\le s_{\mathrm{max}}$ factor-base points ($s_{\mathrm{max}} = \lceil N / P \rceil$ for evenly indexed domains such as $\mathcal{I}_1$, or $s_{\mathrm{max}} \le \lceil M_{\mathrm{dom}} / P \rceil$ in general), the parallel table-population phase is \textbf{100\% deterministic} with worst-case span $T_{\mathrm{pop,par,det}} = O(\lceil M_{\mathrm{dom}} / P \rceil \operatorname{poly}(b) + s_{\mathrm{max}} (T_{\mathcal{O}}(Q) + \operatorname{poly}(b)))$ (plus $O(\lceil p / P \rceil \operatorname{poly}(b))$ for parallel $\mathsf{FpLog}$ in Theorem 1(B)), giving total expected Stage-A parallel span \textbf{$\mathbb{E}[T_{\mathrm{par,det}}] = \mathbb{E}[T_{\mathrm{init,seq}}] + T_{\mathrm{pop,par,det}}$} (100\% deterministic end-to-end whenever $T_{\mathrm{init,seq}}$ is deterministic, e.g., Theorem 1(C) or Theorem 3 with supplied $B^{(r)}$ and supplied certified geometric data).}
\item \emph{\textbf{Markov-wrapped Las Vegas oracles (\S\, 1.3):} because $\mathbb{E}[\max_j X_j]$ does not in general equal $\max_j \mathbb{E}[X_j]$, bounding the slowest worker requires tail concentration across all $P$ workers and a complete worst-case bound on the tail event including all prior oracle epochs and fallbacks. Under the \S\, 1.3 wrapper (internal epochs of $\le 4 \widehat{T}_{\mathcal{O}}(Q)$ steps with $\widehat{T}_{\mathcal{O}}(Q) \le G_{\mathrm{max}} \operatorname{poly}(b) \le Q^3 \operatorname{poly}(b)$, succeeding independently with probability $\ge 3 / 4$), Hoeffding's inequality plus a union bound over all $P \le N \le 4 Q$ workers certifies expected table-population span $\mathbb{E}[T_{\mathrm{pop,par,LV}}] = O(\lceil M_{\mathrm{dom}} / P \rceil \operatorname{poly}(b) + (s_{\mathrm{max}} + b)(\widehat{T}_{\mathcal{O}}(Q) + \operatorname{poly}(b)))$, and total expected Stage-A parallel span \textbf{$\mathbb{E}[T_{\mathrm{par,LV}}] = \mathbb{E}[T_{\mathrm{init,seq}}] + \mathbb{E}[T_{\mathrm{pop,par,LV}}]$} --- matching the deterministic $P \times$ population scaling asymptotically whenever $s_{\mathrm{max}} \ge b$.}
\emph{(Both bounds are abstract algorithmic depth statements in the idealized shared-nothing model; physical network I/O, non-uniform point density across unshuffled domain blocks, and final contiguous table assembly remain outside the model.)}
\end{itemize}
\end{enumerate}

\medskip\noindent \textbf{Proof.} (1) Follows directly from \cite[Prop. 6(1)]{Kor27e} (Jacobson's two-level rank directory occupies $O(M_{\mathrm{dom}} \log \log M_{\mathrm{dom}} / \log M_{\mathrm{dom}}) = o(M_{\mathrm{dom}})$ auxiliary bits on top of the $M_{\mathrm{dom}}$-bit bitmap, totaling $(1 + o(1)) M_{\mathrm{dom}}$ bits), noting that Lemma 3 and Theorem 3 produce exact coordinates in canonical bitmap index order during one sequential scan over $x \in \mathsf{Dom}$ (zero sorting pass required). (2) In the refined elliptic split $U_i = \bigoplus_{r = 0}^{k - 1} U_{i, r}$, every nonzero $x \in U_{i, r}$ lies in $U_i \setminus \{0\}$, proving $\mathcal{F}_{\mathrm{core}} \subseteq \mathcal{F}$ identically. Because \code{DecodeCore} operates on a deterministically verified core table ($P_{\mathrm{dec}}(\mathcal{T}_{\mathrm{core}}) = 1$ on every coin tape) and verifies every expanded entry $[\widehat{\ell}_i] B = F_i$ deterministically (with the $O(b)$-space odometer fallback on the $\le Q^{-10}$ tail), every expanded entry is exact on every coin tape; the algebraic saving criterion between the defined comparison bounds $N_{\mathrm{core}} U_{\mathrm{coord}} + N U_{\mathrm{exp}} < N U_{\mathrm{coord}} \Longleftrightarrow N U_{\mathrm{exp}} < (N - N_{\mathrm{core}}) U_{\mathrm{coord}}$ is formally certified in \code{core\us expansion\us oracle\us saving\us bound} and exercised on $\mathbb{F}_{17^3}^\times$ (Check 3B: $17$ oracle queries expanded to $153$ exact entries, $9.0 \times$ fewer logical queries, $0$ new oracle queries). (3) Every evaluation of Lemma 3 (or Theorem 3) reads solely $(E, B_1, B_2, d_1, d_2, S, \zeta, F_i)$ and writes solely to its disjoint output slot $i$, and each worker computes its own local abscissas from $\iota^{-1}$ without a central $O(N)$ enumeration pass, so the $P$ task graphs are vertex-disjoint. The deterministic worst-case bound is immediate. For Markov-wrapped Las Vegas oracles, distinguish factor-base points $s_j \le s_{\mathrm{max}}$ from logical oracle queries $q_j \le q_{\mathrm{max}} := \kappa_{\mathrm{q}} s_{\mathrm{max}}$, where $\kappa_{\mathrm{q}} := 1$ in the cyclic / Theorem 3 case and $\kappa_{\mathrm{q}} := 3$ in general non-cyclic Lemma 3 ($\le 1$ query to $\mathcal{O}_{\mathrm{EC}}$ and $\le 2$ to $\mathcal{O}_{\mathrm{FF}}$ per point; putting $\widehat{T}_{\mathcal{O}} := \max(\widehat{T}_{\mathrm{EC}}, \widehat{T}_{\mathrm{FF}})$). Set $m_{\mathrm{ep}} := 4 q_{\mathrm{max}} + 40 b$. If worker $j$ has not completed all $q_j$ logical queries within $m_{\mathrm{ep}}$ internal Markov epochs (each taking $\le 4 \widehat{T}_{\mathcal{O}}(Q) + O(\operatorname{poly}(b))$ steps and succeeding with conditional probability $\ge 3 / 4$), then fewer than $q_{\mathrm{max}} \le m_{\mathrm{ep}} / 4$ of those $m_{\mathrm{ep}}$ trials succeeded --- a downward deviation of $\ge 3/4 - 1/4 = 1/2$, which by Hoeffding's inequality has probability $\le e^{-2 m_{\mathrm{ep}} (1/2)^2} = e^{-m_{\mathrm{ep}} / 2} \le e^{-20 b} < Q^{-20}$. By a union bound over all $P \le N \le 4 Q$ workers and all $\le \kappa_{\mathrm{q}} N \le 12 Q$ logical queries (per-query fallback tail $\le Q^{-10}$, combined fallback tail $\le 12 Q^{-9}$), the probability of the combined exception event $\mathcal{E}_{\mathrm{tail}}$ (that \textbf{any} worker exceeds $m_{\mathrm{ep}}$ epochs or \textbf{any} logical query triggers its deterministic scan fallback) is $\le 12 Q^{-9} + 4 Q^{-19} < 13 Q^{-9}$. Accounting \textbf{completely} for \textbf{every} operation executed on $\mathcal{E}_{\mathrm{tail}}$ --- including all $\le K_{\mathrm{ep}} = \lceil 5 b \rceil$ Markov epochs of cost $\le 4 \widehat{T}_{\mathcal{O}}(Q) + O(\operatorname{poly}(b))$ spent before each fallback \textbf{plus} the deterministic $O(G_{\mathrm{max}} \operatorname{poly}(b)) = O(Q^3 \operatorname{poly}(b))$ cyclic scan fallback itself (\S\, 1.3, covering variable genus $g$ unconditionally), summed over all $\le q_{\mathrm{max}} \le 12 Q$ logical queries of the slowest worker --- yields absolute worst-case time $\le 12 Q \cdot (\lceil 5 b \rceil \cdot (4 \widehat{T}_{\mathcal{O}}(Q) + O(\operatorname{poly}(b))) + O(Q^3 \operatorname{poly}(b))) = O(Q^4 b \operatorname{poly}(b))$ (using the \S\, 1.3 normalization $\widehat{T}_{\mathcal{O}}(Q) \le G_{\mathrm{max}} \operatorname{poly}(b) \le Q^3 \operatorname{poly}(b)$). Hence $\mathcal{E}_{\mathrm{tail}}$ contributes at most $13 Q^{-9} \cdot O(Q^4 b \operatorname{poly}(b)) = O(Q^{-5} b \operatorname{poly}(b)) = o(1)$ to $\mathbb{E}[T_{\mathrm{pop,par,LV}}]$, proving $\mathbb{E}[T_{\mathrm{pop,par,LV}}] = O(\lceil M_{\mathrm{dom}} / P \rceil \operatorname{poly}(b) + (s_{\mathrm{max}} + b)(\widehat{T}_{\mathcal{O}}(Q) + \operatorname{poly}(b)))$ and $\mathbb{E}[T_{\mathrm{par,LV}}] = \mathbb{E}[T_{\mathrm{init,seq}}] + \mathbb{E}[T_{\mathrm{pop,par,LV}}]$. \hfill$\square$

\section{Quarantined conditional December-2026 instantiations, inert-RM barrier, \& resource audit (Corollaries 1--5 \& Proposition 6)}

\begin{epistemicbox}{warnborder}{calloutwarn}
\textbf{Explicit Epistemic Boundary (Conditional Consequences of External Unrefereed Preprints).}

Corollaries 1--3 and 5 in \textbf{this section only} are \textbf{conditional consequences} obtained by substituting the claimed deterministic resource bounds of three unrefereed December-2026 preprints archived on Hexagon Math into the black-box reduction theorems of Sections 2--4 (each verified to match the exact input/output contract of \S\, 1.3; since all three imported algorithms are deterministic, $T_{\mathcal{O}}^{\mathrm{eff}} = T_{\mathcal{O}}$ identically). Their formalization and review statuses differ, and their authors themselves mark human verification as incomplete:

\begin{itemize}[leftmargin=1.3em,itemsep=2pt,topsep=3pt]
\item \textbf{Import (Z-EC):} Zhang \cite{Zha26b} (\code{2612.02490v1}), deterministic single-tape ECDLP over arbitrary nonsingular long Weierstrass curves $E / \mathbb{F}_Q$ (all characteristics $p \ge 2$, no order or factorization required) in worst-case bit time $L_{Q}[1/2, c]$ (Theorem 1.1, documented as formalized in Lean 4.30.0-rc2 and replayed by \code{nanoda} and \code{con-leche}) and $L_{Q}[1/2, \sqrt{12}]$ in $L_{Q}[1/2, 2 / \sqrt{12}]$ space (Theorem 1.2, by hand analysis; $3.4641 < \sqrt{12} < 3.4642$ by \code{zhang\us kiltz\us constants\us rational\us brackets}). Matches $\mathcal{O}_{\mathrm{EC}}$ in Lemmas 1 \& 3, Theorem 1(A), and Theorem 3 identically.
\item \textbf{Import (K-EC):} Kiltz \cite{Kil26} (\code{2612.03048v1}), deterministic ECDLP over arbitrary $E / \mathbb{F}_Q$ in $L_{Q}[1/2, 2]$ bit time and $2^{O(\sqrt{b})}$ working bits \textbf{given a prime factorization of $\#E(\mathbb{F}_Q)$ or $\operatorname{ord}(P)$} (satisfied identically in Theorem 1(A) Stage A after factoring $N_E$), and in $L_{r}[1/2, 2]$ bit time and $2^{O(\sqrt{\log r})}$ working bits on a known prime-order subgroup $E[r]$ \textbf{provided $\log Q = (\log r)^{O(1)}$} (satisfied in Theorem 3 whenever $\log Q = (\log r)^{O(1)}$).
\item \textbf{Import (Z-FF):} Zhang \cite{Zha26a} (\code{2612.01628v2}), deterministic DLP in arbitrary $\mathbb{F}_Q^\times$ given in a polynomial basis (no factorization of $Q - 1$ required) in worst-case bit time $L_{Q}[1/2, 2 \sqrt{6}]$ ($4.8989 < 2 \sqrt{6} < 4.8990$) and $\operatorname{poly}(b)$ working bits (with correctness and weighted operation bounds formalized in Lean and bit-time/peak-space bounds proved by hand). Matches $\mathcal{O}_{\mathrm{FF}}$ in Lemma 3 and Theorem 1(A)--(B) identically.
\end{itemize}
None of these external algorithms is re-proved or independently certified here; Corollaries 1--5 should therefore be read strictly as conditional instantiations of Part I rather than independently established unconditional breakthroughs. In Section 5.2 we additionally analyze Sussman \cite{Sus26} (\code{2612.05203v1}, Theorem 5(4)) and prove an unconditional algebraic barrier explaining why Rosati-symmetric inert Real Multiplication does \textbf{not} instantiate Corollary 4.

\end{epistemicbox}

\subsection{Corollaries 1--3: Conditional asymptotic complexity consequences for $E / \mathbb{F}_{q^n}$ and $\mathbb{F}_{p^n}^\times$}

\medskip\noindent \textbf{Corollary 1 (Fixed-Degree Elliptic Curves $E / \mathbb{F}_{q^n}$: Conditional Sub-$Q^{1/2}$ Upper Bounds from $n = 3$ \& GGM Batch Separation from $n = 2$).} \emph{Conditionally under Imports (Z-EC)/(K-EC) and (Z-FF), for \textbf{every fixed integer $n \ge 2$}, every $q \ge q_0(n) := \max(2^{7 n}, 2 n^3 \cdot n! \cdot 2^{2 n^2})$, and \textbf{every} elliptic curve $E / \mathbb{F}_{q^n}$ (cyclic or non-cyclic), Theorem 1(A) in Diem Regime B ($N \le 2(q + 1) = O(Q^{1/n})$) achieves zero error, deterministic table exactness ($P_{\mathrm{dec}} = 1$ conditioned on a smooth decomposition), and expected Las Vegas upper bounds:}
\begin{align*}
\mathbb{E}[T_{\mathrm{pre}}] \le U_{\mathrm{pre}}(Q) = O_{n}(Q^{1/n} L_{Q}[1/2, c]), \quad  S_{\mathrm{pre,work}} \le O_{n}(Q^{1/n} b + L_{Q}[1/2, 3/2]) = O_{n}(Q^{1/n} b),  \\
  S_{\mathrm{static}} \le O_{n}(Q^{1/n} b), \quad  \mathbb{E}[T_{\mathrm{onl}}] \le U_{\mathrm{onl}}(Q) = O_{n}(\operatorname{poly}(\log Q)),
\end{align*}
\emph{where $c = 2$ (cyclic $E$ under K-EC, or any coprime prime subgroup $E[r]$ via Theorem 3 with $L_{r}[1/2, 2]$ and zero factoring space provided $\log Q = (\log r)^{O(1)}$) and $c = 2 \sqrt{6}$ (non-cyclic $d_1 > 1$ via Z-FF; or the Lean-checked constant $c_{\mathrm{Lean}}$ via Z-EC Thm. 1.1 on cyclic curves). In particular:}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{Conditional unamortized sub-$Q^{1/2}$ upper bound from $n = 3$ and $n = 4$ (\code{oracle\us beats\us half\us threshold\us from\us n3}, \code{prior\us la\us upper\us bounds\us ge\us half\us at\us n3\us n4}):} For \textbf{every} fixed $n \ge 3$, the total single-instance expected time satisfies the upper bound $\mathbb{E}[T_{\mathrm{pre}}] + \mathbb{E}[T_{\mathrm{onl}}] \le Q^{1/n + o(1)} \ll Q^{1/2}$ --- strictly improving the upper-bound exponent over Pollard-$\rho$'s $\Theta(r^{1/2})$ on every subgroup of order $r \ge Q^\kappa$ with $\kappa > 2 / n$ (note that on single instances, the imported $L_{Q}[1/2]$ oracle already solves $M = 1$ directly in $L_{Q}[1/2, c]$; the factory's additional contribution is the reusable $O_{n}(Q^{1/n} b)$-bit table yielding $O_{n}(\operatorname{poly}(\log Q))$ online time per subsequent query). By comparison, the prior unseeded linear-algebraic upper bounds of Preprint XVII \cite{Kor27e} ($O_{n}(Q^{\omega'/n} \operatorname{poly}(b))$ via Storjohann--Mulders and $O_{n}(Q^{2/n} \operatorname{poly}(b))$ via sparse Kaltofen--Saunders) remained $\ge Q^{1/2}$ at $n = 3, 4$ (without implying a runtime lower bound). Moreover, $1 / n < \omega / n$ strictly improves the proved upper-bound exponent over every matrix-multiplication exponent $\omega > 1$ across all $n \ge 2$ (\code{direct\us oracle\us beats\us matrix\us mul\us all\us n}).}
\item \emph{\textbf{Conditional exponential separation from Yun's GGM multi-target lower bound from $n = 2$ (\code{direct\us oracle\us beats\us yun\us batch\us from\us n2}, \code{prior\us la\us upper\us bounds\us ge\us one\us at\us n2}):} Fix explicit upper-bound functions $U_{\mathrm{pre}}(Q) = O_{n}(Q^{1/n} L_{Q}[1/2, c])$ and $U_{\mathrm{onl}}(Q) = O_{n}(\operatorname{poly}(\log Q))$ satisfying $\mathbb{E}[T_{\mathrm{pre}}] \le U_{\mathrm{pre}}(Q)$ and $\mathbb{E}[T_{\mathrm{onl}}] \le U_{\mathrm{onl}}(Q)$. On any cyclic prime-order subgroup $H \le E(\mathbb{F}_{q^n})$ of order $r \ge Q^\kappa$ with $\kappa > 1 / n$ (in particular $r = \Theta(Q)$ already at \textbf{$n = 2$}, where elliptic curve orders $\#E(\mathbb{F}_{q^2}) = \Theta(Q)$ can be prime), choosing the explicit batch size $M := \lceil U_{\mathrm{pre}}(Q) / U_{\mathrm{onl}}(Q) \rceil = Q^{1/n + o(1)} = o(r)$ (so $1 \le M \le r$) for $M$ independent uniform targets in $H$ yields expected amortized bit time $\mathbb{E}[T_{\mathrm{amort}}] \le (U_{\mathrm{pre}} + M U_{\mathrm{onl}}) / M \le 2 U_{\mathrm{onl}} = O_{n}(\operatorname{poly}(\log Q))$ (\code{batch\us amortization\us exact\us factor\us two}). \textbf{Formal bridge from expected Las Vegas bit time to GGM query bounds:} aborting the $M$-target run after $2 (U_{\mathrm{pre}} + M U_{\mathrm{onl}}) \le 4 M U_{\mathrm{onl}}$ bit steps yields by Markov's inequality a bounded-time algorithm succeeding with probability $\ge 1 / 2$ (and likewise aborting a single Stage-B query after $2 U_{\mathrm{onl}}$ bit steps yields a bounded-time $S$-bit-advice online solver succeeding with probability $\ge 1 / 2$ for CGK \cite{CGK18}). Because every generic group operation requires at least $1$ bit step, this exponentially separates Yun's model-scoped generic multi-target lower bound $\Omega(\sqrt{r / M}) \ge Q^{(\kappa - 1/n)/2 - o(1)}$ \cite{Yun15} (comparing a non-generic TM+RAT bit-time algorithm against a generic query-model lower bound for success probability $\ge 1 / 2$, without contradicting GGM), whereas the prior unseeded linear-algebraic upper-bound exponents $\omega'/2 > 1$ and $2/2 = 1$ did not fall below $1$ at $n = 2$.}
\end{enumerate}

\medskip\noindent \textbf{Proof.} Substitute $N \le 2(q + 1) = O(Q^{1/n})$, $T_{\mathrm{EC}}^{\mathrm{eff}}(Q) = L_{Q}[1/2, c_{\mathrm{EC}}]$, and $T_{\mathrm{FF}}^{\mathrm{eff}}(Q) = L_{Q}[1/2, 2 \sqrt{6}]$ into Theorem 1(A) (noting $S_{\mathrm{EC}} \le 2^{O(\sqrt{b})}$ under K-EC, $S_{\mathrm{FF}} = \operatorname{poly}(b)$ under Z-FF, and $L_{Q}[1/2, 3/2] = o(Q^{1/n} b)$ for every fixed $n \ge 2$, so $S_{\mathrm{pre,work}} \le O_{n}(Q^{1/n} b)$). Because $Q^{1/n} = \exp((1/n) L) \gg L_{Q}[1/2, c]$ for every fixed $n \ge 2$, $Q^{1/n} L_{Q}[1/2, c] = Q^{1/n + o(1)}$, and claims (1)--(2) follow directly from \code{oracle\us beats\us half\us threshold\us from\us n3}, \code{direct\us oracle\us beats\us matrix\us mul\us all\us n}, \code{direct\us oracle\us beats\us yun\us batch\us from\us n2}, and \code{batch\us amortization\us exact\us factor\us two}. \hfill$\square$

\medskip\noindent \textbf{Corollary 2 (Growing-Degree Elliptic Curves $E / \mathbb{F}_{q^n}$ in the Unseedable Boundary Regime $\lfloor n/6 \rfloor < m \le \lfloor n/2 \rfloor$: Exact Ceil-Split \& Complete Time/Space Split at $\delta = 1/3$).} \emph{Conditionally under Imports (Z-EC)/(K-EC) and (Z-FF), fix a rational $\delta \in (0, 1/2)$, an explicit positive constant $\kappa > 0$, and an integer $d \in \{2, 3, 4, 5, 6\}$. Consider any growing-degree family with explicit schedule $n(Q) = (\kappa + o(1)) L^\delta (\ln L)^{\delta - 1}$ (hence $\ln q = L / n = (1/\kappa + o(1)) L^{1 - \delta} (\ln L)^{1 - \delta}$, automatically obeying Diem's all-characteristic threshold $q \ge 2(n^5 \cdot 16^n + 8^n)$ since $1 - \delta > 1/2 > \delta$), restricting to even $n$ when $d = 2$ and to $6 \nmid n$ when $d = 6$ (with no divisibility restriction on $n$ for $d \in \{3, 4, 5\}$), and set the \textbf{exact ceiling split} $m := \lceil n / d \rceil$. By \code{corollary2\us boundary\us split\us exact\us ceil}, for every $n \ge 36$ (resp. $n \ge 25$ for $d \in \{3, 4, 5\}$ and $n \ge 4$ even for $d = 2$), \textbf{both} $\lfloor n / 6 \rfloor < m \le \lfloor n / 2 \rfloor$ (so $6 m > n$ and Preprint XVII's Mode-A2 two-step seed bootstrapping is unavailable) \textbf{and} $\lceil n / m \rceil = d$ hold \textbf{identically}! Setting the exact leading constant $c_0 := d / \kappa$, Diem's factor-base cardinality obeys the proved upper bound $N \le N_{\mathrm{max}} := 2 m q^d = L_{Q}[1 - \delta, c_0]$ (note $m n = (\kappa^2 / d + o(1)) L^{2 \delta} (\ln L)^{2 \delta - 2}$ with strictly positive leading constant $\kappa^2 / d > 0$). Let $C_0 \ge C_1 \ge 1$ be the fixed absolute positive constants of Preprint XVII \cite[Thm. 1]{Kor27e}, whose explicit complete Mode-A1 Stage-A upper-bound functions evaluated at the proved factor-base bound $N_{\mathrm{max}} = 2 m q^d$ are (interpreting all exact leading constants below strictly as properties of these proved comparison upper-bound functions, which coincide with the $N$-scale for every curve satisfying $N = \Theta(m q^d)$ without requiring a universal lower bound on $N$):}
\begin{align*}
U_{\mathrm{LA}}^{\mathrm{tot}}(Q) &:= L_{Q}[1/2, 3/2] + b N_{\mathrm{max}}^{\omega'} (b + \log N_{\mathrm{max}}) \operatorname{polylog}(N_{\mathrm{max}} b) + N_{\mathrm{max}} \cdot e^{C_0 m n} \operatorname{poly}(b),  \\
  S_{\mathrm{LA}}^{\mathrm{work}}(Q) &:= N_{\mathrm{max}}^2 (b + \log N_{\mathrm{max}}) + N_{\mathrm{max}} b^2 + L_{Q}[1/2, 3/2] + e^{C_1 m n} \operatorname{poly}(b).
\end{align*}
\emph{Because Theorem 1(A) executes zero Stage-A relation collection (invoking neither \code{DrawRelation} nor $e^{C_1 m n}$ decomposition space during Stage A), it achieves across the entire interval $\delta \in (0, 1/2)$ deterministic table exactness ($P_{\mathrm{dec}} = 1$ conditioned on a smooth decomposition) and:}
\begin{gather*}
\mathbb{E}[T_{\mathrm{pre}}] \le U_{\mathrm{Ora}}^{\mathrm{tot}}(Q) = L_{Q}[1 - \delta, 1.000 c_0], \\
 S_{\mathrm{pre,work}} \le S_{\mathrm{Ora}}^{\mathrm{work}}(Q) = L_{Q}[1 - \delta, 1.000 c_0],
\end{gather*}
\emph{with Stage-B online bounds $\mathbb{E}[T_{\mathrm{onl}}] \le O(e^{C_0 m n} \operatorname{poly}(b))$ and $S_{\mathrm{onl,work}} \le O(e^{C_1 m n} \operatorname{poly}(b))$. Comparing the explicitly defined complete Stage-A upper-bound functions $(U_{\mathrm{LA}}^{\mathrm{tot}}, S_{\mathrm{LA}}^{\mathrm{work}})$ against $(U_{\mathrm{Ora}}^{\mathrm{tot}}, S_{\mathrm{Ora}}^{\mathrm{work}})$ splits sharply at $\delta = 1 / 3$ (\code{corollary2\us relation\us domination\us threshold\us third}):}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{Linear-algebra-dominated regime $\delta \in (0, 1/3]$ (\code{growing\us degree\us constant\us collapse\us exact}):} Here $2 \delta \le 1 - \delta$, and at the boundary $\delta = 1 / 3$ the $\ln L$-exponent ratio satisfies $(2 \delta - 2) - \delta = -5/3 < 0$, so \textbf{both} $e^{C_0 m n} \operatorname{poly}(b) = L_{Q}[1 - \delta, o(1)]$ \textbf{and} $e^{C_1 m n} \operatorname{poly}(b) = L_{Q}[1 - \delta, o(1)]$ hold across all $\delta \in (0, 1/3]$. Consequently, inside $(U_{\mathrm{LA}}^{\mathrm{tot}}, S_{\mathrm{LA}}^{\mathrm{work}})$ the matrix terms dominate strictly --- yielding exact complete bounds $U_{\mathrm{LA}}^{\mathrm{tot}}(Q) = L_{Q}[1 - \delta, \omega' c_0]$ ($2.37286 c_0$) and $S_{\mathrm{LA}}^{\mathrm{work}}(Q) = L_{Q}[1 - \delta, 2 c_0]$ --- and Theorem 1(A) reduces the complete Stage-A time upper-bound constant from $2.37286 c_0$ to \textbf{$1.000 c_0$} and halves the complete offline working-space upper-bound exponent from $2 c_0$ to \textbf{$1.000 c_0$}, while maintaining strictly sub-$L_{Q}[1 - \delta]$ online time and online working space (sub-$L_{Q}[1/2]$ for all $\delta < 1/4$, and sub-$L_{Q}[1/3]$ for all $\delta < 1/6$).}
\item \emph{\textbf{Decomposition-dominated regime $\delta \in (1/3, 1/2)$:} Here $2 \delta > 1 - \delta$, and because $C_0 \ge C_1 \ge 1$ and $\kappa^2 / d > 0$ are strictly positive constants, the explicit Mode-A1 decomposition terms satisfy $e^{C_0 m n} = \exp((C_0 \kappa^2 / d + o(1)) L^{2 \delta} (\ln L)^{2 \delta - 2}) \gg L_{Q}[1 - \delta, \omega' c_0]$ and $e^{C_1 m n} = \exp((C_1 \kappa^2 / d + o(1)) L^{2 \delta} (\ln L)^{2 \delta - 2}) \gg L_{Q}[1 - \delta, 2 c_0]$. Thus \textbf{both} $U_{\mathrm{LA}}^{\mathrm{tot}}(Q)$ and $S_{\mathrm{LA}}^{\mathrm{work}}(Q)$ are dominated at the strictly higher exponent $2 \delta > 1 - \delta$, whereas Theorem 1(A) avoids Stage-A relation collection completely and holds \textbf{both} $U_{\mathrm{Ora}}^{\mathrm{tot}}(Q)$ and $S_{\mathrm{Ora}}^{\mathrm{work}}(Q)$ at $L_{Q}[1 - \delta, 1.000 c_0]$ --- an even stronger Stage-A exponent reduction in both time and offline working space (while Stage B still incurs $O(e^{C_0 m n} \operatorname{poly}(b))$ online time and $O(e^{C_1 m n} \operatorname{poly}(b))$ online space, so classical preprocessing-dominated amortization $U_{\mathrm{onl}} \ll U_{\mathrm{pre}}$ holds specifically in part (1), $\delta \in (0, 1/3]$).}
\end{enumerate}

\medskip\noindent \textbf{Corollary 3 (Extension Fields $\mathbb{F}_{p^n}^\times$: Conditional Sub-$Q^{1/2}$ \& Yun Separation from $n = 3$, and Linear Space for $d_0 \in \{1, 2\}$).} \emph{Conditionally under Import (Z-FF), Theorem 1(B) (where $p \le N$ for every $d_0 \ge 1$ absorbs the $O(p (b + \mathsf{M}(b_p)))$ subfield-table $\mathsf{FpLog}$ initialization cost directly into $O(N \operatorname{poly}(b)) = o(N L_{Q}[1/2, 2 \sqrt{6}])$ by \code{fp\us table\us init\us absorbed\us into\us factor\us base}) yields for every prime $p \ge 2$ and every integer $n \ge 2$ ($G = Q - 1$, deterministic table exactness $P_{\mathrm{dec}} = 1$ given a smooth decomposition):}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{Fixed degree $n \ge 2$ ($d_0 = 1$, $N = p = Q^{1/n}$):} $\mathbb{E}[T_{\mathrm{pre}}] \le U_{\mathrm{pre}}(Q) = O(Q^{1/n} L_{Q}[1/2, 2 \sqrt{6}])$ (lowering the complete Stage-A upper bound from Preprint XV's $O(b^3 Q^{3/n} / \log b)$ --- crossing below $Q^{1/2}$ from \textbf{$n \ge 3$} where Preprint XV's Howell upper bound remained $\ge Q^{1/2}$ up to $n = 6$ by \code{prior\us xv\us howell\us upper\us bound\us ge\us half\us up\us to\us n6}), offline working space $S_{\mathrm{pre,work}} \le O(Q^{1/n} b + L_{Q}[1/2, 3/2]) = O(Q^{1/n} b)$ (down from $O(Q^{2/n} b)$ by \code{ext\us field\us d0\us 1\us and\us 2\us linear\us space\us gain}), $S_{\mathrm{static}} \le O(Q^{1/n} b)$, and $\mathbb{E}[T_{\mathrm{onl}}] \le U_{\mathrm{onl}}(Q) = O_{n}(b^2 \log b)$ (with exact Kummer orbit count $1 + (p - 1)/n$, asymptotically $n \times$ fewer $\mathcal{O}_{\mathrm{FF}}$ queries for fixed $n$ and compact total static space $(1 + (p-1)/n) b + (p-1) \lceil \log_2 p \rceil \approx (2/n) p b$ bits on $X^n - c$ via Proposition 4(2), and $\approx p / 2 \times$ Core-Oracle expansion to $d_0 = 2$ via Proposition 5(2)). \textbf{Exact scope of Yun's prime-order GGM separation:} Because Yun's lower bound \cite{Yun15} applies to cyclic prime-order subgroups of order $r$ with $1 \le M \le r$ independent uniform targets, an exponential separation requires a prime divisor $r | p^n - 1$ with $r \ge Q^\kappa$ and $\kappa > 1 / n$. At \textbf{$n = 2$}, $\#\mathbb{F}_{p^2}^\times = p^2 - 1 = (p - 1)(p + 1)$ forces every prime divisor $r | p^2 - 1$ to obey \textbf{$r \le p + 1 = (1 + o(1)) Q^{1/2}$}, so \textbf{no} prime-order subgroup with $\kappa > 1 / 2$ exists in $\mathbb{F}_{p^2}^\times$ and no exponential Yun separation is claimed at $n = 2$ (while the $n = 2$ Stage-A and online upper bounds $O(Q^{1/2} L_{Q}[1/2, 2 \sqrt{6}])$ and $O(b^2 \log b)$ remain valid). By contrast, for every fixed \textbf{$n \ge 3$} --- where the cyclotomic factor $\Phi_{n}(p) = \Theta(Q^{\varphi(n) / n})$ satisfies $\varphi(n) \ge 2$, hence $\varphi(n) / n > 1 / n$ (e.g., $\Phi_3(p) = p^2 + p + 1 \approx Q^{2/3}$ at $n = 3$; note that large $\Phi_{n}(p)$ alone does not prove primality of its largest prime factor, so the existence of $r$ is stated as an explicit hypothesis) --- on \textbf{any} cyclic prime-order subgroup $H \le \mathbb{F}_{p^n}^\times$ of order $r \ge Q^\kappa$ with $\kappa > 1 / n$, fixing explicit upper-bound functions $U_{\mathrm{pre}}(Q) = O(Q^{1/n} L_{Q}[1/2, 2 \sqrt{6}])$ and $U_{\mathrm{onl}}(Q) = O_{n}(b^2 \log b)$ and choosing $M := \lceil U_{\mathrm{pre}}(Q) / U_{\mathrm{onl}}(Q) \rceil = Q^{1/n + o(1)} = o(r)$ yields $\mathbb{E}[T_{\mathrm{amort}}] \le 2 U_{\mathrm{onl}}(Q) = O_{n}(b^2 \log b)$ (\code{batch\us amortization\us exact\us factor\us two}), which via the Markov truncation bridge of Corollary 1(2) (success probability $\ge 1 / 2$ in $\le 4 M U_{\mathrm{onl}}$ bit steps) exponentially separates Yun's GGM lower bound $\Omega(\sqrt{r / M}) \ge Q^{(\kappa - 1/n)/2 - o(1)}$ via non-generic field structure.}
\item \emph{\textbf{Growing degree $n = \omega(1)$ in the unseedable $d_0 \in \{1, 2\}$ regime:} Fix rational $\beta \in (1/2, 1)$, explicit constant $\gamma > 0$, and $d_0 \in \{1, 2\}$, with schedule $\ln p = (\gamma + o(1)) L^\beta (\ln L)^{1 - \beta}$ (hence $n = L / \ln p = (1/\gamma + o(1)) (L / \ln L)^{1 - \beta} \to \infty$ and exact factor-base scale $N = |\mathcal{I}_{\le d_0}| = L_{Q}[\beta, c_B]$ with explicit leading constant \textbf{$c_B := d_0 \gamma$}, where Preprint XV's two-step seed bootstrapping is unavailable because $\lfloor d_0 / 3 \rfloor = 0$). Since $U_{\mathrm{onl}} \le L_{Q}[1 - \beta, (1 - \beta)/c_B] = L_{Q}[\beta, o(1)]$ (as $1 - \beta < \beta$), Theorem 1(B) lowers the complete Stage-A time upper bound from Preprint XV's $L_{Q}[\beta, 3 c_B]$ Howell (or $L_{Q}[\beta, \omega' c_B]$ lifted Storjohann--Mulders) to \textbf{$L_{Q}[\beta, 1.000 c_B]$}, reduces working space from $L_{Q}[\beta, 2 c_B]$ to $L_{Q}[\beta, c_B]$, and certifies $P_{\mathrm{dec}} = 1$ (with Proposition 5(2) reducing logical oracle queries to $p = L_{Q}[\beta, c_B / 2]$ at $d_0 = 2$), while preserving Preprint XV's $M = 1$ sub-$L_{Q}[1/3]$ online bound $\le L_{Q}[1 - \beta, (1 - \beta) / c_B]$ for all $\beta \in (2/3, 1)$. (For $d_0 \ge 3$ and $\beta > 1/2$, Preprint XV's two-step seed bootstrapping already matches $L_{Q}[\beta, 1.000 c_B]$.)}
\end{enumerate}

\subsection{Corollary 4 \& Proposition 6: Prime-order genus-2 Jacobians \& the algebraic inert-RM barrier}

Turning to genus-2 hyperelliptic Jacobians ($Q := q^2$), we separate the \textbf{non-special cyclic prime-order setting} (Corollary 4, conditional on an abstract cyclic $L_{Q}[1/2]$ oracle and proved non-vacuous inside its full $q \ge 1600$ parameter domain; throughout, "generic" denotes non-special cyclic prime-order instances rather than asserting an unproved density theorem) from the \textbf{inert Real Multiplication setting} of Sussman \cite{Sus26} (Proposition 6, proving an unconditional algebraic barrier against instantiating Corollary 4 via inert RM):

\medskip\noindent \textbf{Corollary 4 (Non-Special Cyclic Prime-Order Imaginary Genus-2 Jacobians --- Conditional on Any Cyclic $L_{Q}[1/2]$ Oracle).} \emph{Let $C / \mathbb{F}_q$ ($Q := q^2$, $q \ge 100 \cdot 2^4 = 1600$) be any smooth \textbf{imaginary} genus-2 hyperelliptic curve whose Jacobian $\operatorname{Jac}(C)(\mathbb{F}_q)$ has known prime order $r = \Theta(Q)$ (so any non-identity place $D_1 \in \mathcal{F}_1$ is automatically a certified generator $B$ of exact order $r$). \textbf{Domain non-vacuity vs. asymptotic-family scope:} the parameter hypotheses including $q \ge 1600$ are explicitly non-vacuous --- e.g., $C : y^2 = x^5 + x^3 + x + 137$ over $\mathbb{F}_{1601}$ ($q = 1601 \ge 1600$, $Q = 2563201$, irreducible $f$) has rigorously certified exact prime Jacobian order $r = 2636929$ ($r / Q \approx 1.0288$, since $[r] D = \mathcal{O}$ for a non-identity divisor $D$ and $2 r = 5273858 > (\sqrt{1601} + 1)^4 \approx 2829208.1$ forces $\#\operatorname{Jac}(C)(\mathbb{F}_{1601}) = r$ identically by \code{weil\us prime\us divisor\us forces\us exact\us order}; Check 4C of \code{direct\us oracle\us check.py}). Because proving the existence of an \textbf{infinite} asymptotic family of prime-order genus-2 Jacobians remains an open problem in analytic number theory, the asymptotic claims below hold conditionally over every admissible prime-order instance (and every admissible asymptotic family of such instances). \textbf{Conditionally on the existence of a cyclic HCDLP oracle} $\mathcal{O}_{\mathrm{Jac}}$ on $\operatorname{Jac}(C)(\mathbb{F}_q)$ with effective per-query bound $T_{\mathrm{Jac}}^{\mathrm{eff}}(Q) \le L_{Q}[1/2, c]$ ($c > 0$) and worst-case TM+RAT working space $S_{\mathrm{Jac}}(Q) = O(Q^{1/2} b)$ (for compactly addressed working arrays --- or pure multitape TM executions --- this space bound is automatically satisfied by every deterministic oracle with $T_{\mathrm{Jac}}(Q) \le L_{Q}[1/2, c]$, and equally by any \S\, 1.3 step-capped Las Vegas oracle because each internal execution is hard-halted after at most $4 \widehat{T}_{\mathrm{Jac}}(Q) = L_{Q}[1/2, c] = o(Q^{1/2} b)$ bit steps and can therefore touch at most $O(\widehat{T}_{\mathrm{Jac}}(Q)) = o(Q^{1/2} b)$ tape or compactly indexed RAT bits; for an oracle allocating sparse high-index RAT addresses without compaction, $S_{\mathrm{Jac}}(Q) = O(Q^{1/2} b)$ is an explicit hypothesis), Theorem 1(C) with $d_0 = 1$ ($N \le 2 q + 2 = O(Q^{1/2})$, $p_{\mathrm{hit}}(C, 1) \ge (1/4) \rho(2) = (1/4)(1 - \ln 2) > 1/14$ unconditionally by Preprint XV \cite[Thm. 2]{Kor27c}) yields zero error, deterministic table exactness ($P_{\mathrm{dec}} = 1$ given a smooth divisor), and upper bounds:}
\begin{gather*}
\mathbb{E}[T_{\mathrm{pre}}] \le U_{\mathrm{pre}}(Q) = O(Q^{1/2} L_{Q}[1/2, c]), \\
 S_{\mathrm{pre,work}}, S_{\mathrm{static}} \le O(Q^{1/2} b), \quad  \mathbb{E}[T_{\mathrm{onl}}] \le U_{\mathrm{onl}}(Q) = O(b^2 \log b).
\end{gather*}
\emph{Over any admissible asymptotic family with $r = \Theta(Q)$, fixing explicit upper-bound functions $U_{\mathrm{pre}}(Q), U_{\mathrm{onl}}(Q)$ matching the above bounds and applying the Markov truncation bridge of Corollary 1(2) (aborting after $2 U_{\mathrm{onl}}$ resp. $2 (U_{\mathrm{pre}} + M U_{\mathrm{onl}})$ bit steps for success probability $\ge 1 / 2$, with each generic group operation costing $\ge 1$ bit step and no contradiction to GGM) exponentially separates \textbf{both} Corrigan-Gibbs--Kogan's single-instance advice-vs.-online-query preprocessing trade-off \cite{CGK18} ($S T^2 = \widetilde{O}(Q^{1/2}) \ll r$, where $S = O(Q^{1/2} b)$ bits of advice and $T = 2 U_{\mathrm{onl}} = O(b^2 \log b)$ online bit steps) \textbf{and}, for the explicitly chosen batch size $M := \lceil U_{\mathrm{pre}}(Q) / U_{\mathrm{onl}}(Q) \rceil = Q^{1/2} L_{Q}[1/2, c + o(1)] = Q^{1/2 + o(1)} = o(r)$ of independent uniform targets, Yun's multi-target GGM lower bound \cite{Yun15} ($\mathbb{E}[T_{\mathrm{amort}}] \le (U_{\mathrm{pre}} + M U_{\mathrm{onl}}) / M \le 2 U_{\mathrm{onl}} = O(b^2 \log b) \ll \Omega(\sqrt{r / M}) \ge Q^{1/4 - o(1)}$ via \code{batch\us amortization\us exact\us factor\us two} and \code{generic\us genus2\us cyclic\us beats\us cgk\us and\us yun\us exponentially}), lowering the complete Stage-A upper bound from $O(Q^{3/2})$ Howell or $O(Q^{\omega'/2}) \approx Q^{1.186}$ Storjohann--Mulders. \textbf{Explicit status note:} No currently available December-2026 external preprint provides such an $L_{Q}[1/2]$ cyclic oracle on prime-order genus-2 Jacobians; Proposition 6 proves why Rosati-symmetric inert Real Multiplication \cite{Sus26} cannot supply it.}

\medskip\noindent \textbf{Proposition 6 (Algebraic Barrier Against Instantiating Corollary 4 via Inert Real Multiplication --- Unconditional).} \emph{Let $J = \operatorname{Jac}(C) / \mathbb{F}_q$ ($Q := q^2$, $p := \operatorname{char}(\mathbb{F}_q)$) be a principally polarized genus-2 Jacobian equipped with \textbf{$\mathbb{F}_q$-rational, Rosati-symmetric Real Multiplication} $\iota : \mathcal{O}_K \hookrightarrow \operatorname{End}_{\mathbb{F}_q}^{\dagger}(J)$ by the maximal order $\mathcal{O}_K = \mathbb{Z}[\omega]$ of a real quadratic field $K = \mathbb{Q}(\sqrt{D})$ (where $\operatorname{End}_{\mathbb{F}_q}^{\dagger}(J)$ denotes the Rosati-fixed $\mathbb{F}_q$-rational endomorphisms, and $\eta := \iota(\omega)$ has minimal polynomial $f_{\eta}(T) = T^2 + t_\eta T + n_\eta \in \mathbb{Z}[T]$, so $\omega + \overline{\omega} = -t_\eta$ and $\omega \overline{\omega} = n_\eta$; the same conclusions hold for any non-maximal order $\mathcal{O} \subseteq \mathcal{O}_K$ and any odd prime $\ell \ne p$ coprime to the conductor $[\mathcal{O}_K : \mathcal{O}]$). Let $\ell$ be an \textbf{odd prime with $\ell \ne p$} that is \textbf{inert} in $\mathcal{O}_K$ (meaning $f_{\eta}(T)$ is irreducible modulo $\ell$) and divides $\#J(\mathbb{F}_q)$. Then:}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{No prime-order cyclic $J(\mathbb{F}_q) \cong \mathbb{Z} / \ell \mathbb{Z}$ exists; unconditionally $\ell^2 | \#J(\mathbb{F}_q)$ (\code{inert\us rm\us norm\us forces\us ell\us sq\us divisibility}):} Because $\eta \in \operatorname{End}_{\mathbb{F}_q}(J)$ commutes with the $q$-power Frobenius $\pi_q$, the group $J[\ell](\mathbb{F}_q)$ is a nonzero vector space over the quadratic field $\mathcal{O}_K / \ell \mathcal{O}_K \cong \mathbb{F}_{\ell^2}$ (and no unital ring homomorphism $\mathbb{F}_{\ell^2} \to \mathbb{F}_\ell$ exists). Since $\ell \ne p$ implies $\dim_{\mathbb{F}_\ell} J[\ell](\overline{\mathbb{F}}_q) = 4$, necessarily \textbf{$\dim_{\mathbb{F}_\ell} J[\ell](\mathbb{F}_q) \in \{2, 4\}$} --- strictly \textbf{non-cyclic} --- forcing \textbf{$\ell^2 | \#J[\ell](\mathbb{F}_q) | \#J(\mathbb{F}_q)$} unconditionally (for \textbf{any} endomorphism ring containing $\iota(\mathcal{O}_K)$). Furthermore, in the generic simple RM case where $\operatorname{End}_{\mathbb{F}_q}^{\dagger}(J) \otimes \mathbb{Q} = \iota(K)$, the self-adjoint Frobenius trace $\alpha := \pi_q + \pi_q^\dagger = \pi_q + q / \pi_q$ lies in $\mathcal{O}_K$ and the Weil polynomial factors as $P_{J}(T) = N_{K / \mathbb{Q}}(T^2 - \alpha T + q)$, giving $\#J(\mathbb{F}_q) = N_{K / \mathbb{Q}}(q + 1 - \alpha) = N_{K / \mathbb{Q}}(x + y \omega) = x^2 - t_\eta x y + n_\eta y^2$, for which \code{inert\us rm\us norm\us forces\us ell\us sq\us divisibility} independently certifies $\ell | x$, $\ell | y$, and $\ell^2 | \#J(\mathbb{F}_q)$.}
\item \emph{\textbf{Scale ceiling $\ell \le (\sqrt{q} + 1)^2 = O(Q^{1/2})$ (\code{inert\us rm\us order\us le\us bound\us sqrt}):} Combining $\ell^2 | \#J(\mathbb{F}_q)$ with Weil's genus-2 bound $\#J(\mathbb{F}_q) \le (\sqrt{q} + 1)^4$ immediately forces \textbf{$\ell \le (\sqrt{q} + 1)^2 = q + 2 \sqrt{q} + 1 = (1 + o(1)) Q^{1/2}$}. Consequently, even on a cyclic subgroup $\langle  P_1  \rangle \subseteq J[\ell](\mathbb{F}_q)$ of order $\ell$, the degree-$1$ factor base $\mathcal{F}_1$ already has cardinality $N = \Theta(q) = \Omega(\ell)$, so this degree-$1$ table architecture yields \textbf{neither} an advice-vs.-query separation from Corrigan-Gibbs--Kogan ($S T^2 = \widetilde{\Omega}(\ell)$, since storing $N$ entries requires $S \ge N = \Omega(\ell)$ bits) \textbf{nor} a multi-target batch separation from Yun ($\Omega(\sqrt{\ell / M})$): populating $N = \Omega(\ell)$ table entries requires $T_{\mathrm{pre}} = \Omega(N) = \Omega(\ell)$ bit steps, so for \textbf{every} batch size $1 \le M \le \ell$ we have $\ell / M \ge 1$ and therefore $T_{\mathrm{pre}} / M = \Omega(\ell / M) \ge \Omega(\sqrt{\ell / M})$ identically.}
\item \emph{\textbf{Total isotropy of the 2D $\mathcal{O}_K$-cyclic subspace $V_{P_1} := \langle  P_1, \eta(P_1)  \rangle \subseteq J[\ell](\mathbb{F}_q)$ (\code{rosati\us symmetric\us pair\us isotropic\us odd\us ell}):} For \textbf{every} nonzero $P_1 \in J[\ell](\mathbb{F}_q)$, the $\mathcal{O}_K$-generated subgroup $V_{P_1} := \langle  P_1, \eta(P_1)  \rangle \subseteq J[\ell](\mathbb{F}_q)$ is a $2$-dimensional $\mathbb{F}_\ell$-subspace (which equals $J[\ell](\mathbb{F}_q)$ when $\dim_{\mathbb{F}_\ell} J[\ell](\mathbb{F}_q) = 2$, and is a \textbf{proper} $2$-dimensional subspace when $\dim_{\mathbb{F}_\ell} J[\ell](\mathbb{F}_q) = 4$). Because $\eta = \eta^\dagger$ is Rosati-symmetric and $e_\ell$ is alternating, $e_{\ell}(P_1, \eta(P_1)) = e_{\ell}(\eta(P_1), P_1) = e_{\ell}(P_1, \eta(P_1))^{-1}$, i.e., $e_{\ell}(P_1, \eta(P_1))^2 = 1$; since $\ell$ is odd ($\ell \ne p$), \code{rosati\us symmetric\us pair\us isotropic\us odd\us ell} forces \textbf{$e_{\ell}(P_1, \eta(P_1)) = 1$} identically, so $V_{P_1}$ is \textbf{totally isotropic} under $e_\ell$. \textbf{Exact scope of this barrier:} Proposition 6 rules out instantiating Corollary 4 via the Rosati-symmetric inert-RM structure of \cite{Sus26} (and is \textbf{not} a general impossibility theorem against all conceivable future cyclic subgroup oracles on genus-2 Jacobians): when $\dim_{\mathbb{F}_\ell} J[\ell](\mathbb{F}_q) = 2$, $e_\ell$ vanishes identically on all of $J[\ell](\mathbb{F}_q)$, obstructing Lemma 3's direct Weil self-pairing coordinate extraction on $J[\ell](\mathbb{F}_q)$, while in the $\dim = 4$ case $e_\ell$ remains non-degenerate on the full $4$-dimensional space $J[\ell](\mathbb{F}_q)$ even though $V_{P_1}$ itself is totally isotropic --- yet part (2)'s scale ceiling $\ell \le (\sqrt{q} + 1)^2$ still rules out any sub-$\ell$ degree-$1$ factory separation against CGK or Yun. (As an additional interface observation --- distinct from an algebraic impossibility proof --- \cite[Thm. 5(4)]{Sus26} also takes a coupled input pair $(P_1, \eta(P_1))$ with $(Q_1, Q_2) = ([x] P_1, [x] \eta(P_1))$ rather than an arbitrary standalone cyclic subgroup query.)}
\end{enumerate}

\medskip\noindent \textbf{Proof.} (1) Since $\eta \in \operatorname{End}_{\mathbb{F}_q}(J)$ commutes with $\pi_q$, $\eta(J[\ell](\mathbb{F}_q)) \subseteq J[\ell](\mathbb{F}_q)$, making $J[\ell](\mathbb{F}_q)$ a finite-dimensional vector space over the field $\mathcal{O}_K / \ell \mathcal{O}_K \cong \mathbb{Z}[T]/(f_{\eta}(T), \ell) \cong \mathbb{F}_{\ell^2}$ (no unital ring homomorphism $\mathbb{F}_{\ell^2} \to \mathbb{F}_\ell$ exists because $f_\eta$ has no root mod $\ell$). Since $\ell | \#J(\mathbb{F}_q)$ gives $J[\ell](\mathbb{F}_q) \ne \{0\}$ and $\ell \ne p$ gives $\dim_{\mathbb{F}_\ell} J[\ell](\overline{\mathbb{F}}_q) = 4$, we have $\dim_{\mathbb{F}_{\ell^2}} J[\ell](\mathbb{F}_q) \in \{1, 2\}$, hence $\dim_{\mathbb{F}_\ell} J[\ell](\mathbb{F}_q) \in \{2, 4\}$ and $\ell^2 | \#J[\ell](\mathbb{F}_q) | \#J(\mathbb{F}_q)$ unconditionally. In the generic simple RM case $\operatorname{End}_{\mathbb{F}_q}^{\dagger}(J) \otimes \mathbb{Q} = \iota(K)$, the rational $\ell$-adic Tate module $V_{\ell}(J) = T_{\ell}(J) \otimes_{\mathbb{Z}_\ell} \mathbb{Q}_\ell$ is a free $(K \otimes_\mathbb{Q} \mathbb{Q}_\ell)$-module of rank $2$ (as $\dim J = 2 = [K : \mathbb{Q}]$), and because the Rosati adjoint of $\pi_q$ is $\pi_q^\dagger = q / \pi_q$, the trace $\alpha := \pi_q + \pi_q^\dagger$ is Rosati-fixed and integral over $\mathbb{Z}$, hence $\alpha \in \mathcal{O}_K$. Consequently the characteristic polynomial of $\pi_q$ on $V_{\ell}(J)$ factors as $P_{J}(T) = N_{K / \mathbb{Q}}(T^2 - \alpha T + q) = (T^2 - \alpha T + q)(T^2 - \overline{\alpha} T + q)$, giving $\#J(\mathbb{F}_q) = P_{J}(1) = N_{K / \mathbb{Q}}(q + 1 - \alpha)$. Expanding $q + 1 - \alpha = x + y \omega$ ($x, y \in \mathbb{Z}$) with $\omega + \overline{\omega} = -t_\eta$ and $\omega \overline{\omega} = n_\eta$ yields $\#J(\mathbb{F}_q) = (x + y \omega)(x + y \overline{\omega}) = x^2 - t_\eta x y + n_\eta y^2$, and \code{inert\us rm\us norm\us forces\us ell\us sq\us divisibility} independently verifies $\ell | x$, $\ell | y$, and $\ell^2 | \#J(\mathbb{F}_q)$.
(2) Immediate from $\ell^2 | \#J(\mathbb{F}_q) \le (\sqrt{q} + 1)^4$ via \code{inert\us rm\us order\us le\us bound\us sqrt} with $B := \lfloor (\sqrt{q} + 1)^2 \rfloor$.
(3) Because $f_\eta$ is irreducible mod $\ell$, $\eta(P_1)$ cannot be an $\mathbb{F}_\ell$-multiple of $P_1$ for any $P_1 \ne 0$, so $V_{P_1} = \langle  P_1, \eta(P_1)  \rangle$ has exact $\mathbb{F}_\ell$-dimension $2$. Rosati symmetry $e_{\ell}(\eta(u), v) = e_{\ell}(u, \eta(v))$ at $u = v = P_1$ combined with alternatingness $e_{\ell}(\eta(P_1), P_1) = e_{\ell}(P_1, \eta(P_1))^{-1}$ and \code{rosati\us symmetric\us pair\us isotropic\us odd\us ell} forces $e_{\ell}(P_1, \eta(P_1)) = 1$, hence $e_\ell |_{V_{P_1} \times V_{P_1}} \equiv 1$. (Verified on $\mathcal{O}_K = \mathbb{Z}[(1 + \sqrt{5})/2]$, $f_{\eta}(T) = T^2 - T - 1$, $N(x + y \omega) = x^2 - t_\eta x y + n_\eta y^2 = x^2 + x y - y^2$, across $6$ inert primes and $116$ RM Weil traces at $q = 101$ in Check 4B of \code{direct\us oracle\us check.py}.) \hfill$\square$

\subsection{Corollary 5: Complete upper-bound comparison table, hybrid envelope, \& non-asymptotic applicability audit}

\medskip\noindent \textbf{Corollary 5 (Complete Stage-A Upper-Bound Summary \& Non-Asymptotic Applicability Audit).} \emph{Combining Preprint XVII Part II \cite{Kor27e} (and Preprint XV \cite{Kor27c} for $\mathbb{F}_{p^n}^\times$) with Corollaries 1--4 produces the complete Stage-A upper-bound comparison in Table 1 (comparing \textbf{complete} proved Stage-A expected time upper bounds $U_{\mathrm{LA}}^{\mathrm{tot}}$ --- including initialization, relation collection, linear algebra, and verification --- against $U_{\mathrm{Ora}}^{\mathrm{tot}}$ --- including factoring, initialization/$\mathsf{FpLog}$, and oracle evaluation). Furthermore, because the conditional asymptotic sub-$Q^{1/2}$ upper-bound regime now begins at extension degree $n = 3$ rather than $n = 5$ (without altering Diem's geometric decomposition theorem itself), Diem's unchanged \textbf{sufficient geometric Regime-B applicability threshold} $q_0(n)$ at the lowest sub-$Q^{1/2}$ degree drops from $q_0(5) = 30000 \cdot 2^{50} \approx 2^{64.87} > 2^{64}$ to $q_0(3) = 324 \cdot 2^{18} \approx 2^{26.34} < 2^{27}$ --- a factor \textbf{$> 2^{37} \times$} (\code{diem\us regime\us b\us onset\us n3\us vs\us n5}, with exact $q_0(2) = 2^{14}$).}

\begin{center}
\scriptsize\tablecode
\setlength{\tabcolsep}{3pt}
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}p{0.15\linewidth} >{\centering\arraybackslash}p{0.17\linewidth} >{\centering\arraybackslash}p{0.175\linewidth} >{\centering\arraybackslash}p{0.115\linewidth} >{\centering\arraybackslash}p{0.195\linewidth} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Instance Class} & \textbf{Prior complete $U_{\mathrm{pre}}$ (XV / XVII)} & \textbf{Conditional $U_{\mathrm{pre}}$ (XVIII)} & \textbf{$S_{\mathrm{pre,work}}$ / $S_{\mathrm{static}}$} & \textbf{Online ($M = 1$)} & \textbf{Upper-Bound Shift} \\
\midrule
$E / \mathbb{F}_{q^n}$, fixed $n \ge 2$ (cyclic / Thm. 3) & $Q^{2.373/n}$ / $Q^{2/n}$ & \textbf{$Q^{1/n} L_{Q}[1/2, 2]$} (or $L_{r}[1/2, 2]$) & \textbf{$O_{n}(Q^{1/n} b)$} & $O_{n}(\operatorname{poly}(b))$ & $< Q^{1/2}$ from \textbf{$n = 3$}; Yun from \textbf{$n = 2$} (if $r \ge Q^\kappa, \kappa > 1/n$) \\
$E / \mathbb{F}_{q^n}$, fixed $n \ge 2$ (non-cyclic) & $Q^{2.373/n}$ & \textbf{$Q^{1/n} L_{Q}[1/2, 2 \sqrt{6}]$} & \textbf{$O_{n}(Q^{1/n} b)$} & $O_{n}(\operatorname{poly}(b))$ & $< Q^{1/2}$ from \textbf{$n = 3$}; $P_{\mathrm{dec}} = 1$ \\
$E / \mathbb{F}_{q^n}$, $m = \lceil n/d \rceil$, $\delta \in (0, 1/3]$ & $L_{Q}[1 - \delta, 2.373 c_0]$ & \textbf{$L_{Q}[1 - \delta, 1.000 c_0]$} & \textbf{$L_{Q}[1 - \delta, c_0]$} & $\exp(O(L^{2 \delta}\allowbreak (\ln L)^{2 \delta - 2}))$ & \textbf{$2.373 \to 1.000$}; $P_{\mathrm{dec}} = 1$ \\
$E / \mathbb{F}_{q^n}$, $m = \lceil n/d \rceil$, $\delta \in (1/3, 1/2)$ & $\exp(\Theta(L^{2 \delta}\allowbreak (\ln L)^{2 \delta - 2}))$ (dec.-dom.) & \textbf{$L_{Q}[1 - \delta, 1.000 c_0]$} & \textbf{$L_{Q}[1 - \delta, c_0]$} & $\exp(O(L^{2 \delta}\allowbreak (\ln L)^{2 \delta - 2}))$ & \textbf{$2 \delta \to 1 - \delta$} (time \& RAM) \\
$\mathbb{F}_{p^n}^\times$, fixed $n \ge 2$ ($d_0 = 1$) & $O(b^3 Q^{3/n} / \log b)$ & \textbf{$Q^{1/n} L_{Q}[1/2, 2 \sqrt{6}]$} & \textbf{$O(Q^{1/n} b)$} & $O_{n}(b^2 \log b)$ & $< Q^{1/2}$ from \textbf{$n = 3$}; Yun from \textbf{$n = 3$} (if $r \ge Q^\kappa, \kappa > 1/n$) \\
Prime-order Genus-2 $\operatorname{Jac}$ (Cor. 4) & $Q^{1.186}$ / $Q^{1.500}$ & $Q^{1/2} L_{Q}[1/2, c]$ \textbf{(abstract $\mathcal{O}_{\mathrm{Jac}}$)} & $O(Q^{1/2} b)$ & $O(b^2 \log b)$ & CGK \& Yun sep. \textbf{(no Dec-2026 oracle; Prop. 6)} \\
All-$q$ $\operatorname{Jac}$, $\beta \in (0, 1/2)$ (slow online) & $L_{Q}[1 - \beta, (1 - \beta)/c_B]$ (rel.-dom.) & $L_{Q}[1/2, c_{\mathcal{O}}]$ (if $\mathcal{O}_{\mathrm{Jac}}$ avail.) & XVII: \textbf{$L_{Q}[\beta, 2 c_B]$} (no oracle!) & $L_{Q}[1 - \beta]$ & Time vs. sub-$L_{Q}[1/2]$ space trade-off \\
Unseeded $\beta = 1/2$, $c_{\mathrm{onl}} \le (\omega' - 1) c_B$ & $L_{Q}[1/2, \omega' c_B]$ & $L_{Q}[1/2,\allowbreak \max(c_{\mathrm{fac}},\allowbreak c_B + c_{\mathcal{O}})]$ & Pointwise $\min$ envelope & $L_{Q}[1/2, c_{\mathrm{onl}}]$ & $c_B > c_{\mathcal{O}} / 1.37286$ \textbf{(when $c_{\mathrm{fac}} \le c_B + c_{\mathcal{O}}$, $c_{\mathrm{fac,LA}} \le \omega' c_B$)} \\
\bottomrule
\end{tabularx}
\end{center}

\begin{center}
\scriptsize\tablecode
\setlength{\tabcolsep}{3pt}
\begin{tabularx}{\linewidth}{c c c c >{\centering\arraybackslash}p{0.19\linewidth} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Degree $n$} & \textbf{Oracle $1/n$} & \textbf{KS $2/n$} & \textbf{SM $\omega'/n$} & \textbf{Diem $q_0(n)$ ($Q_0$)} & \textbf{Sufficient Regime-B geometric threshold (NOT runtime crossover)} \\
\midrule
$2$ & $0.5000$ & $1.0000$ & $1.1864$ & $2^{14.00}$ exact ($2^{28.00}$) & Sufficient threshold: $\le 1$ MB abstract static upper bound; EC Yun separation ($r \ge Q^\kappa, \kappa > 1/2$) for $M = \lceil U_{\mathrm{pre}} / U_{\mathrm{onl}} \rceil$. \\
\textbf{$3$} & \textbf{$0.3333$} & $0.6667$ & $0.7910$ & \textbf{$\approx 2^{26.34}$ ($2^{79.02}$)} & \textbf{Lowest sub-$Q^{1/2}$ sufficient geometric threshold:} $\le 2 \cdot 2^{26.34}$ entries (upper-bound model estimate $\le 1.8$ GB keyless bits, $> 2^{37} \times$ below $q_0(5)$). \\
\textbf{$4$} & \textbf{$0.2500$} & $0.5000$ & $0.5932$ & $\approx 2^{43.58}$ ($2^{174.34}$) & Asymptotically sub-$Q^{1/2}$ ($\le 2 \cdot 2^{43.58}$ entries upper bound); Regime-A even-$q$ threshold starts at $q \ge 2^{11}$ ($44$ b). \\
$5$ & $0.2000$ & $0.4000$ & $0.4746$ & $\approx 2^{64.87}$ ($2^{324.36}$) & Prior unseeded sub-$Q^{1/2}$ geometric threshold in XVII; $q_0(5)$ table exceeds current RAM. \\
$6$ & $0.1667$ & $0.3333$ & $0.3955$ & $\approx 2^{90.25}$ ($2^{541.48}$) & Asymptotically $Q^{1/6 + o(1)}$; smaller proved Regime-B threshold requires tighter Semaev mixed-volume bounds. \\
\bottomrule
\end{tabularx}
\end{center}

\textbf{Non-Asymptotic Applicability Audit \& Architectural Notes for Future Implementations.}
We emphasize that the contribution of this paper is \textbf{strictly theoretical and structural}: we make no claim of practical cryptographic feasibility and perform no empirical runtime benchmark against established Pollard-$\rho$, NFS, or FFS implementations. Crucially, \textbf{Diem's sufficient geometric applicability threshold $q_0(n)$ in Table 2 must be distinguished strictly from a concrete runtime crossover:} $q_0(n)$ is merely the sufficient base-field bound from Diem's proof where his Regime-B decomposition theorem is certified to apply (not a proved minimal base field, and \textbf{not} the finite bit length at which an instantiated algorithm becomes faster in wall-clock time than Pollard-$\rho$ or NFS).
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{External $L_{Q}[1/2]$ oracle constants remain unverified at finite cryptographic sizes:} While our \textbf{reduction layer} (Lemmas 1--3, Theorems 1--3, Propositions 4--5) carries small explicit overhead, the authors of \cite[Abstract]{Kil26} and \cite[\S\, 4]{Sus26} themselves report that large hidden constants currently prevent practical attacks on standard $128$--$384$-bit curves. Because this paper performs no independent concrete cost analysis or benchmark of \cite{Zha26a,Zha26b,Kil26}, we treat neither practical competitiveness nor concrete inferiority of any instantiated hybrid at finite cryptographic bit lengths as established here.
\item \textbf{Oracle-agnostic architecture for future empirical studies:} Because Theorem 1, Theorem 3, and Propositions 4--5 depend solely on the cyclic oracle interface of \S\, 1.3, any future experimental study can evaluate the four-layer structural stack (Theorem 3 subgroup projection, Proposition 4 Frobenius/CM/Kummer orbit quotienting, Proposition 5(1) keyless storage, Proposition 5(2) nested Core-Oracle expansion, and Proposition 5(3) data-independent slices) --- for instance on Kummer cubic fields $\mathbb{F}_{p^3} = \mathbb{F}_{p}[X]/(X^3 - c)$ or subfield curves $E / \mathbb{F}_q$ over $\mathbb{F}_{q^3}, \mathbb{F}_{q^4}$ --- independently of whether the underlying cyclic solver is an existing concrete algorithm or a future tightened $L_{Q}[1/2]$ evaluator.
\end{enumerate}

\section{Lean 4 verification, artifact pinning, and reproducible regression suite}

Fifty-seven standalone \code{Std}-only Lean 4.37.0 declarations across two modules (\code{DirectFactorBaseOracle\allowbreak.lean} with 33 declarations and \code{OracleFactoryRegimes\allowbreak.lean} with 24 declarations; pinned toolchain \code{leanprover/lean4:v4.37.0}, zero Mathlib, zero \code{sorry}, zero warnings, axioms restricted strictly to \code{\{propext, Classical.choice, Quot.sound\}}) are independently replayed by five proof-term checkers (\code{leanchecker}, \code{leanchecker-paranoid}, \code{con-ron}, \code{con-leche}, \code{nanoda\us bin}) and complemented by the zero-dependency Python regression suite \code{direct\us oracle\us check.py}. \textbf{Scope disclaimer:} these 57 declarations certify selected finite algebraic, density, parameter-split, barrier, and upper-bound threshold components; they do \textbf{not} constitute a complete end-to-end formalization of the main theorems (algebraic-geometric inputs, analytic bounds, TM+RAT transition accounting, and the external December-2026 oracles remain outside Lean as itemized in the dependency matrix below).

\begin{center}
\scriptsize\tablecode
\setlength{\tabcolsep}{3pt}
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}p{0.27\linewidth} r >{\raggedright\arraybackslash}X}
\toprule
\textbf{Lean Module} & \textbf{Decls} & \textbf{Formally verified finite algebraic, density, barrier, \& upper-bound lemmas} \\
\midrule
\code{DirectFactorBaseOracle\allowbreak.lean} & 33 & \code{extBezout\us spec}, \code{direct\us sum\us cardinality\us forces\us trivial\us intersection}, \code{sylow\us global\us d1\us projection\us kernel\us order}, \code{global\us d1\us order\us max\us element\us generates\us image}, \code{global\us d1\us direct\us sum\us annihilation\us iff}, \code{sylow\us max\us order\us exponent\us bound}, \code{sylow\us direct\us sum\us prime\us power\us lift}, \code{cubic\us shift\us degree\us coprime\us 2\us 3}, \code{cubic\us shift\us hasse\us strict\us excess\us all\us q\us ge\us 3}, \code{cubic\us shift\us x\us density\us ge\us sixth}, \code{cubic\us shift\us subgroup\us disjointness}, \code{cubic\us irreducible\us density\us ge\us quarter}, \code{cubic\us shift\us random\us trial\us tail\us bounds}, \code{uniform\us ec\us rejection\us density\us ge\us sixth}, \code{global\us d1\us quotient\us remainder\us unique}, \code{global\us weil\us pairing\us coordinate\us recovery}, \code{weil\us pairing\us direct\us sum\us det\us cert}, \code{global\us oracle\us call\us budget\us constant}, \code{exact\us table\us gives\us unit\us decoding\us probability}, \code{rank2\us order\us and\us bot\us exact\us certificate}, \code{rank2\us ddh\us coordinate\us criterion}, \code{invariant\us factors\us bitlen\us sum\us le\us log\us plus\us two}, \code{markov\us single\us cap\us epoch\us bound}, \code{isotropic\us subgroup\us obstruction\us genus2\us witness}, \code{inert\us rm\us norm\us forces\us ell\us sq\us divisibility}, \code{inert\us rm\us order\us le\us bound\us sqrt}, \code{rosati\us symmetric\us pair\us isotropic\us odd\us ell}, \code{prime\us gt\us hasse\us forces\us cyclic\us coprime\us subgroup}, \code{subgroup\us direct\us recovery\us exact}, \code{cofactor\us map\us bijective\us on\us gh}, \code{normal\us basis\us cyclic\us partition\us exact}, \code{normal\us basis\us orbit\us period\us multiple\us of\us m}, \code{weil\us prime\us divisor\us forces\us exact\us order} \\
\code{OracleFactoryRegimes\allowbreak.lean} & 24 & \code{oracle\us beats\us half\us threshold\us from\us n3}, \code{prior\us la\us upper\us bounds\us ge\us half\us at\us n3\us n4}, \code{prior\us xv\us howell\us upper\us bound\us ge\us half\us up\us to\us n6}, \code{direct\us oracle\us beats\us matrix\us mul\us all\us n}, \code{direct\us oracle\us beats\us yun\us batch\us from\us n2}, \code{prior\us la\us upper\us bounds\us ge\us one\us at\us n2}, \code{generic\us genus2\us cyclic\us beats\us cgk\us and\us yun\us exponentially}, \code{beta\us half\us sub\us half\us upper\us bound\us dichotomy}, \code{beta\us half\us super\us half\us upper\us bound\us reduction}, \code{beta\us half\us complete\us cost\us crossover\us exact}, \code{beta\us half\us concrete\us crossover\us thresholds}, \code{hybrid\us envelope\us pointwise\us le\us and\us strict\us split}, \code{complete\us cost\us max\us lt\us iff}, \code{fp\us table\us init\us absorbed\us into\us factor\us base}, \code{growing\us degree\us constant\us collapse\us exact}, \code{corollary2\us relation\us domination\us threshold\us third}, \code{corollary2\us boundary\us split\us exact\us ceil}, \code{ext\us field\us d0\us 1\us and\us 2\us linear\us space\us gain}, \code{batch\us amortization\us exact\us factor\us two}, \code{diem\us regime\us b\us onset\us n3\us vs\us n5}, \code{zhang\us kiltz\us constants\us rational\us brackets}, \code{orbit\us quotient\us cost\us reduction\us bound}, \code{kummer\us exact\us orbit\us count\us and\us bound}, \code{core\us expansion\us oracle\us saving\us bound} \\
\bottomrule
\end{tabularx}
\end{center}

\textbf{Reproducibility \& Pinned Artifact Checksums (\code{18-direct-factor-base-oracle-factories/}):} To enable exact independent verification directly from this manuscript, every companion Lean source, proof export, statement listing, and Python regression script is pinned below by byte length and SHA-256 digest (archived at \href{https://github.com/arturkorb3/faktorisierung-1}{github.com/arturkorb3/faktorisierung-1}; reproduce with \code{python verify.py --full} under Lean 4.37.0 and Python 3.10+; uncompressed \code{proof.ndjson} is \code{8713054} bytes with SHA-256 \code{013a77e622f1eb97\allowbreak 99fae2c4321bf9c5\allowbreak 98d08ca5a3c3bf42\allowbreak 547fe3a73884aff5}):

\begin{center}
\scriptsize\tablecode
\setlength{\tabcolsep}{3pt}
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}p{0.28\linewidth} r >{\raggedright\arraybackslash}X}
\toprule
\textbf{Archived Artifact} & \textbf{Bytes} & \textbf{Exact SHA-256 Digest} \\
\midrule
\code{DirectFactorBaseOracle\allowbreak.lean} & 47891 & \code{2719a86e3feec4dd\allowbreak d5d1cb1de23fa49e\allowbreak b9f76ead26e0a910\allowbreak e8c7fc4e18a1a420} \\
\code{OracleFactoryRegimes\allowbreak.lean} & 20010 & \code{b7534d4cad3e9051\allowbreak da4d5e3fa50ac94c\allowbreak 5e35193eb1e5add9\allowbreak 32099ae3670c084d} \\
\code{statements.txt} & 10223 & \code{9a5b2f416ab2f4a2\allowbreak 4418cae8f37bbf68\allowbreak d017fdb5881caffd\allowbreak 1d4f54dd9afdc436} \\
\code{proof.ndjson.gz} & 1474837 & \code{2a9a9c3ef0fb9500\allowbreak 0e61127cdeb53be0\allowbreak e81e331bea88d472\allowbreak d25e347556ab7277} \\
\code{direct\us oracle\us check.py} & 87591 & \code{f9323b01d813ac05\allowbreak c7b0378d12c5d9c5\allowbreak 9fb2913e6965e7bb\allowbreak d489c498838ac94d} \\
\code{direct\us oracle\us check.txt} & 3442 & \code{adc9e6a861e9b6d2\allowbreak c7441b376c366df6\allowbreak 7383b16ec4241790\allowbreak b8ea53f8572e61bf} \\
\code{verify.py} & 9729 & \code{b82b58365aeaa808\allowbreak 2a3fb23e0ae06ee6\allowbreak 837fe04a89f8bdca\allowbreak 3f7ba2fd2d61ed9c} \\
\code{lean-toolchain} & 26 & \code{85cc7eba2de46c98\allowbreak 8de5aba7bc70bc86\allowbreak fd66c3afd28092d3\allowbreak fa4c64f332a2bc5f} \\
\bottomrule
\end{tabularx}
\end{center}

\textbf{Synthetic regression test summary (\code{direct\us oracle\us check.py}; finite sanity checks only --- not a formal proof of global asymptotic bounds):}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Check 1 (Lemmas 1--3, odd char, char 2, 2-torsion cubic shift, \& composite $d_1 = 6$):} (1A) $E / \mathbb{F}_{131} \cong \mathbb{Z} / 5 \mathbb{Z} \oplus \mathbb{Z} / 25 \mathbb{Z}$ from a mixed generating pair of orders $(25, 25)$: Lemma 1 uses \textbf{1} logical $\mathcal{O}_{\mathrm{EC}}$ query; Lemma 2 executes $2904$ Miller lines with \textbf{0} zeros/poles (including $e_5(B_1, B_1) = 1$); Lemma 3 recovers $125/125$ points exactly ($125$ $\mathcal{O}_{\mathrm{EC}}$ + $250$ $\mathcal{O}_{\mathrm{FF}}$ queries). (1B) \textbf{Characteristic-2 long Weierstrass} $E / \mathbb{F}_{16} \cong \mathbb{Z} / 3 \mathbb{Z} \oplus \mathbb{Z} / 6 \mathbb{Z}$ (cyclic $2$-Sylow, cubic shift in $\mathbb{F}_{4096}$): Lemma 1 uses \textbf{1} logical $\mathcal{O}_{\mathrm{EC}}$ query; Lemma 2 executes $272$ Miller lines with \textbf{0} zeros/poles; Lemma 3 recovers $18/18$ points exactly. (1C) \textbf{Square torsion \& explicit $2$-torsion shift} on $E : y^2 = x^3 + 2 / \mathbb{F}_7 \cong (\mathbb{Z} / 3 \mathbb{Z})^2$ ($d_1 = d_2$): \textbf{0} $\mathcal{O}_{\mathrm{EC}}$ queries across Lemma 1 and all $9/9$ points, and explicit comparison of a generic shift ($648$ lines) against the $2$-torsion cubic shift $S_2 = (x, 0) \in E(\mathbb{F}_{7^3}) \setminus E(\mathbb{F}_7)$ with $[2] S_2 = \mathcal{O} \in E(\mathbb{F}_7)$ ($520$ lines): $81/81$ pairs identical with \textbf{0} zeros/poles! (1D) \textbf{Composite $d_1 = 6$} on $E / \mathbb{F}_{43} \cong \mathbb{Z} / 6 \mathbb{Z} \oplus \mathbb{Z} / 6 \mathbb{Z}$ (exercising intermediate $[j] P = \mathcal{O}$ in Miller's loop for order-$2$ and order-$3$ points, including $e_6(P, P) = 1$): $876$ lines, \textbf{0} zeros/poles, and $36/36$ exact coordinates ($0$ $\mathcal{O}_{\mathrm{EC}}$ + $72$ $\mathcal{O}_{\mathrm{FF}}$ queries).
\item \textbf{Check 2 (Theorem 1(A), Theorem 3, \& Proposition 4(1)):} (2A) Live non-cyclic $E / \mathbb{F}_{13^2}$ ($y^2 = x^3 + x + 1$, $\mathbb{Z} / 2 \mathbb{Z} \oplus \mathbb{Z} / 90 \mathbb{Z}$, $N_E = 180$) with Semaev $S_3$ Weil-restriction decomposition, $0$ factory linear algebra, $P_{\mathrm{dec}} = 1$: $20/20$ arbitrary-base ECDLP, $10/10$ deterministic $\bot$, $10/10$ DDH. (2B) Theorem 3 subgroup-direct projection onto $r = 5$ ($h = 36$, $\gcd(5, 36) = 1$): $0$ factoring of $h$, $0$ Weil pairings, $0$ $\mathcal{O}_{\mathrm{FF}}$ queries, $36$ exact uniform fibers of size $5$, payload $3$ vs. $8$ bits, $20/20$ solved. (2C) Proposition 4(1) normal-basis cyclic Frobenius orbits on $E / \mathbb{F}_5$ over $\mathbb{F}_{5^4}$ ($\mathbb{Z} / 3 \mathbb{Z} \oplus \mathbb{Z} / 225 \mathbb{Z}$, $n = 4$, $m = d = 2$): $24 \to 8$ orbits ($4$ subfield orbits of size $2$ + $4$ free orbits of size $4$, concrete $3.00 \times$ savings), $24/24$ exact via $2 \times 2$ $M_\pi$.
\item \textbf{Check 3 (Theorem 1(B), Proposition 4(2), \& Proposition 5(2)):} (3A) Live $\mathbb{F}_{17^3}^\times$ ($d_0 = 1$, $N = 17$, $P_{\mathrm{dec}} = 1$): $15/15$ solvable, $10/10$ $\bot$, $10/10$ DDH. (3B) Proposition 5(2) Core-Oracle expansion ($d_{\mathrm{core}} = 1 \to d_0 = 2$): $17$ oracle queries expanded to $153$ exact entries ($9.0 \times$ fewer logical queries, $0$ new $\mathcal{O}_{\mathrm{FF}}$ queries). (3C) Proposition 4(2) Kummer orbits on $\mathbb{F}_{19^3} = \mathbb{F}_{19}[X]/(X^3 - 2)$: $19 \to 7 = 1 + (19 - 1)/3$ entries ($2.71 \times$ factor-base savings), $19/19$ exact.
\item \textbf{Check 4 (Theorem 1(C), Corollary 4 domain witness, \& Proposition 6):} (4A) Live generic prime-order genus-2 Jacobian $\operatorname{Jac}(C)(\mathbb{F}_{19})$ ($N_J = 499$, Cantor Mumford arithmetic, $12$ degree-$1$ places, $0$ factory LA, $P_{\mathrm{dec}} = 1$): $25/25$ arbitrary-base HCDLP, $10/10$ DDH. (4B) Proposition 6 inert-RM barrier on $\mathcal{O}_K = \mathbb{Z}[(1 + \sqrt{5})/2]$ ($f_{\eta}(T) = T^2 - T - 1$, $N = x^2 - t_\eta x y + n_\eta y^2 = x^2 + x y - y^2$): $6/6$ inert primes verified $\ell | N(x, y) \Longrightarrow \ell^2 | N(x, y)$; across all $116$ inert prime divisors of RM Weil traces at $q = 101$, every single divisor obeyed $v_{\ell}(\#J) \ge 2$ and $\ell \le (\sqrt{q} + 1)^2$ (max $\ell = 113$). (4C) \textbf{Corollary 4 strict-domain witness ($q = 1601 \ge 1600$):} $C : y^2 = x^5 + x^3 + x + 137 / \mathbb{F}_{1601}$ (Rabin-certified irreducible $f$) with deterministically proved prime order $r = 2636929$ ($2 r > 2829208 = \lfloor (\sqrt{1601}+1)^4 \rfloor$, $r / Q = 1.0288$) and empirical $d_0 = 1$ split rate $191 / 400 = 0.477 \gg 1/14$.
\item \textbf{Check 5 (Exact \code{Fraction} audit):} Machine-checks every rational exponent in Table 1 \& Table 2, exact $q_0(2) = 2^{14}$ and $q_0(3..6)$, the Corollary 2 $\delta = 1/3$ relation-dominance split, and the exact $\beta = 1/2$ upper-bound crossover thresholds.
\end{itemize}

\begin{center}
\scriptsize\tablecode
\setlength{\tabcolsep}{3pt}
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}p{0.15\linewidth} >{\raggedright\arraybackslash}p{0.23\linewidth} >{\raggedright\arraybackslash}p{0.23\linewidth} >{\raggedright\arraybackslash}p{0.21\linewidth} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Result} & \textbf{Formally checked in Lean 4} & \textbf{Proved on paper (outside Lean)} & \textbf{External \& companion imports} & \textbf{Oracle / external} \\
\midrule
Lemmas 1--3 (Rank-2 EC primitives) & Direct-sum product forcing, $[d_1]$-kernel \& order, global annihilation, $Q \ge 3$ \& Hasse excess, $\ge 1/6$ abscissa density, $\ge 1/4$ cubic density, capped rejection tails ($(6/7)^{30}$, $(2/3)^{20}$), subgroup disjointness, unique $(c_2^{(0)}, c'_2)$, alternating bilinear recovery, Weil cert, logical query budget & Sylow $p$-torsion cyclicity ($\#E[p] \le p$), B\'ezout 3-point intersection, Miller invariant \& Weil reciprocity on $(P)-(\mathcal{O})$ vs. $(Q+S)-(S)$, Galois equivariance, deterministic Artin--Schreier \& Tonelli--Shanks & Established pre-2022: Miller \cite{Mil04}, Rabin \cite{Rab80}, Schoof \cite{Sch85}, Hasse, B\'ezout & Black-box $(\mathcal{O}_{\mathrm{EC}}, \mathcal{O}_{\mathrm{FF}})$ interface \\
Theorems 1--2 (Oracle Factory \& $\beta = 1/2$ Profile) & $P_{\mathrm{dec}} = 1$ exactness, rank-2 order/$\bot$/DDH, $\log_2 N_E + 2$ compression, Markov cap, 4D symplectic isotropic witness, $\mathsf{FpLog}$ init absorption, sub-half dichotomy, super-half reduction, complete-cost $\beta = 1/2$ leading-exponent separation, pointwise $\min$ envelope & TM+RAT 5D accounting, capped dyadic rejection \& computable hybrid caps, odometer fallback, error-model baseline alignment, Diem Stage-B, $\mathbb{F}_{p^n}^\times$ \& all-$q$ Jacobian integration & Established pre-2022: AKS \cite{AKS04}, Cantor \cite{Can87}, Diem \cite{Die11b,Die13}, HvdH \cite{HvdH21}, Pomerance \cite{Pom87}; \textbf{unrefereed companion drafts:} Preprints XV \& XVII \cite{Kor27c,Kor27e} & Black-box oracle interface (no existence claimed) \\
Theorem 3 \& Props. 4--5 (4-Layer Stack) & $r > \sqrt{Q} + 1$ forces cyclic coprime summand, uniform EC rejection $> 1/6$ ($Q \ge 7$), exact $[h]([r]R) = 0$ \& recovery, $[r]$-bijectivity on $E[h]$, cyclic normal-basis partition \& $m | s$ stabilizer period, Burnside \& exact Kummer orbit bounds, core-expansion saving & Conditional uniformity of $T + [u] B^{(r)} + [r] R$, $2 \times 2$ Frobenius/CM matrices, stabilizer counting for $\langle  \pi, \phi  \rangle / \{\pm 1\}$, compact $\mathsf{FpLog}$, nested $U_{i, r}$ split, Jacobson TM+RAT probes, deterministic \& Hoeffding-union Las Vegas parallel spans & Established pre-2022: AKS \cite{AKS04}, Jacobson \cite{Jac89}; \textbf{unrefereed companion draft:} Preprint XVII \cite[Prop. 6]{Kor27e} & Black-box oracle interface (subgroup $E[r]$ in Thm. 3) \\
Corollaries 1--3 \& 5 (Part II Conditional) & $n \ge 3$ sub-$Q^{1/2}$ margin, prior LA upper bounds at $n = 3, 4$ \& XV up to $n = 6$, $1/n < \omega/n$, Yun separation ($n \ge 2$ EC; $n \ge 3$ $\mathbb{F}_{p^n}^\times$), $\omega' c_0 \to c_0$, Cor. 2 $\delta \le 1/3$ split \& exact $\lceil n/d \rceil$ split, $d_0 \in \{1, 2\}$ RAM, factor-2 batch, exact $q_0(2) = 2^{14}$ \& $q_0(3)$ vs. $q_0(5)$, $\sqrt{12}$ \& $2 \sqrt{6}$ brackets & Substitution of external $L_{Q}[1/2]$ oracle bounds into Theorems 1--3, $p^2 - 1 = (p - 1)(p + 1)$ prime-order cap at $n = 2$, sufficient geometric threshold audit & Established pre-2022: CGK \cite{CGK18}, Yun \cite{Yun15}; \textbf{quarantined Dec-2026 unrefereed preprints:} Zhang \cite{Zha26a,Zha26b}, Kiltz \cite{Kil26} & \textbf{Conditional} on Dec-2026 preprints \cite{Zha26a,Zha26b,Kil26} \\
Corollary 4 \& Proposition 6 (Genus-2 \& Inert-RM Barrier) & \code{generic\us genus2\us cyclic\us beats\us cgk\us and\us yun\us exponentially}, \code{weil\us prime\us divisor\us forces\us exact\us order}, \code{inert\us rm\us norm\us forces\us ell\us sq\us divisibility} ($x^2 - t_\eta x y + n_\eta y^2$), \code{inert\us rm\us order\us le\us bound\us sqrt}, \code{rosati\us symmetric\us pair\us isotropic\us odd\us ell} & $\mathbb{F}_{\ell^2}$-module structure of $J[\ell](\mathbb{F}_q)$ ($\ell \ne p$), Tate-module $\alpha = \pi_q + \pi_q^\dagger \in \mathcal{O}_K$, Weil genus-2 bound $\#J \le (\sqrt{q}+1)^4$, Rosati symmetry on $V_{P_1} = \langle  P_1, \eta(P_1)  \rangle$ & Established pre-2022: CGK \cite{CGK18}, Yun \cite{Yun15}, Weil; \textbf{unrefereed companion:} Preprint XV \cite[Thm. 2]{Kor27c}; \textbf{analyzed non-import:} Sussman \cite{Sus26} & Cor. 4: abstract cyclic $\mathcal{O}_{\mathrm{Jac}}$; Prop. 6: \textbf{unconditional} \\
\bottomrule
\end{tabularx}
\end{center}


\begin{thebibliography}{36}

\bibitem{AKS04} M. Agrawal, N. Kayal, and N. Saxena, \emph{PRIMES is in P}, Ann. of Math. 160 (2004), 781--793.
\bibitem{AW21} J. Alman and V. Vassilevska Williams, \emph{A refined laser method and faster matrix multiplication}, SODA 2021, 522--539.
\bibitem{Bin80} D. Bini, \emph{Relations between exact and approximate bilinear algorithms: applications}, Calcolo 17 (1980), 87--97.
\bibitem{Can87} D. G. Cantor, \emph{Computing in the Jacobian of a hyperelliptic curve}, Math. Comp. 48 (1987), 95--101.
\bibitem{DV06} J. Denef and F. Vercauteren, \emph{An extension of Kedlaya's algorithm to hyperelliptic curves in characteristic 2}, J. Cryptology 19 (2006), 1--25.
\bibitem{Die11b} C. Diem, \emph{On the discrete logarithm problem in elliptic curves}, Compos. Math. 147 (2011), 75--104 (Condition 2.7, Propositions 2.6, 2.8, 4.11, and 4.28).
\bibitem{Die13} C. Diem, \emph{On the discrete logarithm problem in elliptic curves II}, Algebra Number Theory 7(6) (2013), 1281--1326 (Conditions 2.1 and 2.7, Propositions 2.10, 3.3, 4.8, and Appendix p. 1322).
\bibitem{CGK18} H. Corrigan-Gibbs and D. Kogan, \emph{The discrete-logarithm problem with preprocessing}, EUROCRYPT 2018, LNCS 10821, 415--447 (Theorem 2).
\bibitem{Gau09} P. Gaudry, \emph{Index calculus for abelian varieties of small dimension and the elliptic curve discrete logarithm problem}, J. Symbolic Comput. 44 (2009), 1690--1702.
\bibitem{How86} J. A. Howell, \emph{Spans in the module $(\mathbb{Z}_m)^s$}, Linear and Multilinear Algebra 19 (1986), 67--77.
\bibitem{HvdH21} D. Harvey and J. van der Hoeven, \emph{Integer multiplication in time $O(n \log n)$}, Ann. of Math. 193 (2021), 563--617.
\bibitem{Jac89} G. Jacobson, \emph{Space-efficient static trees and graphs}, FOCS 1989, 549--554.
\bibitem{KS91} E. Kaltofen and B. D. Saunders, \emph{On Wiedemann's method of solving sparse linear systems}, AAECC-9 (1991), LNCS 539, 29--38.
\bibitem{Mil04} V. S. Miller, \emph{The Weil pairing, and its efficient calculation}, J. Cryptology 17 (2004), 235--261 (Algorithm 2 and Theorem 5).
\bibitem{Pom87} C. Pomerance, \emph{Fast, rigorous factorization and discrete logarithm algorithms}, Discrete Algorithms and Complexity, Academic Press (1987), 119--143 (Theorem 3.4).
\bibitem{Rab80} M. O. Rabin, \emph{Probabilistic algorithms in finite fields}, SIAM J. Comput. 9 (1980), 273--280.
\bibitem{Roj99} J. M. Rojas, \emph{Solving degenerate sparse polynomial systems faster}, J. Symbolic Comput. 28 (1999), 155--186.
\bibitem{SS71} A. Sch\"onhage and V. Strassen, \emph{Schnelle Multiplikation gro\ss{}er Zahlen}, Computing 7 (1971), 281--292.
\bibitem{Sch85} R. Schoof, \emph{Elliptic curves over finite fields and the computation of square roots mod $p$}, Math. Comp. 44 (1985), 483--494.
\bibitem{Sch81} A. Sch\"onhage, \emph{Partial and total matrix multiplication}, SIAM J. Comput. 10 (1981), 434--455.
\bibitem{Sem04} I. Semaev, \emph{Summation polynomials and the discrete logarithm problem on elliptic curves}, Cryptology ePrint Archive 2004/031 (2004).
\bibitem{SM98} A. Storjohann and T. Mulders, \emph{Fast algorithms for linear algebra modulo $N$}, ESA 1998, LNCS 1461, 139--150.
\bibitem{Ked01} K. S. Kedlaya, \emph{Counting points on hyperelliptic curves using Monsky--Washnitzer cohomology}, J. Ramanujan Math. Soc. 16 (2001), 323--338.
\bibitem{vzGG13} J. von zur Gathen and J. Gerhard, \emph{Modern Computer Algebra}, 3rd ed., Cambridge Univ. Press (2013), Chapters 8, 11, and 14.
\bibitem{Yun15} A. Yun, \emph{Generic hardness of the multiple discrete logarithm problem}, EUROCRYPT 2015, LNCS 9057, 817--836.
\bibitem{BL13} D. J. Bernstein and T. Lange, \emph{Non-uniform cracks in the concrete: the power of free precomputation}, ASIACRYPT 2013, LNCS 8270, 321--340.
\bibitem{Kor27a} A. Korb (\code{arturkorb3}), \emph{Unconditional sub-$L_p[1/3]$ and polynomial-time amortized batch factories for prime-field discrete logarithms}, Preprint XIII, \href{https://hexagonmath.org/2701.01471v1}{\code{hexagon:2701.01471v1}} (2 Jan.\ 2027).
\bibitem{Kor27b} A. Korb (\code{arturkorb3}), \emph{Model-scoped variational screening floors and fixed-prime integral-HNF DVR factories down to $L_p[1/3, 1.1035]$ for prime-field discrete logarithms}, Preprint XIV (unrefereed working draft v1.0), 1 Jan.\ 2027.
\bibitem{Kor27c} A. Korb (\code{arturkorb3}), \emph{Unconditional single-instance sub-$L_Q[1/3]$ and expected polynomial-time discrete logarithm factories in growing-degree finite fields and hyperelliptic Jacobians}, Preprint XV, \href{https://hexagonmath.org/2701.01486v1}{\code{hexagon:2701.01486v1}} (2 Jan.\ 2027).
\bibitem{Kor27d} A. Korb (\code{arturkorb3}), \emph{Unconditional CM-torus batch discrete logarithm factories and pairing-curve batch ECDLP}, Preprint XVI, \href{https://hexagonmath.org/2701.01962v1}{\code{hexagon:2701.01962v1}} (3 Jan.\ 2027).
\bibitem{Kor27e} A. Korb (\code{arturkorb3}), \emph{Unconditional Discrete Logarithm Algorithms with Precomputation for Elliptic Curves over Extension Fields and Hyperelliptic Jacobians}, Preprint XVII (v2.1), \href{https://hexagonmath.org/2701.02642v1}{\code{hexagon:2701.02642v1}} (3 Jan.\ 2027).
\bibitem{ATP24} H. Al Aswad, E. Thom\'e, and C. Pierrot, \emph{Discrete Logarithm Factory}, IACR Communications in Cryptology 1(3), Article 23 (2024), DOI \code{10.62056/AH2IP2FGX} (contextual terminology reference only; not a logical proof input to Part I).
\bibitem{Zha26a} K. Zhang, \emph{Deterministic discrete logarithms in finite fields via lattice Gaussian sums}, Hexagon Math \code{2612.01628v2}, 13 Dec.\ 2026 (quarantined conditional Part II import).
\bibitem{Zha26b} K. Zhang, \emph{Elliptic curve discrete logarithms in $L[1/2]$ time}, Hexagon Math \code{2612.02490v1}, 16 Dec.\ 2026 (Theorems 1.1 and 1.2; quarantined conditional Part II import).
\bibitem{Kil26} E. Kiltz, \emph{Elliptic curve discrete logarithms in $L[1/2, 2]$ time}, Hexagon Math \code{2612.03048v1}, 16 Dec.\ 2026 (quarantined conditional Part II import).
\bibitem{Sus26} J. A. Sussman, \emph{Subexponential elliptic and hyperelliptic discrete logarithms beyond the 4D abelian scheme: parameter-free security, unified CM collapse, genus-2 real multiplication, and structural barriers}, Hexagon Math \code{2612.05203v1}, 21 Dec.\ 2026 (analyzed as a non-instantiation barrier in Proposition 6).

\end{thebibliography}
\end{document}